\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=156mm,top=27mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{fancyhdr,xcolor,booktabs}
\definecolor{linkink}{RGB}{12,75,89}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=linkink]{hyperref}
\newcommand{\paperTitle}{Counting relations and colouring the roots of unity}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapSizes}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapSizes{parenleft}{0028}  \mapSizes{parenright}{0029}
  \mapSizes{bracketleft}{005B}\mapSizes{bracketright}{005D}
  \mapSizes{braceleft}{007B}  \mapSizes{braceright}{007D}
  \mapSizes{floorleft}{230A}  \mapSizes{floorright}{230B}
  \mapSizes{ceilingleft}{2308}\mapSizes{ceilingright}{2309}
  \mapSizes{slash}{002F}      \mapSizes{radical}{221A}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \newcommand{\mapOperator}[2]{%
    \pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
  \mapOperator{summation}{2211}\mapOperator{product}{220F}
  \mapOperator{union}{22C3}    \mapOperator{intersection}{22C2}
  \mapOperator{integral}{222B} \mapOperator{circleplus}{2A01}
  \mapOperator{circlemultiply}{2A02}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{parenlefttp}{239B}  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenleftex}{239C}  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenleftbt}{239D}  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracketlefttp}{23A1}\pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{bracketleftbt}{23A3}\pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{bracelefttp}{23A7}  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{braceleftmid}{23A8} \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{braceleftbt}{23A9}  \pdfglyphtounicode{bracerightbt}{23AD}
\fi
\newcommand{\shortTitle}{Counting relations and colouring the roots of unity}
\newcommand{\paperAuthor}{Wenxuan Chen}
\newcommand{\orcidID}{0009-0007-1108-7147}
\hypersetup{pdftitle={\paperTitle},pdfauthor={\paperAuthor},
  pdfsubject={Nondegenerate relations, minimal vanishing sums and dissociated sets},
  pdfkeywords={roots of unity, entropy, cyclotomic lattices, Sidon sets, colourings}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\muu}{\mu_\infty}
\newcommand{\calP}{\mathcal P}
\newcommand{\K}[1]{\mathbb Q_{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Mone}{M_{\rm eq}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\jt}{\mathbf T}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Ent}{\mathsf H}
\newcommand{\ee}{\mathrm e}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\division}[2]{%
  \par
  \ifdim\pagetotal>.56\textheight\clearpage\else\addvspace{2.5em}\fi
  \phantomsection
  \addcontentsline{toc}{part}{#1\texorpdfstring{\quad}{ }#2}%
  \noindent{\large\bfseries\color{linkink}#1\quad #2}\par\nobreak
  \vspace{.3em}\hrule height .45pt\nobreak\vspace{.7em}\nobreak}
\makeatletter
\renewcommand*\l@part[2]{\addpenalty{-\@highpenalty}%
  \vspace{.7em}\noindent\textbf{#1}\hfill\par\nobreak}
\renewcommand*\l@section{\@dottedtocline{1}{.65em}{2.25em}}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Counting relations and colouring\\[4pt] the roots of unity\par}
  \vspace{11pt}{\large\paperAuthor\par}
  \vspace{4pt}{\small\href{https://orcid.org/\orcidID}{ORCID \orcidID}\par}
  \vspace{5pt}{\small Revised 14 December 2026\par}
\end{center}

\begin{abstract}
Fix nonzero complex coefficients $a_1,\dots,a_k$. We prove that
$\sum_i a_i z_i=0$ has at most $k!C^k$ ordered solutions in roots
of unity, up to common rotation, when no nonempty proper subsum
vanishes. One may take $C=2^{494}$. A single infinite sequence of
positive integer coefficients gives at least
$k!(2e^\gamma-o(1))^k$ solutions along its successive prefixes.
The upper bound follows by estimating how much information is
needed to recover the rows of a randomly shuffled array of solutions.

The number of minimal vanishing multisets of $k$ roots, up to rotation,
is $\lambda^{k+o(k)}$ for a finite $\lambda>3.0836$. We also prove
that the roots of unity are a finite union of quasi-independent sets,
answering a question of D\'echamps. For integer relations of height
at most $H$ on distinct roots, the least number of colours needed
to avoid a monochromatic relation is
$2e^\gamma\log(H+1)+O(\log\log(3H))$.

Allowing a separate choice of nonzero integer coefficients of
height at most $H$ for each tuple gives a count $R_H(k)$ with
$(R_H(k)/(k-1)!)^{1/(k-1)}$ of order
$\min\{\log(2H),\log\log(3k)\}$, uniformly in $H$.
\end{abstract}

\section{The counting problems}\label{sec:intro}

Write $\muu$ for the complex roots of unity, $\zeta_m=\exp(2\pi i/m)$
and $\mu_m=\langle\zeta_m\rangle$. A vanishing sum is \emph{minimal}
if no nonempty proper subsum vanishes. In the equation
\begin{equation}\label{eq:basic}
    a_1z_1+\cdots+a_kz_k=0,\qquad z_i\in\muu,\quad z_k=1,
\end{equation}
this condition is imposed on the terms $a_i z_i$. We call the resulting solution \emph{nondegenerate}. The last
coordinate fixes a representative under common rotation. Throughout,
$k\ge2$ and $a_i\in\C^\times$. Write $M(a_1,\ldots,a_k)$ for the number
of nondegenerate solutions of \eqref{eq:basic}, and set
\[
               M(k)=\sup_{a\in(\C^\times)^k} M(a_1,\ldots,a_k).
\]
We fix one coefficient vector for all solutions at a given length.
This vector may change with $k$.

Our main estimate is $M(k)\le k!C^k$ with an absolute $C$
(Theorem~\ref{thm:complex}). Both the factorial and an exponential
factor are necessary. Already for all coefficients equal to one
there are at least $(k-1)!\,(3.0836)^k$ solutions for every
sufficiently large $k$. Allowing a fresh choice of rational coefficients
for each tuple increases the $k$th root of the count by a factor
of order $\log\log k$ (Theorem~\ref{thm:rational}).

For example, with three coefficients equal to one there are two
ordered solutions, obtained by permuting $\zeta_3$ and $\zeta_3^2$.
They give a single minimal vanishing sum up to rotation. With
variable coefficients even $(1,1,1)$ qualifies, as witnessed by
$(1,1,-2)$.

Logarithms are natural except where a different base is specified. Positive absolute
constants $c,C$ may change at each occurrence. We use $\gamma$ for
Euler's constant. For a set $\calP$ of primes put
\[
 \mu(\calP)=\{z\in\muu:p\mid\ord(z)\ \Longrightarrow\ p\in\calP\},
 \qquad
 \rho_{\calP}(x)=\prod_{\substack{p\in\calP\\p\le x}}(1-1/p)^{-1}.
\]
A subscript $\calP$ on a count restricts all roots to $\mu(\calP)$.
Write $\K m=\Q(\mu_m)$ and $\Q^{\rm ab}=\bigcup_{m\ge1}\K m$.

\subsection{Sums with a prescribed value}
Let $U_n(\beta)$ count multisets of $n$ roots of unity of sum
$\beta\in\C$ with no nonempty submultiset of sum zero. Repetitions
are allowed. For a prescribed value this condition includes the full
sum. Let $N(k)$ count minimal vanishing multisets of size $k$ up to
common rotation. Let $\Mone(k)$ be the ordered count in
\eqref{eq:basic} with all coefficients equal to one.

\begin{theorem}\label{thm:fixed}
For every $n\ge1$ and every $\beta\in\C$,
\begin{equation}\label{eq:multiset}
                         U_n(\beta)\le C^n.
\end{equation}
For the ordered count let $E\subseteq\C$ be a field with
$E\cap\Q^{\rm ab}\subseteq\K c$ for some positive even integer $c$.
For fixed $a_1,\ldots,a_n\in E^\times$ there are at most $n!(Cc)^n$
ordered choices of roots with $\sum a_i z_i=\beta$ and no nonempty
vanishing subsum. The constant $C$ is absolute.
\end{theorem}

One can take $c=2$ for rational coefficients, regardless of their
heights. Every fixed number field admits such a $c$, by taking a
rational basis of its intersection with $\Q^{\rm ab}$. In
\eqref{eq:basic} the coefficient of the last term can be arbitrary,
since it only specifies the target. Theorem~\ref{thm:fixed} gives
$N(k)\le C^{k-1}$ by rotating one term to $1$ and deleting it.
For the ordered count the field restriction can be removed by
Theorem~\ref{thm:complex} below.

\begin{theorem}\label{thm:growth}
There are constants $59/20<\lambda_{\rm ord}\le\lambda<\infty$ with
\begin{equation}\label{eq:rates}
 N(k)=\lambda^{k+o(k)},\qquad
 \Mone(k)=(k-1)!\,\lambda_{\rm ord}^{k+o(k)} .
\end{equation}
In particular, for every sufficiently large $k$,
\begin{equation}\label{eq:equal}
 N(k)\ge (59/20)^k,\qquad
 \Mone(k)\ge(k-1)!\,(59/20)^k .
\end{equation}
\end{theorem}

The two counts give different weights to repetitions. Whether they
coincide is open. Herbig~\cite[\S6, Lemma~3 and the concluding
discussion]{Herbig} proved $N(k)\le\exp(O(k^2))$ and suggested
that an exponential bound might hold. Equation~\eqref{eq:rates}
gives the exponential rate. See also
\cite[Lemma~3.9 and Chapter~6]{thesis}. Christie, Dykema and
Klep~\cite{CDK} classified the types and parities of minimal
vanishing sums through weight $16$, with a conjectural extension
through weight $21$. The construction for \eqref{eq:equal}
uses a finite family of sets. Allowing repetitions gives the
stronger constant in Theorem~\ref{thm:constants}.

\subsection{Colouring}
A set of roots is \emph{$H$-independent}, for an integer $H\ge1$,
if its distinct members support no nonzero, finitely supported
integer relation with coefficients in $[-H,H]$. For $H=1$ this is
quasi-independence, also called dissociation. It means that distinct
finite subsets have distinct sums. Let $\chi_H(S)$ be the least
number of colours in a partition of $S$ into $H$-independent sets
and let $\chi_H=\chi_H(\muu)$. If $\alpha_H(S)$ denotes the maximum
size of such a subset of a finite $S$, put
\[
 \chi_H^*=\sup_{0<|S|<\infty,\ S\subset\muu}|S|/\alpha_H(S).
\]
We explain the fractional interpretation in Section~\ref{col:volume}.

\begin{theorem}\label{thm:colour}
The roots of unity are a finite union of quasi-independent sets.
More precisely, for all positive integers $H$,
\begin{equation}\label{eq:colour}
 2e^\gamma\log(H+1)\ \le\ \chi_H^*\ \le\ \chi_H\
        \le 2e^\gamma\log(H+1)+O(\log\log(3H)).
\end{equation}
\end{theorem}

The first assertion answers Question~38 of
D\'echamps~\cite[p.~20]{Dechamps}. Section~\ref{sec:quick}
deduces it from \eqref{eq:multiset}. The sharp leading constant
requires a separate argument.

D\'echamps also asked in Question~39 whether $\muu$ is a Sidon
set in the discrete additive group $(\C,+)$. The Plasma AI
development proves this property~\cite{L20} and deduces that
every finite $S\subset\muu$ contains a dissociated subset of
size at least $c|S|$ for an absolute $c>0$~\cite{L21}.
Together with Hare and Yang~\cite[Theorem~2]{HY}, this Sidon
property gives $\chi_H^*<\infty$ for each fixed $H$. The
coefficient estimate in \cite[eqs.~(3)--(4)]{HeightPlasma} already
implies a lower bound of order $\log H$ for $\chi_H$.
Theorem~\ref{thm:colour} gives a single partition of all roots
for each $H$ and determines the leading constant for both
quantities. The exact value of $\chi_1$ remains open.
Lewko~\cite{Lewko} proves the corresponding decomposition for
Sidon sets in abelian groups of bounded exponent. The additive
group here is torsion free.

For rational linear independence, Ramsey and
Graham~\cite[Theorem~1.4]{GR} showed that $\mu(\calP)$ admits
a finite partition into independent sets precisely when
$\sum_{p\in\calP}1/p<\infty$.

\subsection{Varying the coefficients}
Let $R_H(k)$ count ordered tuples in \eqref{eq:basic} admitting
\emph{some} integers $0<|a_i|\le H$ that make the relation
nondegenerate. Count each tuple just once. Write $R(k)$ for the
same count with arbitrary nonzero rational coefficients, equivalently
with no height bound on the integers.

\begin{theorem}\label{thm:height}
Uniformly for all positive integers $H$ and all sufficiently large $k$,
\begin{equation}\label{eq:height}
 \left(\frac{R_H(k)}{(k-1)!}\right)^{1/(k-1)}
          \asymp\min\{\log(2H),\log\log(3k)\}.
\end{equation}
Both comparison constants are absolute. The lower estimate holds
even with all roots distinct and $a_k=-1$.
\end{theorem}

Theorems~\ref{h:general} and~\ref{lb:restricted} give a version for
restricted orders. The upper bound uses the factor
$\rho_{\calP}(\min\{H,\log(2k)\})$ for every $\calP$. We obtain
a matching lower bound whenever
\[
     \liminf_{x\to\infty}
        \frac{\sum_{p\le x,\ p\in\calP}\log p}{\log x}>1 .
\]
At the other extreme, if the numerator is smaller than $\log k$
at $x=k$, no such tuple on $k$ distinct roots is possible.
Remark~\ref{lb:critical} gives a set of primes for which the lower
limit is one and the estimate fails even allowing repetitions.
For unrestricted
rational witnesses we also give a construction in a single cyclic group.

\begin{theorem}\label{thm:rational}
Put $\calP_k=\{p:p\le2\log k\}$. For large $k$,
\begin{equation}\label{eq:rational}
 (c k\log\log k)^k\le R_{\calP_k}(k)\le R(k)
       \le (Ck\log\log k)^k .
\end{equation}
The lower bound holds for distinct roots of a common squarefree
order $m\asymp k\log\log k$, where common order means the least
common multiple. Uniformly in $\calP$,
\begin{equation}\label{eq:rhoR}
       R_{\calP}(k)\le k!\big(C\rho_{\calP}(\log(2k))\big)^k.
\end{equation}
There exists $C_{\calP}$ such that $R_{\calP}(k)\le k!C_{\calP}^k$
for all $k$ exactly when $\sum_{p\in\calP}1/p<\infty$.
\end{theorem}

\subsection{Arbitrary fixed complex coefficients}

\begin{theorem}\label{thm:complex}
There is an absolute constant $C>0$ such that, for every $k\ge2$
and every $a_1,\ldots,a_k\in\C^\times$, the set of nondegenerate
solutions of \eqref{eq:basic} is finite and
\begin{equation}\label{eq:complex}
                   M(a_1,\ldots,a_k)\le k!C^k .
\end{equation}
\end{theorem}

In particular $M_{\calP}(k)\le M(k)\le k!C^k$ for every set of
primes $\calP$. The ordered estimate in Theorem~\ref{thm:fixed}
also holds with $n!C^n$ for arbitrary complex coefficients. Indeed,
for a nonzero target $\beta$ append the term $-\beta$ with root
$1$. A proper vanishing subsum using this term would have a
nonempty vanishing complement. Apply \eqref{eq:complex} with
$k=n+1$ and absorb the factor $n+1$ into the exponential.
For $\beta=0$ there are no admissible representations of positive
length.

To state the numerical bounds put
\[
 C_{\rm opt}=\sup_{k\ge2}\left(\frac{M(k)}{k!}\right)^{1/k}.
\]
Thus $C_{\rm opt}$ is the least constant in \eqref{eq:complex}.

\begin{theorem}\label{thm:constants}
There exists a sequence of positive integers $(a_i)_{i\ge1}$ for which
\begin{equation}\label{eq:constants}
 2e^\gamma\le
 \liminf_{k\to\infty}
       \left(\frac{M(a_1,\ldots,a_k)}{k!}\right)^{1/k}
 \le C_{\rm opt}\le 2^{494}.
\end{equation}
For the two growth constants of Theorem~\ref{thm:growth} we have
$\lambda\ge\lambda_{\rm ord}>7709/2500=3.0836$.
\end{theorem}

For every $0<b<2e^\gamma$,
a fixed periodic sequence already gives a lower limit greater
than $b$. Theorem~\ref{seq:periodic} allows any sufficiently long
period of distinct positive integers containing $1$. To attain
the lower bound in \eqref{eq:constants} with one sequence we let
the set of coefficients grow, controlling the count at every
intermediate length.

It follows that
\begin{equation}\label{eq:comparison}
 \log\frac{M(k)}{k!}=\Theta(k),\qquad
 \left(\frac{R(k)}{M(k)}\right)^{1/k}\asymp\log\log k .
\end{equation}
The first assertion follows from \eqref{eq:equal} and
\eqref{eq:complex}, and the second from \eqref{eq:rational}
and the first. In particular $\log M(k)=k\log k+O(k)$.
Theorems~\ref{thm:height} and~\ref{thm:rational} show that
$H=\ceil{\log k}$ suffices for the variable integer coefficients
to reach the order of $R(k)$ after taking $k$th roots.

\subsection{Comparison with earlier bounds}
Schlickewei~\cite{Sch} proved a uniform bound for arbitrary complex
coefficients. After moving the last term to the right and dividing by
$-a_k$, the bound of Evertse~\cite[pp.~45--46]{Evertse} becomes
$k^{3k^2}$. In their study of linear equations in multiplicative groups,
Evertse, Schlickewei and Schmidt~\cite[p.~809]{ESS} noted the lower bound
$(k-1)!$ for prime $k$, obtained by permuting the nontrivial $k$th roots.
They raised the question of the dependence on the number of variables.
Equation~\eqref{eq:comparison} gives the logarithmic main term in
the case of rank zero, where every coordinate is a root of unity.

For rational coefficients, Mann~\cite{Mann} and
Conway and Jones~\cite[Theorem~5]{CJ} constrain the common order $m$
to be squarefree with $\sum_{p\mid m}(p-2)\le k-2$. The order estimate
in \cite[p.~45]{Evertse} bounds $m$ by $\exp(O(\sqrt{k\log k}))$.
Summing $m^{k-1}$ over all integers up to that bound gives
$R(k)\le\exp(O(k^{3/2}\sqrt{\log k}))$. Schwartz, Solymosi and
de Zeeuw~\cite[Corollary~3.3]{SSZ} also give a direct bound for
tuples admitting rational coefficients and a prescribed nonzero sum.
A minimal vanishing sum for \emph{given} coefficients can have a
space of rational relations of dimension larger than one. For
example $1+1-2=0$ has this property. For the distinction see
Lenstra~\cite[pp.~256--257]{Lenstra}. Martin and Reiner~\cite{MR}
describe the corresponding matroids.

\subsection{How the proofs fit together}
The proof of Theorem~\ref{thm:fixed} adjoins primes one at a time.
The row sums are determined up to a common translation. We bound
its high moments by applying a correlation inequality on a torus
and the dimension theorem of Gowers, Green, Manners and Tao~\cite{GGMT}
to a rectangle of four differences.

For the sharp colouring theorem, bounds for sublattices of the
relation lattice and a Gaussian estimate of Letwin, Reis and
Rothvoss~\cite{LRR} restrict the possible supports. We first force
every relation on large primes to meet all the prescribed labels.
Two disjoint rectangles on the remaining coordinates turn those
labels into a partition with the required number of colours.

For variable coefficients we count projections onto the large primes.
On the other coordinates we sample conjugates along two arithmetic
directions. Interpolation bounds the number of rows whose sums lie
in a given rational subspace. An affine lattice keeps the coefficient
choices compatible across rows.

For fixed complex coefficients we sample many solutions and rotate
each row independently. Once we know the column multiplicities, it
remains to recover which entries came from the same row. Give each
row a random binary label. The entropy form of the polynomial
Freiman--Ruzsa theorem leads to a partition of the entries into blocks.
For the true label, the zero sum condition limits the entropy of
the block sums. For other labels, independent rotations usually make
each new sum easy to detect. This difference bounds the cost of
recovering the rows by a constant per entry, apart from their order.

The lower bounds start with sums of bounded integer combinations of
the $m$th roots. An ellipsoid in $\varphi(m)$ dimensions bounds
the number of possible sums. When $m$ is a product of small primes
the volume estimate introduces $e^{-\gamma}/2$. Deleting minimal
vanishing subsums then forces a large family with one common sum.
We balance the frequencies of the coefficients or, for equal
coefficients, count the short vanishing sums directly.

\subsection{Reading the results separately}
Part~II uses only Lemma~\ref{lem:invariant} from Part~I for the
sharp asymptotic. For Theorems~\ref{thm:height} and~\ref{thm:rational}
one may start at Section~\ref{sec:concentration}. Part~IV is
independent of Parts~I--III. In Part~V only
Section~\ref{eqnew:section} needs the growth theorem from Part~I.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}clp{.59\linewidth}@{}}
\toprule
Theorem & Subject & Main steps\\
\midrule
\ref{thm:fixed} & Prescribed sums
 & Correlation \eqref{m:correlation}, entropy loss \eqref{m:grid},
 moments \eqref{m:moment}, field reduction in Section~\ref{m:field}.\\
\ref{thm:growth} & Growth rates
 & Independent expansions in Section~\ref{sec:growth} and the
 certificate in Section~\ref{sec:certificate}.\\
\ref{thm:colour} & Colouring
 & Corollary~\ref{cor:dechamps}, packing \eqref{col:packing},
 Proposition~\ref{prop:rough} and Section~\ref{col:rectangles}.\\
\ref{thm:height} & Bounded height
 & Propositions~\ref{prop:scalar} and~\ref{h:projection},
 Section~\ref{h:coefficients} and Theorem~\ref{lb:restricted}.\\
\ref{thm:rational} & Rational witnesses
 & Theorem~\ref{thm:space}, the cutoff in Section~\ref{h:length}
 and the bases in Section~\ref{sec:bases}.\\
\ref{thm:complex} & Complex coefficients
 & The array in \eqref{uc:1}, the partitions in
 Section~\ref{uc:partition}, the rotation estimate \eqref{uc:21}
 and the bound \eqref{uc:23}.\\
\ref{thm:constants} & Numerical bounds
 & Section~\ref{uc:code} for the upper bound and
 Sections~\ref{seq:section}--\ref{eqnew:section} for the two lower bounds.\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Theorems~\ref{thm:fixed}--\ref{thm:complex} have complete Lean proofs.
The \hyperref[sec:formal]{verification notes on
page~\pageref*{sec:formal}} link the six statements to their proofs.
The refinements in Theorem~\ref{thm:constants} are proved in the text.

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\division{I}{Minimal sums and fixed coefficients}

\section{From sums to finite colourings}\label{sec:quick}
Consider a hypergraph with finite edges. A colouring is proper if
each edge contains two vertices of different colours. We will use
the following counting argument twice.

\begin{lemma}\label{lem:hypercolour}
Let $A$ be a positive integer. Suppose that every edge has at least
two elements and that for every $j\ge2$ at most $A^{j-1}$ edges of
size $j$ contain any given vertex. There is a proper colouring with
$4A$ colours, even for an infinite vertex set.
\end{lemma}
\begin{proof}
On a finite set $S$ let $Z(S)$ count colourings that are proper on
every edge contained in $S$. We claim that for each $v\in S$,
\[
                    Z(S)\ge 2A\,Z(S\setminus\{v\}).
\]
Prove this by induction on $|S|$, with $Z(\varnothing)=1$.
There are $4A\,Z(S\setminus\{v\})$ extensions before imposing the
conditions at $v$. An extension that makes a particular edge
$e\ni v$ of size $j$ monochromatic is determined by its restriction
to $(S\setminus e)\cup\{w\}$ for a fixed $w\in e\setminus\{v\}$.
This restriction is proper. The induction hypothesis applied $j-2$
times bounds the number of these extensions by
$(2A)^{2-j}Z(S\setminus\{v\})$. Summing, we lose a factor at most
\[
               \sum_{j\ge2}A^{j-1}(2A)^{2-j}=2A.
\]
This proves the claim and gives a colouring on every finite set.
The conditions for individual edges are closed in the compact product
of the colour sets, so they hold simultaneously for some colouring.
\end{proof}

\begin{corollary}\label{cor:dechamps}
If \eqref{eq:multiset} holds with a positive integer $C$, then
$\chi_1\le8C$.
\end{corollary}
\begin{proof}
Use as edges the finite sets supporting a minimal relation with signs
$\pm1$. Every nontrivial relation with signs contains one of these.
Fix a vertex $v$ of an edge of size $j$. Normalize its sign to $+1$,
delete it and absorb the other signs into the roots. The result is
a multiset of size $j-1$ with sum $-v$ and no nonempty vanishing
subsum. Even if it has repetitions, at most $2^{j-1}$ sets can be
recovered, by choosing one sign for each occurrence. There are thus
at most $(2C)^{j-1}$ such edges at $v$. Apply
Lemma~\ref{lem:hypercolour} with $A=2C$. Two different subsets of
one colour having the same sum would give a signed relation after
deleting their intersection.
\end{proof}

There is also a useful finite obstruction. Ramsey and Graham
\cite[Lemma~7.2]{GR} proved that a dissociated subset of $\mu_{105}$
has size at most $52$. Since $\mu_{210}=\mu_{105}\sqcup(-\mu_{105})$,
a dissociated set in $\mu_{210}$ has the same bound. It contains no
opposite pair, and changing individual signs to move its members
into $\mu_{105}$ preserves dissociation. Hence $4\cdot52<210$
implies $\chi_1\ge5$. In fact $\chi_1(\mu_{210})=5$, since the
basis argument in Section~\ref{col:finitegroup} gives
$\ceil{210/\varphi(210)}=5$ colours.

\section{Weights on a product of prime coordinates}\label{sec:weights}
We prove \eqref{eq:multiset} in a weighted form. This will give the
fixed coefficient assertion of Theorem~\ref{thm:fixed} with no
dependence on the height of the coefficients. The use of lists of
integers in place of primes below is needed for the induction on moments.

\subsection{The lattice and its Fourier coefficients}
Let $L$ be a free abelian group generated by a finite nonempty list
of nonzero elements $a_j$. Attach to the labels $j$ positive weights
$w_j$ of sum one. Distinct labels may stand for equal vectors.
For a finite list $B$ of integers $b\ge3$, repetitions allowed, put
\[
 m_B=\prod_{b\in B} b,\quad d_B=\prod_{b\in B}(b-1),\quad
 P_B=\bigotimes_{b\in B}(I_b-\mathbf1\mathbf1^{\mathsf t}/b),
 \qquad \Lambda_B=L\otimes_{\Z}P_B\Z^{m_B}.
\]
The empty list gives $\Lambda_\varnothing=L$. A single projection
has its first $b-1$ columns as a lattice basis, and the last column
is the negative of their sum. Thus adjoining an axis $q$ gives the
model
\begin{equation}\label{m:quot}
        \Lambda_{B,q}\simeq\Lambda_B^q/
                         \{(v,\ldots,v):v\in\Lambda_B\}.
\end{equation}
When the axes are distinct primes, the same relation on each axis
holds for the powers of $\zeta_b$, and the field degrees multiply.
This will let us work in $\Lambda_B$ before passing to actual roots.

Write $u_i$ for the columns of $P_B$. Allow the terms
$\pm a_j\otimes u_i$, with the sign, label and position recorded.
Fix $0<t<1/4$. Give each occurrence weight $tw_j$ and multiply the
weights of occurrences in a multiset. Let $F_B(v)$ be the total weight
of all multisets of sum $v$, including the empty multiset at zero. Put
\[
 f_B(v)=\frac{F_B(v)}{F_B(0)},\qquad
 \ell_B(v)=-\log f_B(v),\qquad
 E_B(r)=\sum_{v\ne0}f_B(v)^r .
\]
We use positive integral $r$. Denote by $\chi_v$ the character
indexed by $v$ on the compact dual torus of $\Lambda_B$.
Expansion of geometric series gives $F_B$ as the Fourier coefficients
of the strictly positive function
\[
              \Phi=\prod_{i,j}|1-tw_j\chi_{a_j\otimes u_i}|^{-2}.
\]
The logarithm of $\Phi$ is an absolutely convergent series of real
parts of characters with nonnegative coefficients. All points of
the lattice can be represented using the two signs. Thus $f_B$ is
positive and even, $f_B(0)=1$ and $f_B\le1$ by the triangle inequality.
Moreover
\begin{equation}\label{m:mass}
  \sum_v f_B(v)\le \sum_v F_B(v)
          =\prod_j(1-tw_j)^{-2m_B}\le\exp(4tm_B).
\end{equation}
In particular the sums below are absolutely convergent.

\subsection{Two correlation inequalities}
For the moment suppress $B$ and write $\Lambda,f,\ell$.
For a rational subspace $V$ of $\Lambda\otimes\Q$ define
\[
 P_r(V)=\log\sum_{v\in V\cap\Lambda}f(v)^r,\qquad
 b(r)=\sup_{V\ne0}P_r(V)/\dim V .
\]
The subscript in $P_r(V)$ is a moment order.

On a torus consider a probability density proportional to
$\exp(\sum_j c_j\cos\chi_j)$, where $\cos\chi$ denotes the real
part of a character, $c_j\ge0$ and $\sum c_j<\infty$. The covariance
of any two real parts of characters is nonnegative. Indeed, express
it as half the expectation of the product of their differences on
two independent samples. In the Haar integral set $x=u+v$, $y=u-v$.
This surjective homomorphism preserves normalized Haar measure.
Each difference becomes $-2\sin\chi(u)\sin\chi(v)$, with $\sin$
denoting the imaginary part, and the density contributes a constant
times
\[
          \exp\left(2\sum_j c_j\cos\chi_j(u)\cos\chi_j(v)\right).
\]
On expanding the exponential each integral is a square with a
nonnegative multiplier. Absolute convergence justifies the expansion.

Apply this observation to two copies of the density from $\Phi$,
using characters with frequencies $(x,x)$ and $(y,-y)$. The product
of the two real parts expands into a half sum, whose two expectations
are equal. It follows that
\begin{equation}\label{m:correlation}
                  f(x+y)f(x-y)\ge f(x)^2 f(y)^2 .
\end{equation}
In particular, for independent copies $X,X'$ of a symmetric
finitely supported random variable,
$\E\ell(X-X')\le2\E\ell(X)$.

We also have
\begin{equation}\label{m:super}
 P_r(V+W)+P_r(V\cap W)\ge P_r(V)+P_r(W).
\end{equation}
To see this let $J=V\cap W$. In $r$ copies of the torus restrict
the product density to the subgroup annihilated by all diagonal
frequencies $(j,\ldots,j)$ for $j\in J\cap\Lambda$.
This subgroup is a torus, since the diagonal lattice is saturated
in $\Lambda^r$. After normalizing the restricted density, the
expectation at frequency $(x,\ldots,x)$ is
\[
       g(x)=\frac{\sum_{j\in J\cap\Lambda}f(x+j)^r}
                   {\sum_{j\in J\cap\Lambda}f(j)^r}.
\]
Indeed integration retains precisely those frequencies that restrict
to the trivial character. The restricted log density still has the
required cosine expansion, up to a constant. Hence
$(g(x+y)+g(x-y))/2\ge g(x)g(y)$.
Sum over representatives for $x,y$ in $V\cap\Lambda,W\cap\Lambda$
modulo $J\cap\Lambda$. Both addition and subtraction are injective
on these pairs of cosets into $(V+W)\cap\Lambda$ modulo $J\cap\Lambda$.
The terms omitted from either sum are nonnegative. Multiplication by
the squares of the denominators gives \eqref{m:super}.

\begin{lemma}\label{lem:invariant}
The tensor product over $\Q$ of the coordinate spaces of sum zero
on the axes in $B$ is irreducible under the product of the permutation
groups. In particular $b(1)\le4t m_B/d_B$.
\end{lemma}
\begin{proof}
On a single axis, subtracting a transposition from the identity
projects up to a factor onto the line spanned by $e_i-e_j$.
On all axes together the resulting pure difference tensors span
the tensor product. Hence one such operator is nonzero on any
nonzero vector. Permuting its image spans the whole space. The
empty product case is one dimensional.

Let $G$ be the product of the permutation groups and put
$D(V)=P_1(V)-b(1)\dim V$. Then $D(V)\le0$ for every $V$, including
$V=0$. By \eqref{m:super} and the dimension formula,
$D(V+W)\ge D(V)+D(W)$. Given $\eps>0$, choose $V\ne0$ with
$D(V)>-\eps/|G|$. Indeed the dimension of a subspace is bounded by the rank
of $\Lambda$, so we may approximate the supremum defining $b(1)$
within $\eps/(|G|\rank\Lambda)$.
The space $W=\sum_{g\in G}gV$ is invariant and
$D(W)\ge\sum_{g\in G}D(gV)>-\eps$ by symmetry.
Contracting the first tensor factor by a suitable rational linear
functional on $L\otimes\Q$ gives a nonzero invariant image, hence
the entire space of dimension $d_B$. Thus
$b(1)d_B\le b(1)\dim W<P_1(W)+\eps\le4tm_B+\eps$
by \eqref{m:mass}. Let $\eps$ tend to zero.
\end{proof}

The same diagonal restriction with $J=V$ gives $|g(x)|\le1$.
Thus a translate of $V$ has at most the mass of $V$. Consequently
for every rational affine subspace $A$ of dimension $h$ in
$(\Lambda\otimes\Q)^N$,
\begin{equation}\label{m:affine}
       \sum_{x\in A\cap\Lambda^N}\prod_{i=1}^N f(x_i)^r
                                  \le\exp(b(r)h).
\end{equation}
If the intersection is nonempty, project onto one coordinate and
sum over the fibres. The dimensions of the image and a fibre add
to $h$, so the result follows by induction.

\section{Entropy of four differences}\label{sec:entropy}
We use Shannon entropy $\Ent$ in nats. Given $X$ of finite support
in $\Lambda_B$ and an independent copy $X'$, put
\[
                       D(X)=\Ent(X-X')-\Ent(X).
\]
This is nonnegative by conditioning on $X'$. We first turn a bound
for sumsets into a lower bound for $D(X)$. The subsequent use of
this estimate on a conditional distribution is what permits a moment
strictly above half the length of an axis.

\subsection{Concentration in affine spaces}
For an absolute $C_0\ge1$ and every positive integer $r$,
\begin{equation}\label{m:increment}
  \Ent(X)\le C_0(1+b(r))D(X)+r\E\ell_B(X).
\end{equation}
We use the following form of the dimension theorem of Gowers,
Green, Manners and Tao \cite[Theorem~1.3]{GGMT}. If a finite nonempty
subset $A$ of an integer lattice satisfies $|A+A|\le K|A|$, there
is a subset of at least $K^{-O(1)}|A|$ points in an affine space
of dimension $O(\log K)$. We can take the rational affine span of
the subset.

Write $h=\Ent(X)$, $d=D(X)$, $s=\E\ell_B(X)$. Take $N$ independent
samples of $X$ and denote the resulting vector by $Z$. Let $Z'$
be an independent copy. By the law of large numbers there are
sets $S,T$ of probability $1-o(1)$ for $Z,Z-Z'$, respectively,
such that
\begin{align*}
 \Prob(Z=x)&=\exp(-N(h+o(1))),\qquad
        \sum_{i=1}^N\ell_B(x_i)\le N(s+o(1))\quad (x\in S),\\
 |T|&\le\exp(N(h+d+o(1))).
\end{align*}
For instance take deviations $N^{-1/4}$ for the sample means of
the negative log probabilities and of $\ell_B$. The errors are
uniform on these sets. Let $A$ consist of the $x\in S$ for which
$\Prob(Z'\in S,\ x-Z'\in T)\ge9/10$. Its probability tends to one.
For $x,y\in A$ the conditions on $Z'$ for both points hold with
probability at least $4/5$. Each possible value $z$ gives a distinct
pair $(x-z,y-z)\in T^2$ of difference $x-y$. Consequently
\[
 |A|=\exp(N(h+o(1))),\qquad
 |A-A|\le |T|^2\exp(-N(h-o(1)))\le\exp(N(h+2d+o(1))).
\]
Pl\"unnecke's inequality \cite[Theorem~1.1]{Petridis} gives
$|A+A|\le |A-A|^2/|A|$ by taking the added set to be $-A$.
The dimension theorem now puts at least $\exp(N(h-O(d)-o(1)))$
points in a common affine space of dimension $O(Nd)+o(N)$.
Each point there from $A$ has product weight at least
$\exp(-rN(s+o(1)))$. Apply \eqref{m:affine}, take logarithms,
divide by $N$ and let $N$ tend to infinity. This proves
\eqref{m:increment}.

\subsection{A gain uniform in the list of axes}
Suppose that $q$ is an integer and
\begin{equation}\label{m:list}
         \log m_B\le Dq,\qquad m_B/d_B\le D\log(2q)
\end{equation}
for a constant $D\ge1$. There are absolute $\gamma_0\in(0,1]$
and $q_*$ such that for $q\ge q_*$, upon taking $t$ sufficiently
small in terms of $D$, we have
\begin{equation}\label{m:gain}
           D(X)\ge\gamma_0\big(\Ent(X)-(q/100)\E\ell_B(X)\big).
\end{equation}
In particular the gain $\gamma_0$ can be chosen \emph{before} the
constant $D$ in the list estimate.

For a nonzero $V$ as above, restrict $f_B^{2r}$ to a finite
symmetric subset of $V\cap\Lambda_B$ containing zero. Denote the
normalizing sum by $Z$ and sample $X$ proportionally to this weight.
Then $\Ent(X)=\log Z+2r\E\ell_B(X)$. Compare the law of $X-X'$ with
the distribution proportional to $f_B^r$ on all of $V\cap\Lambda_B$.
Nonnegativity of relative entropy and \eqref{m:correlation} yield
\[
 \Ent(X-X')\le P_r(V)+r\E\ell_B(X-X')
                    \le b(r)\dim V+2r\E\ell_B(X).
\]
In \eqref{m:increment} this gives
$\log Z\le C_0(1+b(r))(b(r)\dim V-\log Z)$, after dropping
a nonnegative term. Exhaust $V\cap\Lambda_B$, divide by $\dim V$
and take the supremum to get
\[
 b(2r)\le C_0(1+b(r))\big(b(r)-b(2r)\big).
\]
If $b(r)\ge1$, then $b(r)-b(2r)\ge1/(1+2C_0)$.
By Lemma~\ref{lem:invariant}, $b(1)\le4Dt\log(2q)$.
For all sufficiently large $q$, choosing $Dt$ smaller than an
absolute constant allows enough doublings to reach $b(r)\le1$
by $r\le q/100$. Apply \eqref{m:increment} with this $r$ and take
$\gamma_0=1/(2C_0)$ to obtain \eqref{m:gain}.

\subsection{The rectangle inequality}
Consider a random matrix with finitely many possible values of the form
\[
                Z_{ij}=x_i-y_j\in\Lambda_B,\qquad 1\le i,j\le q .
\]
Assume that its law is invariant under arbitrary row and column
permutations. Let $h=\Ent(Z_{ij})$ and $s=\E\ell_B(Z_{ij})$.
In one rectangle denote the four entries by $A,B',C',D'$,
where $A-B'=C'-D'$, and set
\[
            \Delta=3h-\Ent(A,B',C',D')\ge0 .
\]
Any three entries determine the fourth. Given $(B',C')$, draw
two independent copies $A_1,A_2$ of $A$ from its conditional law,
and set $U_i=A_i-B'$. Then
\begin{align}
 \Ent(A_1-A_2\mid B',C')
 &\le\Ent(U_1-U_2\mid C')\notag\\
 &\le 2\Ent(D'\mid C')-\Ent(B'\mid C')
                     +2I(A;B'\mid C')\notag\\
 &\le h+2\Delta .\label{m:copy}
\end{align}
Indeed $\Ent(U_1,U_2\mid C')\le2\Ent(D'\mid C')$.
After giving the difference and $C'$, their residual joint entropy
is at least $\Ent(B'\mid A_1,A_2,C')$, as is seen by also
revealing $A_1,A_2$. Conditional independence gives
$I(B';A_1,A_2\mid C')\le2 I(B';A\mid C')$ by the chain rule.
Finally the middle bound in \eqref{m:copy} equals
\[
 2\Ent(D'\mid C')+\Ent(B'\mid C')+2\Ent(A\mid C')
                         -2\Ent(A,B'\mid C').
\]
The positive terms sum to at most $5h$, and
$\Ent(A,B'\mid C')=2h-\Delta$.

Apply \eqref{m:gain} to the conditional law for each value of
$(B',C')$ and average. Since
${\Ent(A\mid B',C')}\ge h-\Delta$, comparison with \eqref{m:copy}
gives
\begin{equation}\label{m:rectangle}
       \Delta\ge\theta(h-qs/100),\qquad
                      \theta=\frac{\gamma_0}{3+\gamma_0}.
\end{equation}
The strict positivity of $\theta$ matters here.

View the matrix as differences on a complete bipartite graph.
Choose $l=\floor{q/2}$ vertex disjoint rectangles and join the
components, including any two leftover vertices, by bridges to
make a connected graph. There are $2q-3l-1$ bridges. Knowing the
differences on a connected graph determines every difference by
addition along paths. Subadditivity of entropy gives
\[
                 \Ent(Z)\le(2q-1)h-l\Delta.
\]
Put
\begin{equation}\label{m:order}
         r=\floor{(1+\theta/32)q/2}.
\end{equation}
Comparison with the probability measure proportional to $f_B^r$
gives $h\le rs+\log(1+E_B(r))$. Since $2l\ge q-1$,
$2q-1-l\theta\le(2-\theta/2)q$. Thus
\begin{equation}\label{m:grid}
 \Ent(Z)-q^2s\le 2q\log(1+E_B(r))-\tfrac{\theta}{5}q^2s .
\end{equation}
Here $(1-\theta/4)(1+\theta/32)+\theta/200\le1-\theta/5$.
For any finite family of such matrices closed under row and column
permutations, take the probabilities proportional to
$\prod_{i,j}f_B(Z_{ij})$. The left side of \eqref{m:grid} is exactly
the logarithm of the sum of these weights. Consequently a pointwise
lower bound for the mean cost $q^{-2}\sum_{i,j}\ell_B(Z_{ij})$
can be substituted for $s$ on the right. The estimate extends by
invariant finite exhaustion to countable families of matrices.

\section{The moment induction}\label{sec:moments}
We require a uniform estimate for $\sum_{v\ne0}f_B(v)^p$ when $p$
is the next prime. To prove it, we will also use this estimate for
lists containing composite and repeated entries. The parameter $t$
in the original weights will be chosen once for all lists.

\subsection{Lists obtained by merging axes}
Start with any finite list of distinct odd primes. Permit permutations
and deletions, and permit replacing the two largest entries $p\ge q$
by a single integer $r$ with
\begin{equation}\label{m:merge}
           a q\le r\le q,\qquad a=\tfrac12+\theta/128.
\end{equation}
Only perform a replacement when $q$ is sufficiently large, so that
\eqref{m:order} is an allowed choice and $r\ge3$. All bounds count
each occurrence of a length.

We claim that \eqref{m:list} holds for all resulting lists $B$,
whenever $q\ge\max B$, with an absolute $D$. Choose $\delta>0$
so that $a^{-1-\delta}\le2$ and put $w(x)=x^{-1-\delta}$.
At a fixed threshold $x\ge3$ follow the sum of $w(b)$ over
entries $b\ge x$. If a merger increases this sum then $r\ge x$
and the increase is at most
\[
          w(r)-w(p)-w(q)\le w(q)-w(p).
\]
The maximum $M$ of the current list, taken to be one on the empty
list, decreases weakly. After the merger it is at most $q$.
Hence the increase is at most the increase in $w(\max\{x,M\})$.
The total possible increase over the initial sum is at most $w(x)$.
Chebyshev's bound on the number of primes, summed over dyadic
intervals, bounds the initial sum by $O_\delta(x^{-\delta}/\log x)$.
There are consequently $O_\delta(x/\log x)$ current axes of lengths
in $[x,2x)$, and $\log m_B=O_\delta(M)$.

Every surviving axis created by merging has length at least $M/2$,
as it had at least half the new maximum at its creation.
The contribution of all such axes to $\prod b/(b-1)$ is bounded by
an absolute constant by the preceding count. The original axes give
at most $O(\log(2M))$ by Mertens' theorem \cite{MV}. This gives $D$,
with the empty list included. There is no circular choice of constants,
since $\theta$ in \eqref{m:rectangle} was independent of $D$.

\subsection{The recurrence at zero}
Fix a representative $y=(y_1,\ldots,y_q)$ of a class in
\eqref{m:quot}. Separation of its $q$ slices gives
\begin{align}
 R(y)&=\sum_{x\in\Lambda_B}\prod_{j=1}^q f_B(x-y_j),\notag\\
 f_{B,q}([y])&=R(y)/(1+E_B(q)),\qquad
 F_{B,q}(0)=F_B(0)^q(1+E_B(q)).\label{m:rec}
\end{align}
Indeed every multiset splits in just one way according to the final
digit, and the resulting sums are determined up to a common translation.
Evenness permits either sign of the difference.

\begin{proposition}\label{m:main}
There are absolute $A\ge 1000(D+1)$ and $t>0$ such that, for every
allowed list $(Q,p)$ with maximal entry $p$,
\begin{equation}\label{m:moment}
 E_Q(p)\le m_Q^3\exp(-(A-\eta_Q)p),\qquad
       \eta_Q=\sum_{b\in Q}\exp(-Ab/20)\le1 .
\end{equation}
In particular $E_Q(p)\le\exp(-0.99Ap)$.
\end{proposition}

\begin{proof}
First choose $A$ large enough for the bound on $\eta_Q$ by the
dyadic count above. The last assertion follows from
$\log m_Q\le Dp$. We argue by induction on the number of entries
of $(Q,p)$. Choose a fixed threshold $q_0\ge q_*$ sufficiently large
in terms of $\theta,D,A$ for the inequalities below. When $Q$ is
empty or $\max Q\le q_0$, \eqref{m:mass} gives
\[
 E_Q(p)\le\left(\sum_{v\ne0} f_Q(v)\right)^p
        \le\big(\exp(4t\exp(Dq_0))-1\big)^p .
\]
Choose $t$ small enough that the quantity in parentheses is at most
$e^{-A}$ and \eqref{m:gain} holds. These are the only restrictions on
$t$.

In the induction step let $Q=(B,q)$, $q=\max Q>q_0$. Write $f=f_B$
and choose $r$ by \eqref{m:order}. Increase $q_0$ so that
\eqref{m:merge} holds and $r\le3q/4$.

\paragraph{Insertion below the maximum.}
The list $(B,r)$ is shorter by one merger, but $r$ may be smaller
than some entries of $B$. Nevertheless
\begin{equation}\label{m:insert}
                         E_B(r)\le e^{-0.45Aq}.
\end{equation}
Indeed use \eqref{m:rec} to write
\[
 \log(1+E_B(r))=\log F_{B,r}(0)-r\log F_B(0).
\]
Expand the two terms by appending entries in nondecreasing order,
inserting $r$ before the first equal entry. The contribution of the
common prefix cancels, since every subsequent appended entry multiplies
the preceding log mass by its length. The remaining subtracted terms
are nonnegative. Each positive term has the form
\[
            \log(1+E_{\rm prefix}(d))\prod_{\rm suffix} b
                          \qquad (d\ge r)
\]
where the prefix ends just before $d$ and the suffix starts just after it.
Each prefix with its next entry is a shorter allowed list. Induction
bounds the logarithm by $e^{-0.99Ad}$. The suffix products starting
with the one after the insertion have sum at most $2m_B$, since
each successive product drops by a factor at least two. Thus
$\log(1+E_B(r))\le2m_B e^{-0.99Ar}$.
Use $r\ge q/2$ and $\log m_B\le Dq$ to get \eqref{m:insert},
allowing a further factor two to undo the logarithm.

\paragraph{A pointwise bound.}
For every $v\in\Lambda_B\setminus\{0\}$,
\begin{equation}\label{m:point}
                              f(v)\le e^{-0.9A}.
\end{equation}
For empty $B$ use the base estimate. Otherwise write $B=(B',d)$
with $d=\max B$. In \eqref{m:rec} two coordinates of a representative
of $v$ are different. At least one of their differences with a
common translate is nonzero. Sum separately on these two events
and apply H\"older with all exponents $d$, restricting that one
factor to nonzero arguments. Omitting the denominator gives
\[
 f(v)\le2E_{B'}(d)^{1/d}(1+E_{B'}(d))^{(d-1)/d}\le e^{-0.9A}.
\]

\paragraph{Classes with a frequent value.}
Sum $R(y)^p$ over all nonconstant classes, using the denominator in
\eqref{m:rec} only through its lower bound one. Suppose a value
occurs at least $3q/4$ times. Translate it to zero and fix the $l$
remaining positions, $1\le l\le q/4$. By Minkowski's inequality,
separating $x=0$ from $x\ne0$ in $R(y)$,
\begin{equation}\label{m:heavy}
 \left(\sum_y R(y)^p\right)^{1/p}
      \le E_B(p)^{l/p}+E_B(q-l)(1+E_B(p))^{l/p}.
\end{equation}
For the second term one extends each of the $l$ sums to the entire
lattice after fixing $x$. Put $u=m_B^{3/p}e^{-A+\eta_B}$.
Deletion of $q$ gives $E_B(p)\le u^p$. Since $q-l\ge r$, the
second term in \eqref{m:heavy} is at most $2e^{-0.45Aq}$
by \eqref{m:insert} and monotonicity. We have $u^l\ge e^{-Aq/4}$.
Thus the whole right side is at most
\[
 u^l\exp(e^{-Aq/20})\le (m_B^{3/p}e^{-A+\eta_Q})^l .
\]
Here $\eta_Q=\eta_B+e^{-Aq/20}$, including when $q$ already occurs
in $B$. Set $z=m_B^3e^{-(A-\eta_Q)p}$. We have $qz\le1$.
The contribution with all choices of positions is at most
$\sum_{1\le l\le q/4}\binom ql z^l\le e^{qz}-1\le2qz$.

\paragraph{All other classes.}
First take the $q$th power. Expanding $\sum_{[y]}R(y)^q$ over
the remaining classes gives precisely the weight of the matrices
$Z_{ij}=x_i-y_j$ in this case. Every matrix occurs once, since
the vertex labels are recovered up to one common translation.
In each row at least $q/4$ entries are nonzero. Thus
\eqref{m:point} gives mean cost at least $0.9A/4$.
The family is invariant under both permutation groups. Apply
\eqref{m:grid}, first to invariant finite truncations, to get
\[
 \log\sum_{[y]}R(y)^q
     \le 2q e^{-0.45Aq}-(0.9\theta/20)Aq^2\le-2Aq
\]
for sufficiently large $q$, with the empty case immediate. Since
$p\ge q$, the $\ell^p$ norm is bounded by the $\ell^q$ norm.
These classes contribute at most $e^{-2Ap}\le z$ to the $p$th
power sum. Together the bounds give $(2q+1)z\le q^3z$, proving
\eqref{m:moment}. All lower bounds on $q_0$ used here were independent
of $t$, completing the induction.
\end{proof}

\subsection{Removing multisets with a zero subsum}
Now use only lists of distinct odd primes in increasing order.
Let $G_B(v;u)$ be the sum of the weights of multisets of sum $v$
with no nonempty vanishing subsum, with weight $uw_j$ per occurrence.
Thus $G_B(0;u)=1$. For an absolute $\rho>0$ we claim
\begin{equation}\label{m:zero-free}
                       G_B(v;\rho)\le f_B(v)\le1.
\end{equation}
For the empty list of axes take $u=t/2$. Each representation
of a nonzero value loses at least a factor two, and
$F_\varnothing(0)\le2$ by our choice of $t$. The claim holds at
zero as well. If $u$ works on $B$, append a prime $p$ and put
$u'=u/(1+E_B(p))$. At a nonzero target each multiset has at least
one term and every slice has no nonempty vanishing subsum.
Hence by \eqref{m:rec}
\[
 G_{B,p}([y];u')\le
    \frac{\sum_x\prod_{j=1}^p G_B(y_j-x;u)}{1+E_B(p)}
                         \le f_{B,p}([y]).
\]
The zero target still has just the empty representation. The product
of the reductions leaves at least
$\rho=(t/2)\exp(-\sum_{j\ge3} e^{-0.99Aj})>0$ by
Proposition~\ref{m:main}. This proves \eqref{m:zero-free}.

\subsection{Passing to a coefficient field}\label{m:field}
\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Let $E$ and $c$ be as in the theorem. For a finite nonempty list
of types $a_j\in E^\times$ and weights $w_j>0$ of sum one,
consider all multisets $\mathcal U_n(\beta)$ of pairs $(j,\xi)$ of
size $n$, with $\xi\in\muu$, total value $\sum a_j\xi=\beta$
and no nonempty vanishing subsum. We prove
\begin{equation}\label{m:weighted}
       \sum_{S\in\mathcal U_n(\beta)}
                  \prod_{(j,\xi)\in S}w_j\le(c/(2\rho))^n
\end{equation}
with all products taken with multiplicity. It suffices to bound
any finite family, so we may put all roots in $\mu_M$ with $c\mid M$.

Let $B$ consist of the prime divisors of $M$ that do not divide $c$,
$m=m_B$ and $R=cm$. Put $K=E\K c$. The image of
$\Gal(E\K M/E)$ on $\K M$ has fixed field $E\cap\K M\subseteq\K c$,
so it contains all automorphisms fixing $\K c$. The same holds for
$R$. Consequently
\[
 [E\K M:K]=[\K M:\K c],\qquad [E\K R:K]=[\K R:\K c]=\varphi(m),
 \qquad [E\K M:E\K R]=M/R .
\]
For the last equality $R$ and $M$ have exactly the same prime
divisors. One representative from each coset of $\mu_R$ in $\mu_M$
gives a basis over $E\K R$, since these representatives span and
have the required number. The products of nontrivial $p$th roots,
one for each $p\mid m$, give a basis over $K$ in $E\K R$,
again by spanning and the degree.

Choose one $\epsilon$ from each antipodal pair in $\mu_c$. Inside
the coset with representative $b$, every root has a unique expression
$b(\pm\epsilon)\xi$ with $\xi\in\mu_m$. Take $L$ to be the additive
group generated by the $a_j\epsilon$ and the weight of the new type
$(j,\epsilon)$ to be $2w_j/c$. This is a free abelian group of finite
rank, and the new weights sum to one. After division by $b$ the above
basis identifies the additive relations exactly with those in
$\Lambda_B$. The sum in each coset is determined by $\beta$.
For each such sum \eqref{m:zero-free} bounds the total weight by one.
Multiply these bounds over the cosets and keep the terms of degree $n$
to obtain \eqref{m:weighted}.

Taking one label with $a_1=1$ and $c=2$ gives
\eqref{eq:multiset}. For the ordered count give each position $i$
its own label of weight $1/n$, even when some coefficients coincide.
The multiset of pairs $(i,z_i)$ determines the tuple and has weight
$n^{-n}$. By \eqref{m:weighted} the count is therefore at most
$(cn/(2\rho))^n\le n!\,(ec/(2\rho))^n$.
For \eqref{eq:basic} move the last term to the right.
\end{proof}

\section{Existence of growth constants}\label{sec:growth}

Assume that $\calP$ contains $2,3$ and satisfies
\begin{equation}\label{g:capacity}
      \frac1x\prod_{\substack{p\in\calP\\p\le x}}(p-1)
                                  \longrightarrow\infty.
\end{equation}
All primes together satisfy this condition. So does any set with
$\liminf_{x\to\infty}\Theta_{\calP}(x)/\log x>1$, where
$\Theta_{\calP}(x)=\sum_{p\in\calP,\,p\le x}\log p$, by Mertens'
theorem. Write $\Mone^{\calP}$ for the ordered count restricted to
$\mu(\calP)$. Let $\mathcal U_n$ consist of the multisets $S$ of $n$
members of $\mu(\calP)$ which sum to $1$ and have no nonempty submultiset
of sum zero. With multiplicities denoted by $\nu_S(\xi)$ set
\[
     u_n=|\mathcal U_n|,\qquad
     v_n=\sum_{S\in\mathcal U_n}\ \prod_\xi \frac{1}{\nu_S(\xi)!}.
\]
Appending $-1$ and negating gives a minimal vanishing sum with a marked
term $1$. A class can be marked in at most $n+1$ ways. Conversely any
marked sum gives such an $S$. Thus
\begin{equation}\label{eq:weight}
      N_{\calP}(n+1)\le u_n\le(n+1)N_{\calP}(n+1),\qquad
      \Mone^{\calP}(n+1)=n!\,v_n.
\end{equation}

\begin{theorem}\label{thm:limits}
For $c_n=u_n$ or $v_n$ the limit
\begin{equation}\label{eq:limit}
        \Lambda_c=\lim_{n\to\infty} c_n^{1/n}
                    =\sup_{n\ge1}c_n^{1/n}
\end{equation}
exists and is finite. Moreover
\begin{equation}\label{g:critical}
                    \sum_{n\ge1} c_n\Lambda_c^{-n}\le1 .
\end{equation}
Consequently $N_{\calP}(k)^{1/k}$ and
$(\Mone^{\calP}(k)/(k-1)!)^{1/k}$ have finite limits
$\Lambda_u$ and $\Lambda_v$, respectively.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:fixed} we have $v_n\le u_n\le C^n$.
The construction uses the following elementary operation. Given a
cyclotomic field $E$ and roots $a_1,\ldots,a_m$ independent over $E$
with sum one, put an arbitrary $S_j\in\mathcal U_{n_j}$ with entries
in $E$ on each $a_j$ and take the multiset union of $a_jS_j$.
Assume the $a_j$ lie in $\mu(\calP)$. This union has sum one.
Every zero subsum would give a zero subsum separately in each group.
The lines $a_j E$ are distinct, so the $S_j$ are recoverable, and
both the unweighted and the factorial weights multiply.

Fix $d\ge2$ with $c_d>0$ and choose a cyclotomic field $E$ containing
$\mu_6$ and all entries of $\mathcal U_d$. There are only finitely
many by the bound just proved. For large $n$ put $m=\ceil{n/d}+d$.
We can choose $m'=m+o(n)$ roots of sum one in $\mu(\calP)$ that
are independent over $E$. Indeed, omit all primes dividing the
conductor of $E$ and take successive remaining primes in $\calP$
up to the first one for which the product of $p-1$ reaches $m$.
That last prime is $o(n)$ by \eqref{g:capacity}, applied at any
fixed positive multiple of $n$. Start with $1$. At each prime $p$,
replace each old term $a$ by the $p-1$ terms $-a\zeta_p^j$ for
$1\le j<p$, stopping as soon as the number reaches $m$. Each
replacement preserves the sum and adds $p-2$ terms. The old terms
remain independent over $E(\mu_p)$ because the new prime is coprime
to the old conductors. Grouping by old terms, the nontrivial $p$th
roots are independent over $E$. This proves the assertion, including
a partially completed final step.

Write $n-m'=(d-1)l+b$ with $0\le b<d-1$. Then $l=n/d+o(n)$
and $m'-l=(dm'-n+b)/(d-1)\ge d$. Use $l$
arbitrary members of $\mathcal U_d$, then $b$ copies of
$\{-\zeta_3,-\zeta_3^2\}$, and fill the rest with $\{1\}$. Both
fillers have weight one. The operation gives $c_n\ge c_d^l$.
Taking the lower limit and then the supremum over $d$ proves
\eqref{eq:limit}, since $c_1=c_2=1$.

Let $H$ be the weighted counting polynomial of a nonempty finite
subfamily of $\bigcup_{n\ge1}\mathcal U_n$, and let $D=\deg H$.
For arbitrarily large primes $P\in\calP$ outside the conductor
of the field generated by its entries, use the $h=P-1$ independent
directions $-\zeta_P^j$, $1\le j<P$. Recoverability and multiplicativity
give $[x^n]H(x)^h\le c_n$. By \eqref{eq:limit},
\[
 H(\Lambda_c^{-1})^h
 \le \sum_{n=1}^{Dh} c_n\Lambda_c^{-n}\le Dh.
\]
Taking $h$th roots gives $H(\Lambda_c^{-1})\le1$. Exhausting the
families proves \eqref{g:critical}. The last assertions follow
from \eqref{eq:weight}.
\end{proof}

\section{A construction with all coefficients one}\label{sec:construction}
Our goal is a finite family of \emph{sets} in the preceding construction
with counting polynomial $F$ such that $F(20/59)>1$. Each such set
has factorial weight one. Theorem~\ref{thm:limits} then gives both
growth constants strictly larger than $59/20$. We use one rule
at every odd prime and add two families at the prime seven.

\subsection{Splitting a marked member}\label{sec:marked}
Begin with the single set $\{1\}$. Process successive odd primes,
keeping all the old sets at each step. Before a prime $p$ is used,
the old sets belong to a cyclotomic field $E$ of conductor prime to
$p$. Choose one old set $S$, mark $u\in S$, and choose independently
old sets $S_j$ for $1\le j<p$, requiring at least one of these sets to
be $\{1\}$. Form
\begin{equation}\label{eq:marked}
            (S\setminus\{u\})\ \cup\
              \bigcup_{j=1}^{p-1}(-u\zeta_p^j)S_j .
\end{equation}
The groups are disjoint by their $p$-primary components. Their sum
is one. In a zero subsum the coefficients of $1,\zeta_p,\ldots,
\zeta_p^{p-1}$ in $E$ must all be equal. The singleton group forces
the common coefficient to be $0$ or $-u$. The latter would give a
zero subsum of $S$ upon restoring $u$. In the former case each selected
subset is empty. Thus the new set belongs to the required family.

A nonzero row index $j$ recovers $-u$ by summing that row and dividing
by $\zeta_p^j$. It then recovers $S_j$, and the zeroth row together
with $u$ recovers $S$. The nonzero rows also distinguish the result
from every old set. Thus the exact update for the counting polynomial
is
\begin{equation}\label{eq:gen}
       F\ \longleftarrow\
        F+F'\big(F^{p-1}-(F-x)^{p-1}\big),\qquad F_{\rm initial}=x .
\end{equation}
The derivative marks one of $|S|$ members and removes it.

\subsection{Two further choices of row sums at the prime seven}\label{sec:extra}
Here is a small extension of \eqref{eq:gen}, using roots in $\mu_{30}$
before the seventh roots are adjoined. Put $\omega=\zeta_3$.
We use six values $\beta=1+b\eta$, of two types,
\[
 \begin{array}{c|cc}
       & b & \eta\\ \hline
   1 & 1 & \zeta_5^i,\quad i=1,2\\
   2 & -\omega & \zeta_5^i,\quad i=1,2,3,4 .
 \end{array}
\]
Their absolute values are pairwise distinct and different from one.
Indeed the arguments of $b\eta$, taken up to sign in $[0,\pi]$, are
$72,144,12,84,156,132$ degrees, respectively.

For each $\beta$ we specify a family of sets of sum $\beta$ without
a nonempty zero subsum. Write $H_i$ for its counting polynomial by
size in type $i$ and $B_i$ for the subfamily having a subset of sum
one. Both contain the unique two element set $\{1,b\eta\}$. With
$A=x+x^2$, the families used below give
\begin{align}
 H_1&=A^2+A^3+2(A^2-x^4)(A^3-x^6),&
 B_1&=A^2+4x^3(A^3-x^6),\label{eq:type1}\\
 H_2&=A^2+2A^4,& B_2&=A^2+2x^2 A^3 .\label{eq:type2}
\end{align}

To verify these formulas sort a set into five columns $\eta^j C_j$,
$0\le j<5$, with $C_j\subseteq\mu_6$. The five column sums before
multiplication by $\eta^j$ are prescribed to be
\[
                         (1+t,b+t,t,t,t).
\]
A zero target is represented by the empty set. Each nonzero target $v$
below is a sixth root, represented either by $\{v\}$ or by
$\{-\omega v,-\omega^2 v\}$. The column sum determines the target,
so different choices of $t$ cannot give the same set. Let $D_j$ be the
set of subset sums of $C_j$, including zero. A nonempty zero subsum
is absent precisely when $\bigcap_j D_j=\{0\}$, since no single
column has a nonempty zero subsum. A subset of sum one exists precisely
when $(D_0-1)\cap D_1\cap\cdots\cap D_4$ is nonempty. Both tests follow
from the unique relation among the five powers of $\eta$ over $\K6$.

For $t=0$ both types contribute $A^2$ to both counts.
In type 1 also take $t=-1,\omega,\omega^2$. The value $-1$ gives
$A^3$ to $H_1$ and zero to $B_1$. For $t=\omega$ or $\omega^2$ the
two term choices for the first two columns are $\{1,t\}$, and for
the last three they are $\{-1,1+t\}$. In each of these two groups
of columns at least one column must be a singleton. This is necessary
and sufficient for the intersection test for zero. The test for one
then holds exactly when one of the first two columns is a pair.
This gives \eqref{eq:type1}. In type 2 also take $t=-1,\omega$.
Exactly one of the first two columns is empty, and the test for one
holds precisely when the other is a pair. This gives
\eqref{eq:type2}.

Now choose seven rows $S_0,\ldots,S_6$ from one of these families,
all for the same $\beta$. Require a row equal to $\{1,b\eta\}$ and a
row having no subset of sum one. The polynomial counting such ordered
choices is
\[
         T_i=H_i^7-(H_i-x^2)^7-B_i^7+(B_i-x^2)^7 .
\]
The union of the $\zeta_7^j S_j$ is a minimal vanishing sum. Indeed
any vanishing subsum must take a common coefficient from every row.
The two element row permits only $0,1,b\eta,\beta$. The row lacking
a subset of sum one excludes both $1$ and $b\eta$, the latter by taking
complements. The two remaining values force the empty or full sum.

Mark $u\in S_0$, multiply the whole union by $-1/u$ and delete $-1$.
This produces a set of sum one having no nonempty zero subsum.
Each nonzero row, after removing its power of $\zeta_7$, sums to
$-\beta/u$. Its modulus recovers the choice of $\beta$ and distinguishes
this construction from \eqref{eq:marked}. We then recover $u$ and
all seven rows, including the deleted member. By row symmetry, marking
in row zero gives one seventh of the derivative. Thus, immediately
after the update \eqref{eq:gen} at $p=7$, add
\begin{equation}\label{eq:extra}
                             (2T_1'+4T_2')/7
\end{equation}
to $F$. At all later primes use only \eqref{eq:gen}.

\subsection{A rational numerical check}\label{sec:certificate}
Set $X=0.33898+u$ and start with $F=X$. In each update compute
modulo $u^3$, using $a+bu+cu^2\mapsto b+2cu$ for differentiation.
At $p=7$ include \eqref{eq:extra} before rounding. After each
prime round the three coefficients down to multiples of $10^{-5}$.

These operations give lower bounds coefficient by coefficient.
Indeed $F-X$ starts at zero and remains nonnegative, since the
updates add nonnegative coefficients and $X$ lies on the rounding
grid. Expanding $F=(F-X)+X$ shows that
$F^{p-1}-(F-X)^{p-1}$ is a polynomial in $X$ and $F-X$
with nonnegative coefficients. In \eqref{eq:extra}
the subtractions are exact through degree two, and each $T_i$
is a counting polynomial. Discarding higher terms before
differentiation can only decrease the resulting coefficients.

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$p$ & $10^5a$ & $10^5b$ & $10^5c$\\
\midrule
3  &  45388 &    167796 &       100000\\
5  &  52479 &    280863 &       864275\\
7  &  59685 &    593389 &      5100332\\
11 &  63088 &    990172 &     28951107\\
13 &  67023 &   1961524 &    157936695\\
17 &  70275 &   4008073 &    860035363\\
19 &  77279 &  14204252 &   8974473548\\
23 & 126230 & 274008271 & 766198210105\\
\bottomrule
\end{tabular}
\end{center}

As $0.33898<20/59$, the final polynomial satisfies
$F(20/59)\ge F(0.33898)\ge1.26230>1$.
By Theorem~\ref{thm:limits} and \eqref{eq:weight},
for all sufficiently large $k$,
\begin{equation}\label{eq:fixed}
    N_{\calP}(k)\ge(59/20)^k,\qquad
    \Mone^{\calP}(k)\ge(k-1)!(59/20)^k
\end{equation}
provided that $\calP$ contains the primes through $23$ and satisfies
\eqref{g:capacity}. This proves Theorem~\ref{thm:growth} with
$\lambda=\Lambda_u$ and $\lambda_{\rm ord}=\Lambda_v$ for all primes.
The strict inequalities for the growth constants allow the change
from $k-1$ to $k$.

\paragraph{A direct lower bound.}
One can obtain \eqref{eq:fixed} from the certificate without the
upper bound of Theorem~\ref{thm:fixed}. Put $b=59/20$ and choose a prime $P\in\calP$
larger than $23$ and so large that $F(1/b)^h>h\deg F$, where $h=P-1$.
For some $d\ge h$ we then have $M=[x^d]F(x)^h>b^d$.
Substitution on the directions $-\zeta_P^j$, $1\le j<P$,
gives $M$ distinct sets of size $d$. Use just these sets as
the blocks of length $d$ in the filling argument of
Section~\ref{sec:growth}, taking $E$ to contain their entries
and $\mu_6$. This gives at least $M^{n/d+o(n)}$ distinct sets
at each sufficiently large length $n$. Each has factorial weight
one, and $M^{1/d}>b$ absorbs both the factor $n+1$ in
\eqref{eq:weight} and the shift $k=n+1$.

In particular, the construction still works for just the primes
through $23$ together with one prime in each dyadic interval
$(2^a,2^{a+1})$ for $a\ge5$. This set has convergent reciprocal sum
and $\Theta_{\calP}(x)\gg(\log x)^2$.

\division{II}{Integer relations and colourings}

\section{The size of a colour class}\label{col:volume}
In this part we prove the sharp leading constant in
Theorem~\ref{thm:colour}. We also need a bound uniform in the
prime divisors of the order of a finite cyclic group.

\begin{theorem}\label{thm:finitechi}
For all positive integers $m,H$ one has
\begin{equation}\label{col:finite}
          \chi_H(\mu_m)\asymp
                      \prod_{\substack{p\mid m\\p\le H}}(1-1/p)^{-1}
\end{equation}
with absolute comparison constants.
\end{theorem}

On $\mu_m$ the fractional chromatic number is exactly
$m/\alpha_H(\mu_m)$. Indeed any fractional cover by independent
sets must have total weight at least this ratio, by summing the
constraints at all vertices. The translates of a largest independent
set attain equality with equal weights. Every finite subset of
$\muu$ lies in some $\mu_m$, where a random translate of the
same set meets it in at least the indicated proportion on average.
Thus
\[
       \chi_H^*=\sup_m m/\alpha_H(\mu_m)\le\chi_H.
\]
The same bound holds for extracting an independent subset retaining
a fraction $1/\chi_H^*$ of arbitrary nonnegative weights. It is best
possible uniformly, by considering equal weights on full groups.

\subsection{A volume bound}
For squarefree $m$ put $d=\varphi(m)$ and take the product projection
$\Pi=\bigotimes_{p\mid m}(I_p-\mathbf1\mathbf1^{\mathsf t}/p)$,
allowing the prime two. Its columns give a rational model of $\mu_m$.
The lattice $\Lambda=\Pi\Z^m$ has rank $d$ and
\begin{equation}\label{col:det}
    (\det\Lambda)^{1/d}
                =\prod_{p\mid m}p^{-1/(2(p-1))}.
\end{equation}
This follows by taking $p-1$ columns on each axis, whose Gram
determinant is $1/p$, and multiplying tensor determinants.
The covering radius is at most $\sqrt m/2$, by rounding the
coordinates in $\R^m$ before projecting.

If $b$ roots in $\mu_m$ form an $H$-independent set, coefficients
in $\{0,\ldots,H\}$ on the corresponding columns give $(H+1)^b$
distinct lattice points. Their lengths are at most $H\sqrt m$, since
orthogonal projection does not increase norm. The Voronoi cells of
these points have disjoint interiors and lie in the ball of radius
$(H+1/2)\sqrt m$ in the span of $\Lambda$. By the volume of a
Euclidean ball,
\begin{equation}\label{col:packing}
 (H+1)^b\le
  \left(\frac{C(H+1)\sqrt{m/d}}{(\det\Lambda)^{1/d}}\right)^d .
\end{equation}

Given any order $M$, apply this inequality with
$m=\prod_{p\mid M,\,p\le H}p$. We have $m/d\ll\log(2H)$
and $(\det\Lambda)^{1/d}\gg H^{-1/2}$ by
$\sum_{p\le x}(\log p)/p=\log x+O(1)$ and Mertens'
estimate~\cite{MV}. Thus $b\ll d$ and restriction from $\mu_M$
to $\mu_m$ gives the lower bound in \eqref{col:finite}.

For the constant, fix $H$ and let $m=\prod_{p\le x}p$ with
$x\to\infty$. Now \eqref{col:det} equals $x^{-1/2}e^{O(1)}$ and
$m/d\sim e^\gamma\log x$. By \eqref{col:packing},
\[
 \frac{b}{d}\log(H+1)
        \le\tfrac12\log x+\tfrac12\log(m/d)+\log(H+1)+O(1).
\]
Take $b=\alpha_H(\mu_m)$, divide by $m/d$ and let $x$ tend to
infinity. This gives $\chi_H^*\ge 2e^\gamma\log(H+1)$.

\subsection{Why counting supports at all lengths is useful}
The volume bound involved only the entire cyclic group. For an upper
bound on the number of colours we must control simultaneous conflicts
at each vertex. After removing primes up to a threshold $Y$, we will
show that the number of minimal relations of length $s$ through one
vertex grows at most as $\exp(\eta s)$, where $\eta$ tends to zero
uniformly in $s$. This is where bounds for every sublattice enter.
We give the determinant argument first. The same bounds will also
be used to count solutions with variable coefficients in Part~III.

\section{Lattices of cyclotomic relations}\label{h:lattice}

We will count possible sums of roots by estimating Gaussian masses on
lattices. For this purpose we need a lower bound for the covolume of
\emph{every} sublattice of a relation lattice. We first describe the
choice of sublattice that reduces this question to a calculation with
permutation symmetries.

\subsection{Extremal sublattices and quotients}

For a Euclidean lattice $L$ write $\det L$ for the covolume in its
real span, with $\det 0=1$. For $R>0$ put
\begin{equation}\label{h:potential}
 F_R(L)=\max_{J\subseteq L}
           \big\{\rk(J)\log R-\log\det J\big\},
\end{equation}
where $J$ runs through sublattices, including zero. Denote by $L[R]$
a maximizer of largest rank. At a fixed rank the exterior products of
bases lie in a discrete exterior power lattice, so the minimum positive
covolume is attained. A maximizer is saturated, that is,
$J=L\cap\Span_{\R}J$, since saturation preserves rank and decreases
covolume strictly if the index is greater than one.

For a subspace $U$ spanned by vectors of $L$ write
$D(U)=\det(L\cap U)$. Then
\begin{equation}\label{h:submodular}
 D(U+V)D(U\cap V)\le D(U)D(V).
\end{equation}
Indeed, extend a basis of $L\cap U\cap V$ separately to bases in
$U$ and $V$. To compute the volume of the combined list, project the
extra vectors from $V$ orthogonally off $U$. This gives at most their
volume after projection off $U\cap V$, and saturation in $U+V$ can
only decrease the resulting covolume.

It follows from \eqref{h:submodular} and the dimension formula that the
saturated sum and the intersection of two maximizers also maximize
\eqref{h:potential}. Hence $L[R]$ is unique and is preserved by every
orthogonal symmetry of $L$. Also $L[R_1]\subseteq L[R_2]$ for
$R_1<R_2$. Indeed, replacing these two sublattices by their intersection
and saturated sum, respectively, increases the sum of their objectives
by at least
\[
 \big(\rk L[R_1]-\rk(L[R_1]\cap L[R_2])\big)\log(R_2/R_1).
\]
Maximality forces this quantity to vanish.

For saturated $J\subseteq L$ we realize $L/J$ by orthogonally projecting
$L$ off $\Span_{\R}J$. Extending a basis of $J$ to one of $L$ shows
that the image is a lattice. The full inverse image of a sublattice
$U\subseteq L/J$ has covolume $\det J\cdot\det U$. In particular,
\begin{equation}\label{h:quotient}
        \det U\ge R^{\rk U}\qquad (U\subseteq L/L[R]),
\end{equation}
since otherwise the inverse image would improve \eqref{h:potential}.
We also use the following inequality for a lattice $J$ in an
orthogonal sum $E_1\oplus E_2$. If its projection $\pi_1 J$ to $E_1$
is discrete, then
\begin{equation}\label{h:projectdet}
        \det J\ge\det(\pi_1 J)\det(J\cap E_2).
\end{equation}
Lift a basis of the image and adjoin it to a basis of the kernel.
Projecting the lifted vectors to $E_1$ can only decrease their volume
after orthogonal projection off the kernel.

\subsection{Gaussian sums}

Suppose that $\det J\ge a^{\rk J}$ for every sublattice $J$ of $L$,
where $a>0$. Then $a^{-1}L$ is a full rank weakly stable lattice in
$\Span_{\R}L$. Applying Letwin, Reis and Rothvoss
\cite[Corollary~4.4, (4.6)]{LRR} to this lattice with parameter $t/a$
gives, for every translate and $0<t\le a/2$,
\begin{equation}\label{h:gaussian}
\begin{aligned}
 \sum_{x\in L+u}e^{-\pi\|x\|^2/t^2}
 &\le \sum_{x\in L}e^{-\pi\|x\|^2/t^2}\\
 &\le \big(1-e^{-a^2/(2e t^2)}\big)^{-\rk L}
 \le \exp\!\big(C\,\rk(L)e^{-c a^2/t^2}\big).
\end{aligned}
\end{equation}
The first inequality follows from Poisson summation in the span,
since each Fourier coefficient of the Gaussian is nonnegative.
A component of $u$ perpendicular to the span contributes a factor
at most one. The last inequality uses $t\le a/2$. For a saturated
sublattice one can first sum over its translated fibres, and then
over the translated orthogonal quotient. Orthogonality makes the two
bounds multiply.

\subsection{A determinant bound for large primes}

Let $\mathcal H$ be a finite set of primes greater than $Y\ge2$,
and put $M=\prod_{p\in\mathcal H}p$. For each prime set
$\mathcal A$ use the orthogonal projections
\[
 \Pi_p=I_p-p^{-1}\mathbf 1\mathbf 1^{\mathsf T},
 \qquad \Pi_{\mathcal A}=\bigotimes_{p\in\mathcal A}\Pi_p .
\]
The empty tensor product is the identity in dimension one.
The columns of $\Pi_p$ have just the relation that their sum is zero.
Thus one may identify them over $\Q$ with the $p$th roots of unity,
in the order of their exponents. Multiplication identifies the tensor
product of the corresponding cyclotomic fields with their compositum,
since the degrees multiply. In particular
\[
              \Gamma=\ker\Pi_{\mathcal H}\cap\Z^M
\]
is the lattice of integral relations among the $M$th roots.

\begin{lemma}\label{h:relation-lattice}
For an absolute $c>0$, every sublattice $J$ of $\Gamma$ satisfies
\begin{equation}\label{h:boundary}
                  \det J\ge(c\sqrt Y)^{\rk J}.
\end{equation}
\end{lemma}
\begin{proof}
Assume $\Gamma\ne0$. Take $R$ to be the minimum of
$(\det J)^{1/\rk J}$ over sublattices of positive rank.
Then $\Gamma[R]$ is a nonzero sublattice attaining that minimum,
and is invariant under the independent permutations of the digits
on each prime axis.

For $S\subseteq\mathcal H$ let $W_S$ be the tensor product with the
sum zero space on axes in $S$ and the constant line on all other
axes. Put $d_S=\dim W_S=\prod_{p\in S}(p-1)$. Averaging the permutations
on an axis projects to its constant line. These averages and their
complements therefore project to the individual $W_S$. Each $W_S$
is irreducible under the product of the permutation groups by
Lemma~\ref{lem:invariant}. By saturation, our minimizing lattice has
the form
\[
     \Gamma_{\mathcal F}
       =\Z^M\cap\bigoplus_{S\in\mathcal F}W_S,
       \qquad \mathcal H\notin\mathcal F .
\]
The last exclusion follows because $\Pi_{\mathcal H}$ is the
projection to $W_{\mathcal H}$.

We claim that
\begin{equation}\label{h:discriminant}
 2\log\det\Gamma_{\mathcal F}
  =\sum_{p\in\mathcal H}(\log p)
    \sum_{S\subseteq\mathcal H\setminus\{p\}}d_S
      \big|\mathbf 1_{\mathcal F}(S)
        -\mathbf 1_{\mathcal F}(S\cup\{p\})\big|.
\end{equation}
To see this, compute the valuation of the Gram determinant at a prime
$p$. Localization at $p$ commutes with intersecting the integral
lattice with a rational subspace, as one sees by clearing denominators
prime to $p$. On every other axis both projections are integral over
$\Z_{(p)}$. They split the standard lattice into orthogonal unimodular
summands, since the whole lattice is unimodular. If $p\notin\mathcal H$
this proves that the valuation is zero. Otherwise fix the summand on
the other axes indexed by $S\subseteq\mathcal H\setminus\{p\}$.
It has rank $d_S$. If both or neither of the two spaces on the $p$
axis are selected, the valuation contributed is zero. If just one is
selected, the constant line has Gram determinant $p$ and the sum zero
lattice also has Gram determinant $p$, using the basis
$e_i-e_p$ for $1\le i<p$. Tensoring with the unimodular summand gives
valuation $d_S$ in either case. This proves \eqref{h:discriminant}.

Give each $S\in\mathcal F$ weight $d_S$, and adjoin its missing
primes in increasing order. Assign the weight to the edge on which
this path first leaves $\mathcal F$. Such an edge exists since
$\mathcal H\notin\mathcal F$. For an edge $T\to T\cup\{p\}$, every
possible starting set is obtained by deleting from $T$ some primes
less than $p$. The weight assigned to the edge is at most
\[
 d_T\prod_{Y<q<p}(1-1/q)^{-1}
       \le d_T\,\frac{\log p}{\log Y-C}
\]
for all sufficiently large $Y$, with the product over primes. Indeed,
Mertens' estimate $\prod_{q\le x}{(1-1/q)^{-1}}=e^\gamma\log x+O(1)$
\cite{MV} bounds the ratio by $(\log p+C_0)/(\log Y-C_0)$, and
$\log p\ge\log Y$ allows the indicated change of constant. Summing
over the edges in \eqref{h:discriminant} yields
\[
 2\log\det\Gamma_{\mathcal F}
 \ge(\log Y-C)\sum_{S\in\mathcal F}d_S
 =(\log Y-C)\rk\Gamma_{\mathcal F}.
\]
This proves the assertion by minimality. For bounded $Y$ use
$\det J\ge1$ for sublattices of $\Z^M$.
\end{proof}

\subsection{Coefficients in a projected lattice}

Let $\mathcal L$ be a finite set of primes at most $P$, where
$2\le P\le Y$, and write
\[
 m_{\mathcal L}=\prod_{p\in\mathcal L}p,\qquad
 \Lambda=\Pi_{\mathcal L}\Z^{m_{\mathcal L}},\qquad
 d=\rk\Lambda=\prod_{p\in\mathcal L}(p-1).
\]
In particular $d\le m_{\mathcal L}\le e^{CP}$ by Chebyshev's estimate.
On a single axis any $p-1$ columns form a lattice basis with Gram
determinant $1/p$. Taking tensor products gives
\begin{equation}\label{h:lowdet}
  (\det\Lambda)^{1/d}
   =\prod_{p\in\mathcal L}p^{-1/(2(p-1))}
   \ge cP^{-1/2},
\end{equation}
using $\sum_{p\le P}(\log p)/p=\log P+O(1)$.

\begin{lemma}\label{h:tensor-lattice}
For $T\subseteq\mu_M$ let $B(v)=\sum_{h\in T}h\otimes v_h$,
where $h$ is identified with the corresponding column of
$\Pi_{\mathcal H}$. Every sublattice $J\subseteq\ker B\cap\Lambda^T$
satisfies
\begin{equation}\label{h:tensor}
                 \det J\ge\big(c\sqrt{Y/P}\big)^{\rk J}.
\end{equation}
\end{lemma}
\begin{proof}
Extend by zero to all $M$ positions. In an integral basis of
$\Lambda$ the equation holds separately in each coordinate, so the
full kernel lattice is $\Gamma\otimes\Lambda$. If it is nonzero,
choose a minimizing sublattice of largest rank as in
Lemma~\ref{h:relation-lattice}. It is invariant under all the
permutations on both sets of axes. The span of $\Lambda$ has the
sum zero factor on every low axis. The projection and irreducibility
argument above therefore gives a sum of spaces
$W_S\otimes\Span_{\R}\Lambda$ for $S$ in some $\mathcal F$ with
$\mathcal H\notin\mathcal F$. Intersecting with the full kernel
lattice gives precisely $\Gamma_{\mathcal F}\otimes\Lambda$, again
by taking coordinates in an integral basis of $\Lambda$. The
covolume to the reciprocal rank of this tensor product is the
product of the corresponding quantities for its factors. Now use
\eqref{h:boundary} and \eqref{h:lowdet}.
\end{proof}

\subsection{A direct proof for fractional colourings}
The Gaussian estimate already gives the upper bound in
\eqref{eq:colour} for $\chi_H^*$, with no need to count supports
through a specified vertex. We record the deletion argument since
it illustrates what is gained by passing to ordinary colourings below.

Let $J\subseteq\Z^M$ have $\det J'\ge a^{\rk J'}$ for every
sublattice $J'$. For $0<t\le a/2$ put
\[
          \epsilon=\pi H^2/t^2+C\exp(-c a^2/t^2).
\]
By \eqref{h:gaussian} there are at most $e^{\epsilon M}$ vectors of
$J$ in $[-H,H]^M$. Call their supports bad, including the empty set.
The union of two disjoint bad sets is bad, by adding witnesses.
Retain coordinates independently with probability $e^{-\eta}$,
where $\eta=\sqrt\epsilon$, obtaining $S$. If $L(S)$ is the
maximum size of a bad subset of $S$, then
\[
 \E e^{\eta L(S)}
  \le\sum_{B\ {\rm bad}}e^{\eta|B|}\Prob(B\subseteq S)
  \le e^{\epsilon M}.
\]
Thus $\E L(S)\le\epsilon M/\eta$. Delete a largest bad subset
from $S$. No nonempty bad subset remains, by the union property.
For some choice at least $(1-2\sqrt\epsilon)M$ coordinates survive.

Take $t=H\log(2H)$ and $Y_1=C_1H^2\log^4(2H)$ for a sufficiently
large absolute $C_1$. For squarefree $M$ supported on primes
above $Y_1$, Lemma~\ref{h:relation-lattice} gives $a=c\sqrt{Y_1}$.
For large $H$ this yields an $H$-independent set of density
$1-O(1/\log(2H))$. Multiply by a basis of roots for the part of
squarefree order supported on primes at most $Y_1$. The basis stays
independent over the field of the larger primes. At arbitrary order
one can use the same subset in every coset of the subgroup of
squarefree order, by the degree argument of Section~\ref{m:field}.
Consequently
\[
 \chi_H^*\le(1+O(1/\log(2H)))\prod_{p\le Y_1}(1-1/p)^{-1}
           \le 2e^\gamma\log(H+1)+O(\log\log(3H)).
\]

\section{Relations on primes above a threshold}\label{col:rough}
Let $G_{>Y}$ consist of roots of squarefree order whose prime
divisors are greater than $Y$. It is a subgroup of $\muu$.
A relation in this section is an array of nonzero integers $(c_x)_{x\in S}$
on a finite set of \emph{distinct} roots $S\subset G_{>Y}$, with
$1\in S$, such that $\sum_{x\in S}c_xx=0$ and no nonempty proper
subsum vanishes. The coefficients are part of the data.
In particular we do not identify two arrays under scaling.

\begin{proposition}\label{prop:rough}
Let $Y\to\infty$ and let $H\ge1$ be integral with
$H^2(\log Y)^2/Y=o(1)$. Uniformly in $s$, the number of relations
on $s$ roots with $|c_x|\le H$ is at most $\exp(\eta(Y,H)s)$
with $\eta(Y,H)=o(1)$. More precisely, for a parameter $h\to\infty$,
if $Y=h^2(\log h)^{50}$ and $H\le h(\log h)^3$, we can take
$\eta=O((\log h)^{-15})$.
\end{proposition}

The following version permits large coefficients at a small number
of positions. It will allow integer projections of vector relations.

\begin{proposition}\label{prop:scalar}
If $H\le Y^{1/4}$, the number of relations with
\begin{equation}\label{col:mass}
           \sum_{x\in S}\ceil{|c_x|/H}\le n
\end{equation}
is at most $\exp(o(n))$, uniformly in $n$ as $Y\to\infty$.
In particular it is at most $C^n$ if $Y\ge(2C_0H)^{K_0}$ with
sufficiently large absolute $C_0,K_0$.
\end{proposition}

\subsection{Coordinates and the initial list}
We prove the propositions together. In Proposition~\ref{prop:rough}
put $n=s$ and $\nu_x=1$. In Proposition~\ref{prop:scalar}
put $\nu_x=\ceil{|c_x|/H}$. Always $\sum\nu_x\le n$.
When a prime coordinate $p$ varies on $S$, all $p$ digits occur.
Otherwise the powers used are independent over the field of the
other primes, forcing each digit group separately to sum to zero.
Minimality would force just one digit, necessarily trivial since
$1\in S$. A single point cannot support a relation. Hence $n\ge s>Y$,
and every support lies in
\[
           G=\prod_{Y<p\le n}\mu_p,\qquad \log|G|\le C_0 n .
\]
We may increase $C_0$ in what follows.

On any group of axes write $e_x$ for the vector of all Galois
conjugates of a root $x$ and use the inner product averaged over the
embeddings. Disjoint groups of axes give tensor factors. In this model
the Gram matrix is
\[
                G_{xy}=\langle e_x,e_y\rangle,\qquad
                (G_{xy})=\rho\Pi,\qquad \rho=\prod_p(1-1/p)^{-1}
\]
where $\Pi$ is the product projection on those axes. This follows by
averaging nontrivial powers on each prime axis. Thus the vectors
can equally be realized by the columns of $\sqrt\rho\,\Pi$.
For energy bounds on coefficient arrays we use the unscaled projection
$\Pi$. For a nonzero algebraic integer the mean square absolute
value over embeddings is at least one, by the arithmetic and geometric
mean inequality applied to its norm. This applies to every nonempty
proper subsum, with each $c_xx$ treated as a single term.

We measure a cost by the logarithm of an upper bound for the number
of choices given the previous information. From a list of length at
most $n e^B$, choosing at most $\xi n$ entries with at most $D_0$
options per entry costs
\begin{equation}\label{col:choices}
 O\big(n\xi(B+\log(D_0/\xi)+1)+\log(2n)\big),\quad
                         0<\xi\le1/2.
\end{equation}
Use $\binom{M}{l}\le(eM/l)^l$ for each size. The same bound, with an
absolute change of constant, holds for multisets by using
$\binom{M+l-1}{l}$. To specify the full coefficients at selected
positions, take $D_0=2H$ for the sign and residual magnitude in
$\{1,\ldots,H\}$. The positive integers $\nu_x$ at $l$ selected
positions have at most $\binom nl$ choices because their sum is
at most $n$. This adds only another term of the same order.

\subsection{One reduction of the list}
Suppose the support lies in a given candidate set
$\mathcal C\subseteq G$ with $|\mathcal C|\le n e^B$ and
$B\ge(\log Y)^2$. Set
\[
        K=YB,\qquad A=\exp(B^2),\qquad P=AK^{10},
                  \qquad D=\max\{Y,B^{1/3}\}.
\]
We will give, at cost
\begin{equation}\label{col:cost}
  O\left(n\left(\frac{\log K}{B}+\frac{H\log K}{D}\right)
                +\log(2n)\right),
\end{equation}
a new list $\mathcal C'$ with
\begin{equation}\label{col:reduction}
  S\subseteq\mathcal C'\subseteq\mathcal C,\qquad
  |\mathcal C'|\le n\exp\big(C_1(\log K+B^{1/3})\big)
                        \le n\exp(B^{2/3}).
\end{equation}
The last inequality holds uniformly in the indicated range for large
$Y$. A choice of reference digits below is allowed to retain at least
half the current family. This costs an additional factor two at this
level of the counting argument, as explained in Section~\ref{col:end}.

Write a position as $(l,i,z)$ using the axes $p\le A$, $A<p\le P$,
$p>P$, respectively, within $G$. A row is specified by $(i,z)$.
Empty ranges give a single digit. We first recover the sum on the
low axes in each row, and then find where its terms can lie.

\paragraph{The sums in all rows.}
Choose one independent uniform reference digit on every axis
$A<p\le P$. For any fixed array, the expected number of occupied
positions matching at least one of these digits is at most
\[
          n\sum_{A<p\le P}p^{-1}
                 \le Cn\,\frac{1+\log(P/A)}{\log A}
                 \le C'n(\log K)/B^2.
\]
Use Chebyshev's estimate on successive dyadic intervals.
By Markov's inequality and averaging over the current family of
arrays there is a single choice of digits such that at least half
the family has at most twice this many matching positions. Fix these
digits for the whole retained family. Record the matching positions
and coefficients. Also record every position with $\nu_x>K^2$
and its coefficient. There are at most $n/K^2$ such positions.
By \eqref{col:choices} the total cost is $O(n\log K/B+\log(2n))$.

Let $w_{i,z}$ be the projection by $\Pi_{\rm low}$ of the low
coefficient array in the row $(i,z)$, after subtracting all terms
just recorded. Then, in the lattice of the low axes,
\begin{equation}\label{col:energy}
      \sum_{i,z}\|w_{i,z}\|^2\le H^2\sum_{\rm remaining}\nu_x^2
                                          \le H^2 K^2 n .
\end{equation}
Two possible arrays with the same record differ by zero in the
reference rows. On the reference axes, omitting the prescribed
digit on each leaves a product basis over the field of the other
axes. Thus for every remaining $i$,
\[
                       \sum_z e_z\otimes\Delta w_{i,z}=0 .
\]
Replacing each $e_z$ by the corresponding column of the unscaled
high projection leaves this kernel unchanged, by the Gram identity
above. We measure the covolume in the unscaled coordinates of $w$.
Lemma~\ref{h:tensor-lattice} with thresholds $A,P$ gives covolume
at least $(cK^5)^a$ in rank $a$ for every sublattice of this kernel.
The same holds in the orthogonal sum over $i$ by repeated application
of \eqref{h:projectdet}. Intersect with the span of the images of
the individual coordinates in $\mathcal C$. The resulting lattice
has rank at most $n e^B$, and the possible arrays $w$ lie in a
single translate. With $t=K^2$, \eqref{h:gaussian} and
\eqref{col:energy} bound the cost of specifying $w$ by
\[
       \pi H^2 n/K^2+C n\exp(B-cK^6)=O(n/B^2).
\]
Restore the recorded terms. This gives all the row sums, including
in the Galois model. Only rows from the projection of $\mathcal C$
need be considered.

\subsection{Estimating distant contributions}
Split $l=(a,x)$ into the axes $p\le D$ and the middle axes
$D<p\le A$. If $M_0$ is the order on the first group, then
\begin{equation}\label{col:small}
                   \log M_0\le C B^{1/3}.
\end{equation}
Indeed $M_0=1$ if $D=Y$, and otherwise use Chebyshev.
We suppress the row index for one row. Write $X$ for its actual
middle positions and put
\[
        m_y=\sum_a\nu_{a,y},\qquad v_y=\sum_a c_{a,y}e_a
        \quad(y\in X),
\]
where the sums range over its occupied positions. Over all rows
$\sum m_y\le n$ and $\|v_y\|\le Hm_y$. Furthermore $\|v_y\|\ge1$
unless this group contains the whole relation, in which case its
row and middle digit are both those of $1$.

For every candidate middle position $x$ in this row the known
row sum determines
\[
                    b_x=\sum_{y\in X} G_{xy}v_y
\]
by contraction with $e_x$ on the middle axes. There are at most
$n e^B$ pairs of a row and a candidate. Use the distance
$d(x,y)=\log\ord(x/y)=\sum_{p:x_p\ne y_p}\log p$.
A ball of radius $r\ge1$ has at most
$\sum_{j\le e^r}\varphi(j)\le C e^{2r}$ points. We have
\begin{align}
 |G_{xy}|&=\prod_{p:x_p\ne y_p}(p-1)^{-1}
       \le\min\{(D-1)^{-1},e^{-d(x,y)/2}\}\quad(x\ne y),\notag\\
 \sum_x|G_{xy}|^2&=\prod_{\substack{D<p\le A\\p\le n}}(1-1/p)^{-1}
                                   \le C B^2.\label{col:gram}
\end{align}
Here the sum uses all middle positions. The last inequality uses
$\log A=B^2$.

Set $R=400\log K$, $\delta=B^{-4}$, $\tau=K^{-80}$ and
$\epsilon=K^{-20}$. In the following sums the subscript $\mathrm{far}$
means $d(x,y)>R$. Write
\[
      f_x=\sum_{\rm far}G_{xy}v_y,\qquad
      V_x=\sum_{\rm far}|G_{xy}|^2m_y .
\]
For sampling only, split a coefficient into $\nu_{a,y}$ integers
of the same sign, each of magnitude at most $H$, using as many
of magnitude $H$ as possible. Sample each of the resulting occurrences
independently with probability $\delta$. If $u$ is the signed integer
on one occurrence, put
\[
   \widehat f_x=\delta^{-1}\!\!\sum_{\rm sampled,\ far}
          G_{xy}u e_a,\qquad
   \widehat V_x=\delta^{-1}\!\!\sum_{\rm sampled,\ far}|G_{xy}|^2 .
\]
These estimates have means $f_x,V_x$. All subsequent uses of
minimality concern groups of whole original positions.

Call a candidate bad if either
\[
  V_x>2\tau,\quad\widehat V_x\le\tau,
   \qquad\text{or}\qquad
  V_x\le2\tau,\quad\|\widehat f_x-f_x\|>\epsilon .
\]
Its probability of being bad is at most $e^{-10B}$. Indeed the far
entries have $|G_{xy}|\le K^{-200}$. For the first event the centered
summands have size at most $\delta^{-1}K^{-400}$ and total variance
at most $\delta^{-1}K^{-400}V_x$. Bernstein's inequality gives an
upper bound $\exp(-c\delta K^{400}\tau)$.
For the second event take real and imaginary parts at each embedding
of the small axes. Each summand after centering has size at most
$\delta^{-1}HK^{-200}$, and the variances sum to at most
$2\delta^{-1}H^2\tau$. The probability of an error greater than
$\epsilon/2$ in one real coordinate is at most
\[
      2\exp\left(-c\min\left\{
      \frac{\delta\epsilon^2}{H^2\tau},
      \frac{\delta\epsilon K^{200}}{H}\right\}\right).
\]
Use $H\le\sqrt Y$ and \eqref{col:small} to sum over at most $2M_0$
coordinates. If all coordinate errors are at most $\epsilon/2$,
the error in the normalized norm is at most $\epsilon$.

There is a sample with at most $4n e^{-9B}$ bad candidates and
$4\delta n$ selected occurrences, by the two expectation bounds.
Record the bad candidates and the multiset of sampled positions
with their signed integers. The cost from \eqref{col:choices} is
\[
         O\big(nB^{-4}(B+\log K)+nB e^{-9B}+\log(2n)\big),
\]
which fits in \eqref{col:cost}.

\subsection{Recovering the middle positions}\label{col:centres}
In each row put into $W$ the bad candidates, those with
$\widehat V_x>\tau$, and those with $\|b_x-\widehat f_x\|>2\epsilon$.
Also put the middle digit of $1$ into $W$ in its row. This list is
determined by the record. By \eqref{col:gram} the sum of $\widehat V_x$
over all rows and candidates is at most $C nB^2$. For a candidate
outside the first two classes, the third condition implies that
some actual position is within distance $R$, since otherwise
$b_x=f_x$. The bound on ball sizes therefore gives
\begin{equation}\label{col:public}
             \sum_{\rm rows}|W|\le n K^{C_2}.
\end{equation}
For $x\in X\setminus W$ it follows that
\begin{equation}\label{col:near}
        \left\|\sum_{\substack{y\in X\\d(x,y)\le R}}
                      G_{xy}v_y\right\|\le3\epsilon .
\end{equation}

Join distinct members of $X$ when $d(x,y)\le R$ and use the graph
distance in this graph. If a component $F$ misses $W$ and has
$m(F)=\sum_{y\in F}m_y\le K^3$, then by \eqref{col:near} and
the far bound, for $x\in F$,
\[
       \left\|\sum_{y\in F}G_{xy}v_y\right\|
                      \le3\epsilon+HK^{-200}m(F).
\]
Pair with the corresponding $v_x$ and sum to obtain
\[
 \left\|\sum_{x\in F}e_x\otimes v_x\right\|^2
             \le Hm(F)(3\epsilon+HK^{-200}m(F))<1.
\]
After multiplication by the common row root this is a nonempty
proper subsum, since the component misses the known position of $1$.
The norm bound for algebraic integers is a contradiction.
Thus there are at most $n/K^3$ components missing $W$ over all rows.

On the other hand, for $x\in X\setminus W$, isolating $v_x$
in \eqref{col:near} gives
\[
              1\le 3\epsilon+\frac H{D-1}
                  \sum_{\substack{y\in X\\0<d(x,y)\le R}}m_y .
\]
Each closed graph neighbourhood there has mass at least $cD/H$.
Take a maximal set of centres in $X\setminus W$ at pairwise graph
distance at least three. Their closed neighbourhoods are disjoint.
Over all rows there are at most $C_3 nH/D$ centres, and all of $X$
is within two steps of a centre or of $X\cap W$.

Link centres in each row at $d$-distance at most $5R$.
For each component that can be joined by such a link to a member of
$W$, choose one such member as its root. Each remaining component
accounts for a distinct component of the actual graph missing $W$.
To verify this, map every actual point to a centre within two steps
or to a point of $X\cap W$, fixing all centres and all members of
$X\cap W$. The image of a path has steps of $d$-length at most $5R$.
If it starts at a centre and reaches $W$, the first such visit gives
a link to $W$. A path between two components of centres without a
link is therefore impossible, whether or not it meets $W$.

For each component without a link, specify one centre with its row
from the projected list of candidates. At most $n/K^3$ are needed.
Their cost is $O(n(B+\log K)/K^3+\log(2n))$. For the others,
join trees having the same root at that root. Choose all distinct
roots simultaneously from \eqref{col:public}, at cost
\[
                       O\big(n(H/D)\log K+\log(2n)\big).
\]
This uses \eqref{col:choices} and $D\le K$. In a fixed order of the
roots give a traversal of each tree, recording descents and returns.
Each descent selects a point in a ball of radius $5R$, at cost
$O(\log K)$, with a constant number of flags per vertex.
This records all centres at the same total cost and avoids separate
overheads for the rows.

In each row take the union of balls of radius $2R$ about the centres
and members of $W$. Together the unions have at most $n K^{C_4}$
positions. Include all possible small digits on each of them and
intersect with $\mathcal C$. By \eqref{col:small} this gives
\eqref{col:reduction}, with the total cost \eqref{col:cost}.

\subsection{Iteration and the final Gaussian estimate}\label{col:end}
Start with $\mathcal C_0=G$ and $B_0=C_0 n$. While $B_i\ge(\log Y)^u$,
apply the reduction and set $B_{i+1}=B_i^{2/3}$. Use $u=2$ for the
two qualitative assertions and $u=16$ for the quantitative assertion
of Proposition~\ref{prop:rough}. The common reference digits were
chosen for the family remaining at the given node. If each child
has at most $N'$ arrays and the record cost is at most $F_i$,
then the whole node has at most $2\exp(F_i)N'$ arrays. Induction
back from the final level charges the factor two only once per level.

There are $O(1+\log\log(3n))$ levels. The overhead
$O(\log(2n)(1+\log\log(3n)))$ divided by $n$ is
$O(\log Y(1+\log\log Y)/Y)$, since $n>Y$. Going backwards,
each preceding $B_i$ is the $3/2$ power of the next. Thus,
over the levels actually used,
\[
 \sum_i\frac{\log(YB_i)}{B_i}\ll(\log Y)^{1-u},\qquad
 \sum_{B_i>Y^3}\frac{H\log(YB_i)}{B_i^{1/3}}
                                     \ll H\log Y/Y.
\]
For $(\log Y)^u\le B_i\le Y^3$ there are at most
$O(1+\log\log Y)$ levels, and the second term in \eqref{col:cost}
divided by $n$ contributes a total
$O(H\log Y(1+\log\log Y)/Y)$. For the two displayed sums use geometric decay backwards.
On the intervening range use $\log(YB_i)\le4\log Y$ and the
number of levels.

There are now at most $n\exp((\log Y)^u)$ candidate coordinates.
In the case of \eqref{col:mass}, specify all positions with
$\nu_x>Y^{1/4}$ and their coefficients, at cost
$O(nY^{-1/4}((\log Y)^2+\log Y)+\log(2n))$. In the bounded
case no positions need be specified. Let $J=Y^{1/4}$ in the former
case and $J=1$ in the latter. The remaining coefficient vector
has squared length at most $H^2 J n$ and a known target.
It lies in a translate of the kernel lattice restricted to the list.
The rank is at most the list length. Apply \eqref{h:boundary} and
\eqref{h:gaussian} with $t^2=Y/(C_5(\log Y)^u)$ to bound the
remaining cost by
\[
 \pi C_5 H^2 J n(\log Y)^u/Y+
                 C n\exp((1-c C_5)(\log Y)^u).
\]
Choose $C_5$ sufficiently large. All costs total $o(n)$ in the
two qualitative cases. In the quantitative case the first term
divided by $n$ is $O((\log h)^{-28})$ and the total cost per term
is $O((\log h)^{-15})$. This proves Propositions~\ref{prop:rough}
and~\ref{prop:scalar}.

\section{From support counts to the sharp colouring constant}\label{col:sharp}
\subsection{Forcing every label to occur}
We seek a labelling of $G_{>Y}$ by $r\ge2$ labels such that
every nontrivial relation of height at most $H$ meets every label.
Write $\eta=\eta(Y,H)$ as in Proposition~\ref{prop:rough}.
Take as edges the supports of minimal relations of
height at most $H$ on distinct points of $G_{>Y}$. Every nontrivial
relation contains such an edge. By rotating a specified vertex to
$1$ and using Proposition~\ref{prop:rough}, at most $e^{\eta s}$
edges of size $s$ contain that vertex, and $s>Y$.

For a finite set $T$ write $Z(T)$ for the number of labellings
by $1,\ldots,r$ in which every edge contained in $T$ sees all
$r$ labels. Put $b=r-\tfrac12$. As in Lemma~\ref{lem:hypercolour},
we prove $Z(T)\ge bZ(T\setminus\{v\})$ for every $v\in T$ by
induction on $|T|$, starting with $Z(\varnothing)=1$.
Of the $rZ(T\setminus\{v\})$ extensions, at most
$r(r-1)^s Z(T\setminus S)$ miss some label on a given edge
$S\subseteq T$ of size $s$ through $v$. By induction,
$Z(T\setminus S)\le b^{1-s}Z(T\setminus\{v\})$.
Thus the total loss, divided by $Z(T\setminus\{v\})$, is at most
\[
 rb\sum_{s>Y}\left(e^\eta\frac{r-1}{b}\right)^s
 \ll r^3 e^{-Y/(3r)}
\]
whenever $\eta\le1/(6r)$, since $(r-1)/b\le e^{-1/(2r)}$.
This is less than $1/2$ for large $Y$ and fixed $r$ in the
range of Proposition~\ref{prop:rough}. The same conclusion holds
uniformly for
\begin{equation}\label{col:labels}
 Y=h^2(\log h)^{50},\qquad H\le h(\log h)^3,\qquad
 2\le r\le(\log h)^{12},
\end{equation}
since $\eta r=O((\log h)^{-3})$ and $Y/(r\log r)\to\infty$. This proves the induction. Compactness
gives the labelling on $G_{>Y}$.

\subsection{Finite groups}\label{col:finitegroup}
For any order $M$, coset representatives of
$\mu_{\rad M}$ in $\mu_M$ form a basis over $\K{\rad M}$ by
the degree formula. It suffices to colour the squarefree part,
since a relation splits into separate relations in the cosets.
Here $\rad M$ is the product of the distinct prime divisors of $M$.

We use the vector form of Rado's independent representatives
theorem~\cite{Rado}. A finite family of sets of vectors admits
a linearly independent choice of one vector from each set if
the union of every $j$ of the sets has rank at least $j$.

We argue by induction on the number of sets. The claim is clear
for one set. If a nonempty proper subfamily attains equality,
choose representatives for it first and quotient by their span.
The rank condition for the union of that subfamily with any
remaining subfamily proves the required condition in the quotient.
Otherwise every nonempty proper subfamily has one dimension to
spare. Choose any nonzero vector in the first set and pass to
the quotient by its span to finish the induction.

Put $q=\ceil{l/\varphi(l)}$. For each $x\in\mu_l$ offer its
$q$ copies in the distinct summands of $(\K l)^{\oplus q}$.
For $T\subseteq\mu_l$, a uniformly translated basis of roots
meets $T$ in $|T|\varphi(l)/l$ points on average. Thus the
copies of $T$ have rank $q\,\dim_\Q\Span_\Q T\ge|T|$.
Rado's theorem partitions $\mu_l$ into at most $q$ rationally
independent sets.

For squarefree order, take $l$ to be
its part supported on primes up to $Y=H^2(\log H)^{50}$, for
large $H$. The other primes support a labelling as above with
$r=2$, hence a partition into two $H$-independent sets. Colour by
pairs using these two partitions. Every small prime colour class
is independent over the field of the larger primes, since their
degrees multiply. A monochromatic relation therefore splits by the
small prime root, which gives a contradiction in the other factor.
This proves the upper bound of Theorem~\ref{thm:finitechi}, since
the extra product over $H<p\le Y$ is bounded by Mertens' theorem.
For bounded $H$ enlarge it to a fixed sufficiently large value
and increase the absolute constant.

The preceding proof incurs a factor two in a range where the main
constant matters. We next absorb this factor into the colours already
needed on an appropriate group of small primes.

\subsection{Choosing a divisor with ratio just below two}\label{col:divisor}
From now on $H$ is large and $Y=H^2(\log H)^{50}$. Build a squarefree
integer $m$ from increasing primes, starting at $m=1$, and put
\[
             \rho_m=m/\varphi(m),\qquad d_m=2/\rho_m-1 .
\]
While $d_m>1/\log H$ take the smallest prime $p$ larger than the
previous one, at least five, and satisfying $p\ge2+2/d_m$.
Replace $m$ by $mp$. With $d=d_m$ before the step,
\begin{equation}\label{col:recur}
                    d_{mp}=d-(1+d)/p\ge d/2>0 .
\end{equation}
In the infinite version of this procedure $d$ decreases to zero.
Otherwise the rule would eventually take every prime, contrary to
the divergence of the Mertens product. For the same reason there
are arbitrarily late steps when $2+2/d$ exceeds the previous prime.
Write $T(d)=2+2/d$. At any sufficiently late such step the
prime number theorem gives $p\le(11/10)T(d)$. Hence
$d_{mp}\le(6/11)d<3d/5$ and
$T(d_{mp})\ge2+10/(3d)>(11/10)T(d)\ge p$.
The same estimates therefore apply at every subsequent step.
At the stopping time, therefore,
\begin{equation}\label{col:axis-count}
\begin{gathered}
 0<d_m\le1/\log H,\qquad k=\#\{p:p\mid m\}\le3\log\log H,\\
 \max_{p\mid m}p=O(\log H),\qquad \log m=O((\log\log H)^2).
\end{gathered}
\end{equation}
The coefficient three is possible since $1/\log(1/0.6)<3$.
Here $k$ counts axes only in this construction.
Take $a_p=\max(2,\floor{p/8})$ for $p\mid m$. Since $a_p\le p/2$,
we have $p-a_p-1\ge1/d$ at the step adding $p$. Equivalently
\begin{equation}\label{col:inclusion}
      \left(1-\frac1{p-a_p}\right)
       \prod_{\substack{q\mid m\\q<p}}(1-1/q)\ge\frac12 .
\end{equation}

\subsection{Two reserved rectangles}\label{col:rectangles}
Identify $\mu_m$ with its tuples of digits. On each axis choose two
disjoint consecutive intervals of $a_p$ digits. Their products give
two rectangles $C_1,C_2$, taking the first intervals for $C_1$ and
the second for $C_2$. We claim that there is a partition
\begin{equation}\label{col:part}
       \mu_m=A_1\sqcup A_2,\qquad C_i\subseteq A_i,\qquad
                          A_i\text{ independent over }\Q .
\end{equation}

For either prescribed rectangle build a random rational basis of
roots containing it. Process axes from the largest prime to the
smallest. Under each retained prefix delete exactly one digit of
the next axis. If the prefix is still in the rectangle, delete a
uniform digit outside its interval. Otherwise delete a uniform
digit on the whole axis. Use independent choices at the nodes.
This gives a basis by successive expansion in the $p-1$ retained
digits, allowing the choice of that basis to depend on the prefix.
Every point of the rectangle is retained. For a point outside, let
$p$ be the first axis on which it leaves. It survives all preceding
steps. Its probability of surviving from $p$ onwards is exactly
the left side of \eqref{col:inclusion}.

Write $U_i=\Span_\Q C_i$. For each subset $T$ of the points
outside both rectangles the rank of its image in $\K m/U_i$
is at least $|T|/2$. Indeed the chosen basis members in $T$ remain
independent in the quotient, and their expected number is at least
$|T|/2$. Give each remaining point two representatives, placing its
image in either summand of $(\K m/U_1)\oplus(\K m/U_2)$.
The rank of the union of the candidates for every $T$ is at least
$|T|$. Rado's theorem now gives an independent system of representatives.
Sorting the representatives by summand and restoring $C_i$ proves
\eqref{col:part}.

\subsection{Moving the rectangles with the labels}\label{col:transfer}
On each axis take the difference of two cyclically adjacent coordinate
functionals and tensor these differences over the axes. Each such
functional $\ell$ is well defined on $\K m$ over $\Q$, since each
difference kills the unique relation on that axis. These functionals
span the dual, as the adjacent differences do on every factor.
Their values on roots are $0,\pm1$ and each support is a box of
$2^k$ points.

For either rectangle and any one such support, the probability that
a uniform translate of the rectangle contains the support is
\[
             \prod_{p\mid m}\frac{a_p-1}{p}\ge24^{-k}.
\]
For $p<24$ use $a_p\ge2$. For $p\ge24$ use
$\floor{p/8}-1\ge p/24$. With
$r=\ceil{24^k\log(4m)}$ independent translates, the probability
of missing any of the at most $2m$ requirements is at most $1/2$.
Fix successful translates $y_1,\ldots,y_r$. From \eqref{col:axis-count}
we have $r\le(\log H)^{12}$ and $2^kH\le H(\log H)^3$.

Let $G$ be any finite subgroup of $G_{>Y}$ and give it labels
$t(g)\in\{1,\ldots,r\}$ meeting every relation of height $2^k H$
in all labels, as guaranteed by \eqref{col:labels} with $h=H$.
Colour $xg$ for $x\in\mu_m$ and $g\in G$ by $i$ if
$x\in y_{t(g)}A_i$. Suppose that there is a relation of height $H$
in colour $i$. Group its terms by $g$ to obtain low coefficients
$v_g\in\K m$. For each test $\ell$ the tensor product identification
of the two fields gives
\begin{equation}\label{col:projected}
               \sum_g \ell(v_g)g=0,\qquad
                  \ell(v_g)\in\Z,\quad |\ell(v_g)|\le2^kH .
\end{equation}
There is a label $t$ for which
$\supp\ell\subseteq y_t C_{3-i}$. All $g$ of that label have
$\ell(v_g)=0$. Thus \eqref{col:projected} misses a label and its
coefficients must all vanish. The tests span the dual, so $v_g=0$
for every $g$. Independence in \eqref{col:part} after translation
forces every original coefficient to be zero, proving the claim.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:colour}]
Enlarge any given finite group of squarefree order to include all
prime axes up to $Y$. Let $m'$ be the product of the primes up to
$Y$ not in $m$. Partition $\mu_{m'}$ into at most
$\ceil{m'/\varphi(m')}$ rationally independent sets as before.
Combine with the two colours on $\mu_m G$. Linear independence
over the complementary field again makes these product colours
$H$-independent. The number of colours is at most
\begin{align*}
  2\ceil{m'/\varphi(m')}
    &\le(1+d_m)\prod_{p\le Y}(1-1/p)^{-1}+2\\
    &\le e^\gamma\log Y+O(1)
       =2e^\gamma\log H+O(\log\log H).
\end{align*}
Use the same colours on the independent cosets for prime powers.
All finite subsets are covered with this bound. Compactness gives
the result on $\muu$, and bounded $H$ is covered by monotonicity.
Combine with Section~\ref{col:volume}.
\end{proof}

\division{III}{Choosing coefficients for each tuple}
\section{A projective bound with free witnesses}\label{sec:projectivegoal}

We first allow variable multipliers in a field and restrict the
tuples to a projective variety. This gives a bound in terms of its
dimension and degree. We use the argument in
Sections~\ref{sec:fieldcount} and~\ref{sec:applications}. The counts
for integer and rational coefficients have a separate proof beginning
in Section~\ref{sec:concentration}.

Let $c\ge1$ be an integer, and let $K\subseteq\C$ be a field with
\[
                       K\cap\Q^{\rm ab}\subseteq\K c .
\]
Let $\mathcal B\subseteq\C^\times$ be algebraically independent over
$K$, possibly empty and of arbitrary cardinality. Choose compatible
rational powers of each member, for example by choosing a logarithm.
Let
\[
 \Gamma_{\calP}=\left\{\xi\prod_{\beta\in\mathcal B}\beta^{u_\beta}:
      \xi\in\mu(\calP),\ u_\beta\in\Q,\ %
       \abs{\{\beta:u_\beta\ne0\}}<\infty\right\}.
\]
With all primes allowed, this is the set of $z$ for which some
positive integral power belongs to the group generated by $\mathcal B$.
Define
\[
     R_d=\ceil{k/d},\qquad
     \rho=\rho(k,c,\calP)=
        \prod_{\substack{p\in\calP,\ p\le k\\p\nmid c}}(1-1/p)^{-1}.
\]
An empty product is one. In this part $c$ is the stated conductor
parameter wherever it occurs in a hypothesis.

The proof first controls exceptional exponents over function fields.
A rotation of a periodic sequence then supplies one shift for every
dimension. A second set of projective coordinates records the witnesses
and the whole shift. This keeps the degrees of the equations independent
of the size of the shift.

\begin{theorem}\label{thm:general}
Fix $a_i\in\C^\times$ and an irreducible projective variety
$V\subseteq\PP^{k-1}_{\C}$ of degree $\Delta$ and dimension $s$.
Count $z\in\Gamma_{\calP}^k$ with $z_k=1$ and $[z]\in V$ for which
there are $b_i\in K^\times$ making
\begin{equation}\label{eq:witness}
                         \sum_i a_i b_i z_i=0
\end{equation}
nondegenerate. The witnesses may vary with $z$. The number of such
tuples is at most
\begin{equation}\label{eq:variety}
   \Delta\binom{k+s-1}{s}(Cck\rho)^s\prod_{d=1}^{s} R_d .
\end{equation}
Without a restriction to $V$ the number is at most $k!(Cc\rho)^k$.
\end{theorem}

Mertens' product theorem gives $\rho\ll\log(2k)$.
For the full projective space and rational witnesses this gives a
factor $O(\log k)$ per term. To lower the cutoff to $\log k$ we
will count projections onto the large prime coordinates separately
and impose simultaneous constraints on the remaining row sums.

The function field ingredient concerns fixed functions $b_i,y_i$ and
constant coefficients that can depend on the exponent.
Zannier~\cite[Definitions 1--2 and Theorem 1]{Zan} covers the
dependence set for exponential equations by a bounded number of
relative classes. See also the proof of his Lemma~2 and Remark~3
for the extension to finitely generated function fields.
With one exponent and constant polynomials, his result gives a
quadratic bound in the number of terms after combining proportional
bases. We will obtain the order of magnitude uniformly in the
transcendence degree of the ratios of the bases.

\section{Exceptional powers in a function field}\label{sec:function}
Let $F/\C$ be finitely generated. Take $b_i,y_i\in F^\times$, with
$y_k=1$, and set
\[
          d=\trdeg_\C\C(y_1,\ldots,y_k)>0,\qquad r=\ceil{k/d}.
\]
Call a nonzero integer $n$ \emph{exceptional} if there are
$\lambda_{ni}\in\C^\times$ for which
\begin{equation}\label{eq:exception}
                       \sum_{i=1}^k\lambda_{ni}b_i y_i^n=0
\end{equation}
has no vanishing nonempty proper subsum. Both repeated bases and
constant ratios are allowed. Let $E(k,d)$ be the supremum of the
number of exceptional integers over these data.

\begin{theorem}\label{thm:exceptional}
For $1\le d< k$,
\begin{equation}\label{eq:twosided}
  \max\{k-1,k^2/(8d)\}\ \le\ E(k,d)\
       \le\ \min\left\{\binom{k}{2},\,k(16\ceil{k/d}-1)\right\}.
\end{equation}
The lower bounds can be realized with consecutive positive exponents.
\end{theorem}

For the quadratic estimate, group the $y_i$ by constant ratios and
write $m_j$ for the dimension over $\C$ of the span of the $b_i$ in
group $j$. The proof below also gives the finer upper bound
$\sum_{j<j'}m_jm_{j'}$. The estimate $\binom{\sum m_j}{2}$ follows
from \cite[Theorem 1 and Remark 3]{Zan} by taking one exponent and the chosen
functions as constant polynomials. Every dependence then uses at least
two groups, so each relative class consists of a single exponent.
The gain from $d$ in \eqref{eq:twosided} requires a separate argument.

\subsection{Choosing a field and measuring the loss of rank}\label{sec:field}
Fix $h=8r$. For each subfield generated over $\C$ by some of the $y_i$,
take its relative algebraic closure $K_0$ in $F$. Write
\[
 I_{K_0}=\{i:y_i\in K_0\},\qquad t_{K_0}=\trdeg_\C K_0.
\]
Choose a transcendence basis $x_1,\ldots,x_s$ for $F/K_0$. The usual
partial derivatives extend uniquely through the finite separable
extension to commuting derivations of $F$. For $f\in F$ form the column
$J_{K_0}(f)=(\partial^\alpha f)_{|\alpha|\le h}$, and let
$R_{K_0}$ be the $F$-rank of the columns $J_{K_0}(b_i)$, $i\in I_{K_0}$.
The chain rule in both directions gives the same row span after a
change of transcendence basis.

Choose $K_0$ maximizing
\[
                2|I_{K_0}|-4rt_{K_0}-R_{K_0}.
\]
The value for $\C$ is positive since $k\in I_\C$. At $t_{K_0}=d$
the value is negative. Thus $t_{K_0}<d$. Write $I=I_{K_0}$ and let
$V$ denote the span of the old columns, those with indices in $I$.
For a larger field $K_1$ in the same family, choose a basis adapted to
$K_1/K_0$. Passing from $J_{K_0}$ to $J_{K_1}$ drops the rows involving
derivatives in the directions of $K_1/K_0$. If $q$ indices are added
and the projection loses $a$ dimensions on $V$, then
$R_{K_1}-R_{K_0}\le q-a$. Maximality therefore implies
\begin{equation}\label{eq:budget}
                 q+a\le4r(t_{K_1}-t_{K_0}).
\end{equation}

Group the indices outside $I$ by the condition $y_i/y_{i'}\in K_0$.
Choose a representative $Y_j$ in each group and set
$v_j=(\partial_i Y_j/Y_j)_{1\le i\le s}\in F^s$.
The common constants of the partial derivatives are exactly $K_0$,
since any element transcendental over $K_0$ can be included in a
transcendence basis. Thus the $v_j$ are nonzero and distinct.
The rank of any subset of them equals the transcendence degree over
$K_0$ of the corresponding representatives. Indeed one can extend a
maximal algebraically independent subset to a basis and differentiate
the remaining separable algebraic relations.

In each group take a $K_0$-basis $b_{j1},\ldots,b_{jm_j}$ of the
coefficient span. Here $m_j$ refers to groups over $K_0$. Applying
\eqref{eq:budget} to the relative algebraic closure of the field
generated by $K_0$ and the representatives in a subspace gives
\begin{equation}\label{eq:packing}
      \sum_{j:v_j\in U}m_j\le4r\dim U\qquad(U\le F^s).
\end{equation}
In particular $m_j\le4r$. The count $q$ includes every index in the
chosen groups, which is why their multiplicities occur here.

For an exceptional $n$, collect \eqref{eq:exception} as
\begin{equation}\label{eq:collect}
  \sum_{i\in I}e_i b_i+
    \sum_j Y_j^n\sum_{a=1}^{m_j} e_{ja}b_{ja}=0,\qquad
    e_i,e_{ja}\in K_0 .
\end{equation}
Each vector $(e_{ja})_a$ is nonzero. Its group is a proper subsum
since the index $k$ belongs to $I$.

Choose a matrix $L$ with kernel $V$ whose rows are a basis of the
annihilator of $V$. A row gives a differential operator
$L_\nu(f)=(LJ_{K_0}(f))_\nu$. For an indeterminate $N$ define
\begin{equation}\label{eq:jets}
   R_{j,a}(N)=Y_j^{-N}J_{K_0}(b_{ja}Y_j^N),\qquad
   Z_j(N)=L\big(R_{j,a}(N)\big)_a .
\end{equation}
These are polynomial expressions over $F$ of degree at most $h$.
For example, after extraction of $Y_j^N$ a derivative in direction
$i$ acts as $\partial_i+N v_{j,i}$. This also proves that evaluation
at any negative integer has the asserted meaning.

\subsection{A finite order test for a single group}\label{sec:arc}
For each group put $A_j(z)=z^h Z_j(1/z)$. We first prove more than
the column independence needed later.

\begin{lemma}\label{lem:jet}
If $w\in F[[z]]^{m_j}$ and $A_j(z)w(z)\equiv0\bmod z^{h+1}$, then
$w(0)=0$. In particular $A_j$ has full column rank over $F((z))$.
\end{lemma}
\begin{proof}
Suppress $j$ and write $m=m_j$, $Y=Y_j$. Suppose $w(0)\ne0$.
All $h+1$ coefficient columns of
\[
             U(z)=z^h\sum_{a=1}^m R_a(1/z)w_a(z)\pmod {z^{h+1}}
\]
lie in $V$. Take $K_1$ to be the relative algebraic closure of $K_0(Y)$
in $F$ and use a basis beginning with $x_1=Y$. Changing the basis of
derivatives transports the columns and their annihilator by inverse
row operations. After projection to $J_{K_1}$ the expression becomes
\[
                  z^h\sum_{a=1}^m w_a(0)J_{K_1}(b_a).
\]
The projected rank is at most one. Since $q\ge m$ and the increase of
transcendence degree is one, \eqref{eq:budget} bounds the original rank by
\begin{equation}\label{eq:jetupper}
                         a+1\le4r-m+1 .
\end{equation}

We obtain a lower bound by restricting the jets to one formal curve.
Adjoin algebraically independent $T_{i,l}$, $1\le i\le s$, $l\ge1$,
to $F$ to form $F'$, and put
\begin{equation}\label{eq:deriv}
       D=\sum_i T_{i,1}\partial_i+
            \sum_{i,l\ge1}T_{i,l+1}\frac{\partial}{\partial T_{i,l}} .
\end{equation}
Every rational function uses only finitely many variables. In a
$D$-constant, comparing the coefficients of $T_{i,l+1}$ for the largest
level $l$ present eliminates that level in characteristic zero.
Descending and then comparing the $T_{i,1}$ leaves precisely $K_0$.
The Wronskian $(D^l b_a)_{0\le l<m,\,1\le a\le m}$ is therefore
invertible. To see the criterion, divide the functions by the first
one, using the triangular product rule on the rows. Expansion down the
first column reduces the determinant to the Wronskian of the derivatives
of the other quotients. A constant dependence of these derivatives gives
a constant dependence of the original functions, proving the assertion
by induction.

The formal Taylor map $f\mapsto f(u)=\sum_{l\ge0}D^lf\,u^l/l!$
respects products. Change the parameter to $t=\log(Y(u)/Y)$, whose
linear coefficient is $T_{1,1}/Y\ne0$. Taking coefficients through
degree $h$ is an $F'$-linear map on the extended jet space, since
$D^l$ restricted to $F$ is an $F'$-linear combination of the partial
derivatives through order $l$. The invertible Wronskian permits a
constant invertible change of columns over $F'$ giving
$B_i(t)=t^i+O(t^m)$ for $0\le i<m$. The image of $U$ is now
\begin{equation}\label{eq:arc}
         z^h \exp(t/z)\sum_{i=0}^{m-1}W_i(z) B_i(t)
             \pmod{t^{h+1},z^{h+1}},\qquad W(0)\ne0 .
\end{equation}
Here we first retain the coefficients of $t^l$ for $l\le h$, so all
powers of $z$ are nonnegative. The change of columns is independent of
$z$. The weights are applied after differentiating.

Set $s_0=\min_i(\ord_z W_i+i)\le m-1$, with $\ord_z0=+\infty$.
For $m-1\le l\le h$ the first possible power of $z$ in the coefficient
of $t^l$ is $h-l+s_0$. Its coefficient times $l!$ is
\begin{equation}\label{eq:leading}
        Q(l)=\sum_{\ord_z W_i+i=s_0}
            ([z^{s_0-i}]W_i)\, l(l-1)\cdots(l-i+1) .
\end{equation}
Indeed, replacing $t^i$ by any term of degree at least $m$ gives a
strictly higher power of $z$. The falling factorials have distinct
degrees, so $Q$ is nonzero of degree at most $m-1$. Except for at
most $m-1$ rows, the initial powers are distinct and in $[0,h]$.
These rows are independent. Scalar extension preserves rank and
restriction to the curve cannot raise it. The rank is thus at least
$h-2m+3$, contradicting \eqref{eq:jetupper} since $h=8r$ and $m\le4r$.
Finally any nonzero Laurent series kernel vector can be rescaled to
one with nonzero constant term.
\end{proof}

\subsection{Only the first nonzero layer is needed}\label{sec:span}
Let $\mathcal R=F[[z]]$. Extend the $\partial_i$ coefficientwise,
holding $z$ fixed. For variables $\jt=(T_1,\ldots,T_s)$, independent
of those in \eqref{eq:deriv}, put
\[
      \mathcal T f=\sum_{\alpha\in\N^s}
             z^{|\alpha|}\frac{\partial^\alpha f}{\alpha!}\jt^\alpha .
\]
Here $\N$ includes zero. This is a formal ring homomorphism.

\begin{lemma}\label{lem:span}
Let $A$ be a matrix over $\mathcal R$ with $m$ columns and full column
rank over $F((z))$. For any nonzero $w\in\mathcal R^m$, the first nonzero
coefficient of $z$ in $(\mathcal T A)w$ is a vector of polynomials
in $\jt$ of total degree at most $m-1$.
\end{lemma}
\begin{proof}
Let $N\subseteq\mathcal R^m$ be the module generated by the rows of
$A$ and all their partial derivatives of every order. As a submodule
of a free module over a discrete valuation ring it is free, and it has
rank $m$ by the rank assumption. Both $N$ and $zN$ are stable under
every partial derivative by the product rule. On the $m$-dimensional
space $N/zN$ these operators are additive and obey the product rule
over $F$.

Let $V_j$ be the span in $N/zN$ of the rows of orders less than $j$.
If $V_j=V_{j+1}$, the product rule makes $V_j$ stable under every
derivative, so it contains all rows of all orders. Starting at
$V_0=0$ the dimension must therefore increase at each step until the
whole space is reached. Thus $V_m=N/zN$. By Nakayama's lemma the
rows of orders less than $m$ generate $N$. Equivalently, lifts of
a basis of $N/zN$ have unit determinant in a basis of $N$.

Write $A_\nu$ for a row and put
\[
    a=\min_{\nu,\,|\alpha|<m}
             \ord_z\big((\partial^\alpha A_\nu)w\big).
\]
This minimum is finite by the rank assumption. The generating property
makes $a$ a lower bound for all derivative orders. After including
the factor $z^{|\alpha|}$, the minimum order is at most $a+m-1$,
whereas every term with $|\alpha|\ge m$ has order at least $a+m$.
Different $\alpha$ give different monomials, so the minimum is attained
without cancellation. Throughout, $w$ is multiplied in after the
Taylor expansion of $A$.
\end{proof}

\subsection{Interpolation with different multiplicities}\label{sec:interp}
We next use the full weight $m_j$ in \eqref{eq:packing}. Assigning each
point the same maximum multiplicity would lose an additional factor
of $r$.

\begin{lemma}\label{lem:interp}
Suppose distinct nonzero points $v_j\in F^s$ with positive integer
weights $m_j$ satisfy \eqref{eq:packing}. Polynomials of degree at most
$8r-1$ can prescribe independently the Taylor coefficients of orders
less than $m_j$ at all the points $v_j$. Equivalently, if
$\deg C_j<m_j$ and
\begin{equation}\label{eq:dual}
           \sum_j \exp(v_j\cdot\jt) C_j(\jt)
                    \equiv0\pmod{(\jt)^{8r}},
\end{equation}
then every $C_j$ is zero.
\end{lemma}
\begin{proof}
Fix $j$ and form a list of $m_i$ copies of $v_i-v_j$ for each $i\ne j$.
A subspace of dimension $u\ge1$ contains at most
\[
             4r(u+1)-m_j\le (8r-m_j)u
\]
entries. Indeed, adjoining $v_j$ gives a space of dimension at most
$u+1$ containing the corresponding points and $v_j$ itself.
No entry is zero. By the matroid partition theorem of Edmonds
\cite[Theorem 1]{Edmonds}, the list splits into at most $8r-m_j$
linearly independent lists. For each list choose a linear functional
$\ell$ taking value one at every entry. Multiply the corresponding
factors $1-\ell(X-v_j)$ to obtain a polynomial $f_j$ equal to one
at $v_j$ and vanishing to order at least $m_i$ at every other $v_i$.

To prescribe a Taylor polynomial at $v_j$, divide it locally by $f_j$,
truncate through order $m_j-1$ and multiply back by $f_j$. The degree
is at most $8r-1$, and summing these polynomials handles all points.
For the dual assertion pair a polynomial $P(X)$ with a series $G$ by
$P(\partial_{\jt})G(0)$. Pairing with
$\jt^\alpha\exp(v_j\cdot\jt)$ gives $\partial^\alpha P(v_j)$.
The freedom of the Taylor coefficients now forces every $C_j$ in
\eqref{eq:dual} to vanish.
\end{proof}

\subsection{The simultaneous rank estimate}\label{sec:simultaneous}
Apply the operators $L_\nu$ and then the partial derivatives
$\partial^\alpha$ to \eqref{eq:collect}. The old columns disappear,
and the coefficients $e_{ja}\in K_0$ are constants for these operators.
After extracting $Y_j^N$, the resulting polynomial matrix has entries
\begin{equation}\label{eq:matrix}
       P_{(\nu,\alpha),(j,a)}(N)=
       Y_j^{-N}\partial^\alpha\!\left(Y_j^N Z_{j,\nu a}(N)\right),
               \qquad |\alpha|\le8r-1 .
\end{equation}
They have degree at most $h+|\alpha|$.

\begin{proposition}\label{prop:rank}
The columns of \eqref{eq:matrix} are independent over $F(N)$.
\end{proposition}
\begin{proof}
Set $N=1/z$ and multiply each row by $z^{h+|\alpha|}$.
At fixed $\nu$ the exponential generating series in $\alpha$ of the
rows in group $j$, with the truncation temporarily removed, is the
$\nu$th row of
\begin{equation}\label{eq:series}
 \exp\!\left(z^{-1}\log\frac{\mathcal T Y_j}{Y_j}\right)
       \mathcal T A_j
   = \exp(v_j\cdot\jt)\,U_j(z,\jt)\,\mathcal T A_j,\qquad
             U_j\equiv1\pmod z .
\end{equation}
This follows from the product rule. In the logarithm the linear term
is $zv_j\cdot\jt$ and the rest is divisible by $z^2$. The exponent has zero constant term in $\jt$, so its formal
exponential is defined. One can also verify the identity at each finite Taylor order
first at positive integer $N$ before substituting $1/z$, since the
coefficients there are polynomial in $N$.

Suppose there is a nonzero column relation. After clearing powers of
$z$ write its blocks as $w_j\in\mathcal R^{m_j}$. By
Lemma~\ref{lem:jet}, $A_j$ has full column rank. For each nonzero
$w_j$, Lemma~\ref{lem:span} controls the first nonzero layer of
$(\mathcal T A_j)w_j$. Take the least $z$-order over those blocks.
At that order, the relation through Taylor degree $8r-1$ has the
form \eqref{eq:dual} in every row $\nu$, since $U_j$ has constant
term one in $z$. Some row has a nonzero coefficient polynomial,
of degree less than its own $m_j$, in contradiction with
Lemma~\ref{lem:interp}.
\end{proof}

Take a nonzero maximal column minor. It has degree at most
$k(h+8r-1)=k(16r-1)$. For every exceptional $n$ the vector with
entries $Y_j^n e_{ja}$ belongs to its kernel by \eqref{eq:collect}
and \eqref{eq:matrix}. It is nonzero. Counting the distinct roots of the
minor proves the second upper bound in \eqref{eq:twosided}.

\subsection{A quadratic bound for small dimension}\label{sec:wronskian}
Group the bases again, now by ratios in $\C^\times$, and in each group
choose a representative $Y_j$ and a complex basis $(b_{ja})_{a=1}^{m_j}$
of the coefficient span. There are at least two groups. Take $D$ as
in \eqref{eq:deriv}, this time over $\C$, so its constant field is
$\C$. Write $g_j=DY_j/Y_j$ and $m=\sum_jm_j$. The $g_j$ are distinct.
Each exceptional exponent is a zero of the determinant with rows
$0\le l<m$ and columns $(j,a)$ given by
\[
  Y_j^{-N}D^l(b_{ja}Y_j^N)
   =\sum_{u=0}^l\binom lu D^u b_{ja}\,(D+Ng_j)^{l-u}1.
\]
Indeed the grouped functions are dependent over the constants, and
the determinant is their Wronskian with nonzero factors extracted.

In group $j$ multiply the columns on the right by the inverse of
$(D^u b_{ja})_{0\le u<m_j,\,1\le a\le m_j}$. This matrix is invertible by
the Wronskian criterion. Index the transformed columns by $0\le v<m_j$.
The entry is zero for $l<v$. For $l\ge v$ it has degree at most $l-v$,
with coefficient of $N^{l-v}$ equal to $\binom lv g_j^{l-v}$.
Terms with $u\ge m_j$ have strictly smaller degree.
The coefficient of the candidate top degree
\[
                      \binom m2-\sum_j\binom{m_j}{2}
                       =\sum_{j<j'}m_jm_{j'}
\]
is the determinant of this last array. Its transpose evaluates the first
$m_j$ Taylor coefficients at $g_j$ on polynomials of degree less than
$m$. The kernel is divisible by $\prod_j(X-g_j)^{m_j}$, so is zero.
This proves the asserted quadratic bound.

\subsection{Examples in every dimension}\label{sec:sharp}
We finish the proof of Theorem~\ref{thm:exceptional} with two examples.
In both take $F=\C(x_1,\ldots,x_d)$ with independent variables.

\paragraph{A long interval when $2d\le k$.}
Put $m=\floor{k/(2d)}$ and $a=k-dm$. Start with $a$ coefficient
functions attached to the base $1$, and $m$ functions attached to
each base $x_j$.
\[
    U_i=\sum_{j=1}^d x_j^{mi}\quad(1\le i\le a),\qquad
    V_{j,l}=x_j^l\quad(1\le j\le d,\ 0\le l<m).
\]
For $n=mi-l$ the sole dependence up to scale is
\begin{equation}\label{eq:one-kernel}
                    U_i-\sum_{j=1}^d x_j^n V_{j,l}=0 .
\end{equation}
Indeed the $m$ consecutive degrees $n,\ldots,n+m-1$ contain exactly
one multiple of $m$, namely $mi$. Distinct positive powers in distinct
variables form part of the monomial basis. Comparing their coefficients
forces precisely the line in \eqref{eq:one-kernel}.

For each block of length $v$ multiply its row of functions on the right
by $(I+J)^{-1}$, where $J$ is the $v\times v$ matrix with all entries
one. This fixed change of basis has $(I+J)^{-1}=I-J/(1+v)$. The new coefficient vector of the relation in each block is
a signed column of $I+J$, so it has no zero entry. The kernel is
still a line, which rules out any vanishing nonempty proper subsum.
The changed functions are nonzero since each block was independent.
Permute the terms so that a base $1$ is last. The values $mi-l$ run
once through $1,\ldots,am$, and $a\ge k/2$, $m\ge k/(4d)$.

\paragraph{An interval of length $k-1$ for all $d$.}
Choose nonzero complex constants $c_i$, with $c_k=1$, and take
$y_i=c_i x_i$ for $1\le i\le d$ and $y_i=c_i$ otherwise. For a
suitable choice of distinct $c_i$, the coefficients
\[
                b_i=\frac{1}{y_i\prod_{j\ne i}(y_i-y_j)}
\]
give nondegenerate relations $\sum_i b_i y_i^n=0$ for every
$1\le n\le k-1$. Vanishing follows by taking the leading coefficient
in Lagrange interpolation of $X^{n-1}$. To check nondegeneracy, set
all variables equal to one. For a nonempty proper subset $S$, the
resulting partial sum
\[
                \sum_{i\in S}\frac{c_i^{n-1}}{\prod_{j\ne i}(c_i-c_j)}
\]
is a nonzero rational function of the parameters. Choose $i\in S$
and $j\notin S$ and let $c_i,c_j$ coalesce at a nonzero point with
the other parameters distinct, holding $c_k=1$ fixed. Only the term
indexed by $i$ has a pole. Avoiding finitely many proper zero sets
proves the claim simultaneously. If $2d>k$, then $k-1\ge k^2/(8d)$.
This proves \eqref{eq:twosided}.

\section{One shift for all dimensions}\label{sec:shift}
The following elementary observation will let us choose the exponents
before seeing any of the components in a sequence of intersections.

\begin{lemma}\label{lem:shift}
For positive integers $M,c,T$ define
\[
       q_T=\prod_{\substack{p\mid M,\ p\nmid c\\p\le T}}(1-1/p).
\]
There is an integer $A\ge0$ such that for every integer $1\le N\le T$,
\begin{equation}\label{eq:prefix}
     \#\{1\le t\le N:\gcd(1+c(A+t),M)=1\}\ \ge\ Nq_T .
\end{equation}
\end{lemma}
\begin{proof}
Let $P$ be the product of the primes in $q_T$. The periodic function
$f(j)=\mathbf 1_{\gcd(j,P)=1}$ has mean $q_T$. Thus
$B(n)=\sum_{0\le j<n}(f(j)-q_T)$ is periodic. Choose
$0\le u<P$ minimizing $B$ on one period. For every $N\ge0$,
\[
                 \sum_{j=0}^{N-1} f(u+j)=Nq_T+B(u+N)-B(u)\ge Nq_T.
\]
By the Chinese remainder theorem choose $A\ge0$ so that
\[
 1+c(A+t)\equiv
 \begin{cases}
          c(u+t-1)\pmod p & (p\mid P),\\
          ct\pmod p & (p\mid M,\ p\nmid c,\ p>T).
 \end{cases}
\]
After cancellation of $ct$ these are conditions only on $A$.
The second line never vanishes for $1\le t\le T$, and the primes
dividing $c$ impose no condition. This also covers $P=1$.
\end{proof}

\begin{corollary}\label{cor:cut}
Suppose $M$ is $c$ times an integer supported on $\calP$. With $\rho$
as in Theorem~\ref{thm:general}, an absolute $D\ge1$ and a single
$A\ge0$ can be chosen so that, for every $1\le d\le k$,
\begin{equation}\label{eq:threshold}
 T_d=\ceil{D k R_d\rho},\qquad
 \#\{1\le t\le T_d:\gcd(1+c(A+t),M)=1\}>16k R_d .
\end{equation}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:shift} with $T=T_1$. By Mertens' product theorem
\cite[Chapter 2]{MV},
\[
   q_T^{-1}\le \rho\prod_{k<p\le T}(1-1/p)^{-1}
          \ll \rho\,\frac{\log(2T)}{\log(2k)}
          \ll \rho(1+\log D),
\]
since $\rho\ll\log(2k)$ and $R_1=k$. Choose $D$ so that $D/(1+\log D)$
exceeds $16$ times the absolute implied constant. The prefixes are
nested, so \eqref{eq:prefix} gives the assertion for every $d$.
\end{proof}

\section{The projective argument}\label{sec:projective}
We prove Theorem~\ref{thm:general}. Start with an arbitrary nonempty
finite sample of the counted tuples, and choose one witness vector
$b$ for each. There are finitely many relevant $\beta_j\in\mathcal B$
and a common positive integer $h$ such that all the sample coordinates
are products of roots in $\mu(\calP)$ and integral powers of
$\omega_j=\beta_j^{1/h}$. Take $M$ equal to $c$ times the least common
multiple of the orders of the roots occurring in these products.
Choose $A$ as in Corollary~\ref{cor:cut}, and write $B=1+cA$.

\subsection{Conjugating a whole sample}
For $t\ge1$ with $\gcd(B+ct,M)=1$, call $t$ admissible and set
$n=B+ct$. There is an automorphism $\sigma_t$ of $\C$ fixing $K$
and acting on all the sample coordinates by the $n$th power map.
Indeed the cyclotomic automorphism $\zeta_M\mapsto\zeta_M^n$ of
$\K M$ fixes $\K M\cap K$, since this intersection lies in $\K c$
and $n\equiv1\bmod c$. This gives a
$K$-automorphism of $K(\mu_M)$ by Galois theory. Explicitly, the image
of the restriction map to $\K M$ has fixed field $\K M\cap K$.

The $\omega_j$ remain algebraically independent over $K(\mu_M)$,
which is algebraic over $K$. Complete them to a transcendence basis
of $\C$ over $K(\mu_M)$. Replacing them by $\omega_j^n$ and keeping
the other basis elements gives a second transcendence basis, since
the old and new lists are algebraic over each other. The resulting
isomorphism of rational function fields extends to their algebraic
closures. The same $\sigma_t$ therefore works for every sample point.

For that point set $w_i=b_i z_i^B$. Conjugating \eqref{eq:witness}
gives a nondegenerate equation for every admissible $t$,
\begin{equation}\label{eq:cuts}
               \sum_{i=1}^k \sigma_t(a_i)w_i z_i^{ct}=0 .
\end{equation}
All these equations use the same lift $([z],[w])$. Their bidegrees are
$(ct,1)$, regardless of the size of $B$.

\subsection{Cuts on individual components}
Begin with $V\times\PP^{k-1}$. Retain only irreducible components
containing at least one lifted sample point, keeping distinct occurrences
separate. On a retained component $U$, write $d$ for the dimension of
its first projection. If $d=0$, stop on $U$. It accounts for only one
normalized tuple~$z$.

If $d>0$, consider in $\C(U)$ the functions
\[
             y_i=(z_i/z_k)^c,\qquad b'_i=w_i/w_k .
\]
All are nonzero because $U$ contains a sample point. The $y_i$ have
transcendence degree $d$ over $\C$, as taking positive integral powers
preserves the transcendence degree of the coordinate ratios. Any
\eqref{eq:cuts} vanishing identically on $U$ is nondegenerate there.
An identically vanishing proper subsum would also vanish at the sample
point. Theorem~\ref{thm:exceptional} and Corollary~\ref{cor:cut}
provide an admissible $t\le T_d$ whose equation does not vanish
identically. Intersect with this equation and retain the components
meeting the sample. Every resulting component has dimension $\dim U-1$.
All sample points on $U$ survive the cut.

\subsection{The degree count}\label{sec:degree}
Let $H_1,H_2$ be the two hyperplane classes and put
\[
        D_l(U)=H_1^l H_2^{\dim U-l}[U]
\]
for the intersection number, with out-of-range indices interpreted
as zero. Then $D_l(U)=0$ for $l>d$, by taking general hyperplanes on
the first factor. A stopped component has $D_0(U)\ge1$.
For a genuine cut its retained children satisfy
\begin{equation}\label{eq:child}
  \sum_{U'}D_l(U')\le ctD_{l+1}(U)+D_l(U)
          \le cT_{l+1}D_{l+1}(U)+D_l(U),\qquad 0\le l\le s.
\end{equation}
On the integral variety $U$ the chosen section is nonzero, so it
defines an effective Cartier divisor of class $ctH_1+H_2$
\cite[Chapter~2]{Fulton}. Its components have positive multiplicities
and nonnegative multidegrees. Discarding components and
multiplicities gives the first inequality. In the last inequality
the first term matters only if $l+1\le d$, when $T_d\le T_{l+1}$.

Carry each stopped component forward unchanged, so the last bound
also holds for it. Initially the total degree vector has only its
$s$th entry nonzero, equal to $\Delta$. After $s+k-1$ rounds all
components have stopped. In the recurrence \eqref{eq:child}, an
index either stays put at cost one or decreases from $l$ to $l-1$
at cost $cT_l$. A path from $s$ to zero uses precisely $s$ decreases.
The number of tuples in the sample is consequently at most
\begin{equation}\label{eq:path}
        \Delta\binom{s+k-1}{s}\prod_{l=1}^s cT_l .
\end{equation}
This proves \eqref{eq:variety}. For $1\le s\le k-1$ we also have
\begin{equation}\label{eq:dimension}
   \prod_{l=1}^s R_l\le\frac{(2k)^s}{s!}
      \le (2ek/s)^s,\qquad
   \binom{s+k-1}{s}\le(2ek/s)^s.
\end{equation}
Taking $V=\PP^{k-1}$ and using $k^k\le e^k k!$ proves the total bound.
Since the estimates hold for every finite sample with the same constants,
they hold for the full set. This completes the proof of
Theorem~\ref{thm:general}.

\section{Roots in a rational subspace}\label{sec:concentration}

The projective bound uses the product over primes up to $k$. For
rational relations we shall replace this cutoff by $\log k$. The
reason is that a small set of roots supported on sufficiently large
primes is almost linearly independent. We first prove the precise
subspace bound that we need.

For $u\ge1$ and a finite set of primes $\calP$ put
\[
              J_u(\calP)=\prod_{p\in\calP}
                    \max\{1,p/(p-1)^u\}.
\]
For $u>1$ this definition works also for infinite sets, since only
finitely many factors can exceed one. Write $r(S)=\dim_\Q\Span_\Q S$
for a finite set of roots.

\begin{lemma}\label{lem:density}
For every finite $S\subset\mu(\calP)$ and $u\ge1$,
\begin{equation}\label{eq:density}
                  |S|\le r(S)^u J_u(\calP).
\end{equation}
At $u=1$ one may take just the primes dividing the orders in $S$.
\end{lemma}
\begin{proof}
Induct on the common order $m$, the least common multiple of the
orders in $S$. The empty set and $m=1$ are immediate.
If $p^e\parallel m$ with $e\ge2$, group the roots by their exponents
modulo $p$ at $\zeta_{p^e}$. After removing the representative power
in each group we have subsets of $\mu_{m/p}$. Their ranks add, since
$1,\ldots,\zeta_{p^e}^{p-1}$, with all intervening powers, form a
basis over $\K{m/p}$. The result follows from
$\sum r_i^u\le(\sum r_i)^u$.

Now suppose $p\parallel m$. Split $S$ into columns $\zeta_p^i S_i$,
$0\le i<p$, with $S_i\subseteq\mu_{m/p}$, and set $r_i=r(S_i)$,
$r=r(S)$. Deleting any one column leaves independent directions over
$\K{m/p}$, so $\sum_i r_i-\min_i r_i\le r$. Put $a=\min_i r_i$.
For a fixed $a$ the sum of the $u$th powers is largest when all
available excess above $a$ is placed in one column, by convexity.
Thus
\[
  \sum_i r_i^u\le (r-(p-2)a)^u+(p-1)a^u
           \le r^u\max\{1,p/(p-1)^u\}.
\]
The second bound uses convexity on $0\le a\le r/(p-1)$ and evaluates
the two endpoints. The induction hypothesis for the columns now
proves \eqref{eq:density}.
\end{proof}

For $x>0$ set
\[
        L_{\calP}(x)=\prod_{\substack{p\le\log(2x)\\p\in\calP}}
                                      (1-1/p)^{-1}.
\]
In particular $L_{\calP}(x)\ll\log\log(3x)$ for $x\ge1$.
We allow any subspace of $\C$ over $\Q$ in the following maximum.

\begin{theorem}\label{thm:subspace}
Uniformly for nonempty sets of primes $\calP$, as $r\to\infty$,
\begin{equation}\label{eq:subspace}
        \max_{\dim_\Q U=r}|U\cap\mu(\calP)|
                        =(1+o(1))\,r L_{\calP}(r).
\end{equation}
For all primes the right side is asymptotic to
$e^\gamma r\log\log r$, where $\gamma$ is Euler's constant.
\end{theorem}
\begin{proof}
For $y>2$ take
\begin{equation}\label{eq:uy}
                u_y=1+\frac1{(y-1)\log(y-1)} .
\end{equation}
For $p>y$ the inequality $\log(1+1/(p-1))\le1/(p-1)$ shows that
$p/(p-1)^{u_y}\le1$. Apply Lemma~\ref{lem:density} to arbitrary
finite subsets of the intersection with $y=\log(2r)$.
Since $r^{u_y-1}=1+o(1)$ this gives the upper bound, including
finiteness.

For the lower bound put $m=\prod_{p\in\calP,\,p\le y/2}p$.
The prime number theorem gives $\varphi(m)\le r^{1/2+o(1)}$.
Take $\floor{r/\varphi(m)}$ disjoint translates of $\mu_m$ by
elements of the infinite group $\mu(\calP)$. Their union has rank
at most $r$. By Mertens' product theorem
\[
        1\le L_{\calP}(r)\big/(m/\varphi(m))
                  \le\prod_{y/2<p\le y}(1-1/p)^{-1}=1+o(1).
\]
Extending the span to dimension $r$ proves the assertion.
\end{proof}

\subsection{Counting one row by two powers}

A row may have its own rational coefficients. Our task is to count
the multisets that admit such coefficients. We will represent each
root $x$ by two powers $(x^B,x^C)$ and construct a polynomial that
separates each ordered row from all the others. The key point is
to use a common pair of exponents and keep the total degree small.

\begin{theorem}\label{thm:space}
Let $W\subseteq\C$ be a rational vector space of dimension $b$,
and let $m$ be a positive integer. The number of multisets of $u$
roots in $\mu_m$ admitting nonzero rational coefficients whose
weighted sum belongs to $W$ and whose nonempty weighted subsums
are all nonzero is at most
\begin{equation}\label{eq:space}
                C^{b+u}\rho_*^u,\qquad \rho_*=m/\varphi(m).
\end{equation}
\end{theorem}

\begin{proof}
First count the ordered, rationally independent rows
$x=(x_1,\ldots,x_u)$ satisfying the hypothesis, with $u\ge1$.
Put $R=b+u$ and $G=(\Z/m\Z)^\times$. We may assume there is at least one such row.
For each $x$ extend its entries to a rational basis $v_1,\ldots,v_r$ of
$\Span_\Q\{x_i\}+(W\cap\K m)$, in that order. Thus $u\le r\le R$.
For $t\in G$ let $X_t=(\sigma_t v_l)_{l=1}^r$, where $\sigma_t$
raises $m$th roots to the power $t$.

\paragraph{Balancing the conjugates.}
We can rescale the rows by nonzero scalars and make an invertible
change of columns so that the new rows $V_t$ satisfy
\[
 \sum_t V_t^*V_t=I_r,\qquad
 \max_t\norm{V_t}^2\le 4r/|G|.
\]
Indeed, the conjugate matrix has rank $r$ by separability, as is
seen by extending the $v_l$ to a basis of $\K m$. Fix a nonzero
maximal minor on rows $J$. The minors on the translates $aJ$, $a\in G$, are nonzero
by conjugation. Counting translates with multiplicity, each row
occurs $r$ times. Among
the indicated transformations with orthonormal columns choose one
for which $\sum_{a\in G}\log|\det V_{aJ}|$ is within $r/2$ of
its supremum. This supremum is finite since each minor has
absolute value at most one. Halve a row of squared norm $h\le1$
and orthonormalize the columns again. The Gram determinant
before orthonormalization is $1-3h/4$ by the rank one determinant
formula. Hence the change in the sum is
\[
 -r\log 2-\tfrac12|G|\log(1-3h/4)
       \ge -r\log 2+3|G|h/8 .
\]
This is at most $r/2$, giving the bound. Extend $V_t$ by zero
off $G$.

\paragraph{Sampling a square.}
Draw $A,B,C$ independently and uniformly modulo $m$ and condition
on $\gcd(B,C,m)=1$. This event has probability
$\prod_{p\mid m}(1-p^{-2})\ge\prod_{n\ge2}(1-n^{-2})=1/2$.
Write $t_{jk}=A+jB+kC$. For each positive integer $T$ and every
translate $Q$ of $\{0,\ldots,T-1\}^2$ in $\Z^2$, a complex
function $f$ on $\Z/m\Z$ of mean $\bar f$ satisfies
\[
 \E\left|T^{-2}\sum_{(j,k)\in Q}f(t_{jk})-\bar f\right|^2
   \ll \frac{1}{mT^2}\sum_t |f(t)|^2 .
\]
To see this, average first over $A$ and use Parseval. For a
nontrivial character $\chi$ of order $d$, put
$H(s)=|T^{-1}\sum_{0\le j<T}\chi(js)|^2$. Before conditioning,
its mean is $1/d+e$, where
$e=a(d-a)/(dT^2)$ and $a$ is the remainder of $T$ modulo $d$.
This follows by counting pairs of indices equal modulo $d$.
The event $\chi(B)=\chi(C)=1$ has probability $1/d^2$ before
conditioning. There $H(B)H(C)=1$ and $d$ divides both $B$ and
$C$, so the conditioning excludes this event. By independence
before conditioning, the conditional mean of $H(B)H(C)$ is at most
$2((1/d+e)^2-1/d^2)\le6/T^2$, since $e\le\min(1/T,d/T^2)$.
This is the factor multiplying the squared Fourier coefficient
of $\chi$ after averaging over $A$. Translating the square affects
only a phase, which proves the assertion.

Apply it entrywise to $f(t)=mV_t^*V_t$. For
$G_Q=mT^{-2}\sum_{(j,k)\in Q}V_{t_{jk}}^*V_{t_{jk}}$ this gives
\[
 \E\norm{G_Q-I_r}_{\rm F}^2
 \ll \frac{m}{T^2}\sum_t\norm{V_t}^4
 \ll \frac{\rho_*r^2}{T^2},
\]
where the subscript denotes the Frobenius norm.

\paragraph{From rank to degree.}
Let $d_T$ be the rank deficit from $3r$ of the rows
\[
       (V_{t_{jk}},\,jV_{t_{jk}},\,kV_{t_{jk}}),
                      \qquad 0\le j,k<10T .
\]
Set $d_0=3r$. For $T\ge1$ use the three squares of side $T$
starting at $(0,0),(8T,0),(0,8T)$. Intersect the spectral
subspaces of their $G_Q$ for eigenvalues in $[1/2,3/2]$ to obtain
$L\subseteq\C^r$ of codimension at most
$4\sum_Q\norm{G_Q-I_r}_{\rm F}^2$.

After multiplying the first column block by $8T$, the kernel
meets $L^3$ only at zero. Indeed, a vector $(a,b',c')$ in this
intersection satisfies
$V_{t_{jk}}(8Ta+jb'+kc')=0$. On each square $Q$ put
$N_Q(v)^2=mT^{-2}\sum_{(j,k)\in Q}|V_{t_{jk}}v|^2$.
For $v\in L$ we have
$\norm v/\sqrt2\le N_Q(v)\le\sqrt{3/2}\norm v$.
On the first square the triangle inequality gives
$8N_Q(a)\le N_Q(b')+N_Q(c')$.
If $M=\max(\norm{b'},\norm{c'})=\norm{b'}$, use the square
starting at $(8T,0)$. There $j\ge8T$ and $k<T$, so
$8N_Q(b')\le8N_Q(a)+N_Q(c')$.
Use the third square if $M=\norm{c'}$. It follows that
\[
 8M\le\sqrt3(8\norm a+M)\le(6+\sqrt3)M .
\]
Thus $M=0$ and $a=0$.
Consequently $d_T\le3\operatorname{codim}L$,
so
\[
 \E d_T\ll\min\{r,\rho_*r^2/T^2\}\qquad(T\ge1).
\]
For each row $x$,
fix the basis and the balancing transformations before sampling.
Splitting the sum at $\ceil{\sqrt{\rho_*R}}$ gives
$\E\sum_{T\ge0}d_T(x)\le C_0R\sqrt{\rho_*R}$.
For each $x$, Markov's inequality gives
$\sum_T d_T(x)\le2C_0 R\sqrt{\rho_*R}$ with probability at least $1/2$. The sampling law is common to all
$x$, so some triple works for at least half the ordered rows.

Fix that triple. For each retained $x$, extend a basis of the
rows defining $d_T$ as the squares $[0,10T)^2$ increase. The finite
deficit sum implies eventual full rank. At stage $T$ we add
$d_{T-1}-d_T$ rows, each with $j+k<20T$. Their total cost is
at most
\[
 20\sum_{T\ge1}T(d_{T-1}-d_T)=20\sum_{T\ge0}d_T .
\]
All selected $t_{jk}$ are units.
Undo the
row scalings and changes of columns in the three blocks. Keep
the first $r$ columns and the first $u$ of each remaining block.
Select a nonsingular square minor of order $r+2u$ in these
columns. Its rows have total cost at most
$D=\ceil{C_1R\sqrt{\rho_*R}}$ for an absolute $C_1$.

\paragraph{Interpolation.}
Write $\xi_i=x_i^B$, $\eta_i=x_i^C$. On the rows of the minor
let $X$ denote the first $r$ columns. Divide the other two
columns for each $i$ by $x_i^A$ to obtain entries
$j\xi_i^j\eta_i^k$ and $k\xi_i^j\eta_i^k$. Replace these entries
by the polynomials
\[
 \frac{Y_i^j-\xi_i^j}{Y_i-\xi_i}Z_i^k,\qquad
 \xi_i^j\frac{Z_i^k-\eta_i^k}{Z_i-\eta_i}.
\]
A divided difference with exponent zero is the zero polynomial.
Each entry in row $(j,k)$ has degree at most $j+k$, so the
determinant has total degree at most $D$. It is nonzero at
$(\xi,\eta)$ since multiplying the two columns there by
$\xi_i,\eta_i$ restores the preceding matrix.

For another admissible row $w$ with rational witness $c_i$ put
$Y_i=w_i^B$, $Z_i=w_i^C$. The vector with entries
$\sum_i c_iw_i^A Y_i^j Z_i^k$ belongs to the column space of $X$:
it consists of the conjugates of the weighted sum in $W\cap\K m$.
The vector with entries $\xi_i^j\eta_i^k$ is also in that space,
since $\xi_i^j\eta_i^k=x_i^{-A}\sigma_{t_{jk}}(x_i)$.
Multiply the two new columns for $i$ by $c_iw_i^A(Y_i-\xi_i)$
and $c_iw_i^A(Z_i-\eta_i)$ respectively, and sum over $i$. The
entry in row $(j,k)$ is
\[
 \sum_i c_iw_i^A(Y_i^j Z_i^k-\xi_i^j\eta_i^k).
\]
This vector therefore belongs to the column space of $X$.
Choose integers $s,t$ with $sB+tC\equiv1\pmod m$. Since
$w_i=Y_i^sZ_i^t$ and all $c_i$ are nonzero, at least one column
multiplier is nonzero if $w\ne x$. This is a nontrivial dependence
among the columns, so the determinant vanishes at every other row.

Evaluation at the retained rows proves linear independence of
their polynomials. Each unordered set gave $u!$ ordered rows before
the selection of the common triple, so the number of sets is at most
\[
 \frac{2}{u!}\binom{D+2u}{2u}
 \le (C_2\rho_*)^u(R/u)^{3u}\le C_3^{b+u}\rho_*^u .
\]
We used $u!\ge(u/e)^u$ and $(1+b/u)^{3u}\le e^{3b}$.

\paragraph{Removing independence.}
For a nonempty multiset expand its nonzero weighted sum in a
basis chosen from its entries. The support of this expansion is
an independent set of the type just counted. Remove one occurrence
of each selected root. With their original coefficients the
remaining terms have sum in the span of the removed set, and
still have no nonempty zero subsum. Iterate. The successive
positive sizes form a composition of $u$. Each new target
space is the span of the preceding set, so the sum of their
dimensions, including $b$, is at most $b+u$. The selected sets
recover the multiset by taking their multiset union. Multiplying
the bounds for independent sets and summing over at most $2^u$
compositions proves \eqref{eq:space} after increasing $C$.
The empty multiset is immediate.
\end{proof}

\section{Counting tuples with a bound on the coefficients}\label{h:setup}

For a set of primes $\calP$ put
\[
 \rho(u)=\prod_{\substack{p\in\calP\\ p\le u}}(1-1/p)^{-1}.
\]
In this section all the roots belong to $\mu(\calP)$, the group of
roots whose orders have prime factors only in $\calP$. For $\beta\ne0$
let $A_{H,\calP}(n;\beta)$ count ordered tuples $(z_1,\ldots,z_n)$
for which there are integers $0<|a_i|\le H$ with
\begin{equation}\label{h:affine}
 \sum_{i=1}^n a_i z_i=\beta,\qquad
 \sum_{i\in I}a_i z_i\ne0\quad
       (\varnothing\ne I\subseteq\{1,\ldots,n\}).
\end{equation}
Let $R_{H,\calP}(k)$ denote the restriction of $R_H(k)$ to this
group. Each tuple is counted once, even when there are several
choices of coefficients. In both counts the convention $H=\infty$
allows arbitrary nonzero rational coefficients.

\begin{theorem}\label{h:general}
For $H$ a positive integer or infinity, $n\ge1$ and $k\ge2$,
\begin{equation}\label{h:bounds}
\begin{aligned}
 A_{H,\calP}(n;\beta)
   &\le n!\,\big[C\rho(\min\{H,\log(2n)\})\big]^n,\\
 R_{H,\calP}(k)
   &\le (k-1)!\,\big[C\rho(\min\{H,\log(2k)\})\big]^{k-1}.
\end{aligned}
\end{equation}
The constant is absolute and the first estimate is uniform in
$\beta\in\C^\times$.
\end{theorem}

We prove the two cutoffs separately. For finite $H$ we first determine
the components at primes above a fixed power of $H$. The difficulty
is that when one component has been determined, its unknown
coefficient can still affect many subsequent equations. We keep an
affine lattice of possible coefficients. At each step the change in
a single lattice invariant bounds the dimension of a space of possible
targets. The second cutoff, in terms of the length alone, will use
the much larger rational rank of short lists on large primes.

\subsection{A finite problem in each coset}

Fix a solution of \eqref{h:affine}, including its coefficients.
Subtract any other solution and partition the difference into
minimal vanishing subsums. Every block meets both lists and has at
most $2n$ terms. After division by any one root in a block, the
orders in that block divide
\[
              D_n=\prod_{\substack{p\in\calP\\p\le2n}}p.
\]
This is the usual reduction in Mann's theorem \cite{Mann}. Indeed,
if $p^2$ divides the common order $m$ of a normalized block, group
its terms in the cosets of $\mu_{m/p}$. The extension has degree $p$,
and the $p$ coset directions are independent over $\K{m/p}$.
Minimality forces only the coset containing $1$ to occur, contradicting
the choice of $m$. For $p\parallel m$ write the relation in the $p$
directions $\zeta_p^i$ over $\K{m/p}$. Their only relation is the
constant one. The row sums are therefore equal, and if the axis is
used they are nonzero by minimality. Thus all $p$ rows occur.

It follows that the occupied cosets of $\mu_{D_n}$ and the sum in
each coset are the same as in the reference solution. Each sum is
nonzero. Divide in each coset by a fixed representative. It suffices
to count unordered multisets of size $s\le n$ in $\mu_{D_n}$ with
a fixed nonzero target and no nonempty zero subsum. Indeed, the
positive sizes in a fixed order of the cosets have at most $2^n$
choices, and the resulting multiset has at most $n!$ orderings.
For the cutoff at $H$ we will allow an arbitrary fixed squarefree
common order supported on $\calP$.

\subsection{Counting several rows with a common constraint}

We describe counts by assigning a mass to each possible choice after
any given sequence of previous choices. We require that these masses
sum to at most one, and call the negative logarithm of a mass its cost.
For a complete record the costs add, since the masses multiply.
The total mass of all terminal records is at most one. If the records
determine the objects and every object admits a record of cost at
most $L$, there are at most $e^L$ objects. In particular $N$ choices
cost $\log N$, and a positive integer $j$ can be given at cost
$O(j)$ by unary coding. We fix one witness for each object whenever
needed.

We shall use Theorem~\ref{thm:space} in the following form.
Consider nonempty rows of specified lengths $u_i$ with roots in a
fixed squarefree group of order $m_*$, and put
$\rho_*=\prod_{p\mid m_*}(1-1/p)^{-1}$. Take nonzero rational
coefficients with no nonempty zero subsum in any row. Suppose the
vector of row sums belongs to a given rational affine space of
dimension $b$. Then the row multisets can be specified at cost
\begin{equation}\label{h:rows}
         \left(\sum_i u_i\right)\log\rho_*
                     +O\left(b+\sum_i u_i\right).
\end{equation}
Indeed, process the rows in order. If the projection of the current
space to the next row has affine dimension $b_i$, its linear span has
dimension at most $b_i+1$. By Theorem~\ref{thm:space} there are at
most $C^{b_i+1+u_i}\rho_*^{u_i}$ choices for the multiset in this
row. Intersect the current space with the condition that the row sum
belong to the rational span of that multiset. The dimension drops
by at least $b_i-u_i$. Hence $\sum b_i\le b+\sum u_i$, proving
\eqref{h:rows}. This argument applies also to the column model
of Section~\ref{h:lattice}, by its rational identification with the
cyclotomic field.

\subsection{Recovering the large prime components}\label{h:coarse}

For the height estimate write $n$ temporarily for the length of a
single finite problem. Fix a sufficiently large absolute integer $K$
and put
\begin{equation}\label{h:scales}
                 P=(2H)^K,\qquad Y=P^{20}.
\end{equation}
Write every root uniquely as $h d x$ with factors on the high primes
$p>Y$, the middle primes $P<p\le Y$ and the low primes $p\le P$,
respectively. We use only axes dividing the fixed squarefree order.
Call $g=hd$ the projection above $P$. Mertens' estimate gives
\begin{equation}\label{h:mertens}
               \rho(Y)\ll\rho(P)\ll\rho(H),
 \qquad        \sum_{P<p\le Y}1/p\ll1.
\end{equation}
The bounds hold uniformly in $\calP$ by bounding the additional
factors by the product over all primes in the relevant interval.

\begin{proposition}\label{h:projection}
For a fixed target the multiset of projections above $P$ has at
most $C^n$ possibilities.
\end{proposition}

We first treat a vanishing sum. Let $S$ be a set of distinct
projections containing $1$ and assume
\begin{equation}\label{h:block}
                    \sum_{g\in S}g\otimes v_g=0
\end{equation}
with no nonempty proper vanishing subsum. Here each $v_g\ne0$ is
a sum of low roots with nonzero integral coefficients of absolute
value at most $H$. The total number of terms used in these sums is
at most $n$. We claim that the number of possible sets $S$ is at
most $C^n$.

\paragraph{Integer linear functionals.}
Independently on each low prime axis choose a uniform
$a\in\Z/p\Z$ and pair each digit $i$ with $a-i$, omitting fixed
points. Record the differences on the pairs in a fixed orientation.
This kills constant lists. If two distinct choices $a,a'$ give
zero on a list, the list is invariant under both reflections and
hence under translation by $a-a'$. It is then constant, since $p$
is prime. Thus a nonconstant list, even with vector entries, is
killed with probability at most $1/p$. This includes $p=2$.

Apply these maps successively to a nonzero tensor, treating all other
coordinates as vector entries. With
$\rho_0=\prod_{p\le P}(1-1/p)^{-1}$ the probability of a nonzero
output is at least $1/\rho_0$. A single root maps to zero or to
a signed coordinate vector. Take $q=\ceil{2\rho_0}$ independent copies of the map. Multiply
every output coordinate in every copy by an independent uniform
member of $\{-1,0,1\}$ and sum. The resulting functional $\ell$
takes integer values on the roots and satisfies
\[
 |\ell(x)|\le q,\qquad
 \Prob\big(\ell(v)\ne0\big)\ge
 \delta:=\tfrac23(1-e^{-2})>\tfrac12\qquad(v\ne0).
\]
Indeed the probability that all copies vanish is at most
$(1-1/\rho_0)^q\le e^{-2}$. Otherwise fix a nonzero output coordinate
before sampling the multipliers. Conditional on all other multipliers,
at most one of the three choices for this coordinate can give zero.
The same proof applies with extra vector factors left unchanged.

Apply $\ell$ to the low factors in \eqref{h:block}. With $L=Hq$,
the integers $b_g=\ell(v_g)$ satisfy
\[
             \sum_g b_g g=0,\qquad
             \sum_g\ceil{|b_g|/L}\le n .
\]
Since $q\ll\log(2P)$, we may choose $K$ in \eqref{h:scales} so that
$P\ge(C_0(2L))^{K_0}$ as required by Proposition~\ref{prop:scalar},
uniformly for $H\ge1$. Partition the nonzero terms into minimal
vanishing blocks. For any fixed nonempty proper subset of $S$, the
probability that some block meets both it and its complement is at
least $\delta$. Indeed, its partial tensor sum is nonzero before
applying the functional, and a nonzero partial sum afterwards forces
a crossing block.

\paragraph{Partial recovery of a tree.}
Form the tree of digit prefixes of $S$, reading the primes in
decreasing order. Suppress vertices with just one child. At each
branch vertex $W$ write $p_W$ for the prime where its children
separate, and order them by their digits there. Put $p_U=0$ at
each leaf $U$. The ordered shape costs $O(n)$ since it has at most
$2n-1$ vertices. Given the shape, list first all the branching
primes, then for each edge $W\to U$ the string
\begin{equation}\label{h:edge}
  \text{digits common to the leaves below $U$ at $\max\{P,p_U\}<q'\le p_W$}.
\end{equation}
Every digit above the first branching prime is trivial since
$1\in S$. Thus the list determines $S$.

Attach each scalar block to the lowest
common ancestor $W$ of its leaves. The largest prime where the
block differs is $p_W$, so the prime axis argument gives
$p_W\le|\text{block}|$. Indeed, all $p_W$ row sums on this
axis agree. At least two rows are occupied, so their common sum
cannot vanish by minimality. Every row is therefore occupied. Divide by one member of the block.
By Proposition~\ref{prop:scalar} the normalized array costs $O(N)$,
where $N=\sum_{\mathrm{block}}\ceil{|b_g|/L}$. This includes
the cost of giving $N$, which is at least the size of the block.
Record $p_W$ and the digits of the dividing member for $P<q'\le p_W$.
This costs $O(p_W)$ by Chebyshev's estimate and yields the suffix
of every member starting at $p_W$. List the blocks in preorder of
their attachment vertices, giving the count at each vertex in unary,
including zero. Since the $N$ sum to at most $n$, the cost is $O(n)$.

Each suffix travels from its attachment vertex to its leaf. One
bit on each edge indicates whether any of these paths uses it.
Visit every vertex in preorder, even when no suffix arrives from
its parent. At a branch vertex $W$ pool the arriving suffixes with
those attached there. The marked children are exactly those
represented in this pool. If there is just one, pass it the whole
pool. If there are at least two, the largest prime of disagreement
in the common range of the suffixes is $p_W$. Indeed all include
it and agree above it wherever defined. Group the suffixes by
that digit and pass the groups in order to the marked children.
This recovers $p_W$ whenever two children are marked. Given the
branching primes, it also recovers \eqref{h:edge} on every marked edge.

For each edge, a block crossing the cut of its child subtree
marks the edge. Thus each edge is marked with probability at least
$\delta$. At a branch vertex fix two children. By the union bound
both edges are marked with probability at least
$\eta:=2\delta-1>0$. Hence each entry of the list can be read
from the record and its predecessors with probability at least
$\eta$. The marks specify which entries to read.

\paragraph{Counting from partial recovery.}
Fix an ordered shape with $M>0$ possible sets $S$ and one witness
for each set. The common order is fixed, so $M$ is finite. Put the uniform
distribution on their lists. Along any list let $\pi_i$ be the
conditional probability of its $i$th entry given its predecessors.
Then $\prod_i\pi_i=1/M$. For each list there is a record for
which the sum of $-\log\pi_i$ over the readable entries is at
least $\eta\log M$, by averaging over the choice of the functional.

Fix such a record. Generate a list successively, forcing the
readable entries as prescribed by the record and drawing all
others from the original conditional distributions. Terminate a path if its prefix
is incompatible with every possible list. This assigns total mass
at most one. Each list for which this record attains
the stated bound receives mass at least $M^{-1+\eta}$,
since forcing an entry removes its factor $\pi_i$. Thus one
record covers at most $M^{1-\eta}$ such lists. There are
$\exp(O(n))$ records, so $M^{\eta}\le\exp(O(n))$. Including
the shapes proves the claim for \eqref{h:block}.

\begin{proof}[Proof of Proposition~\ref{h:projection}]
Fix a reference solution of the same length and write $T$ for its
set of distinct projections. Subtract it from another solution,
combining the terms at each projection into a single low vector.
Every occupied projection at which this difference vanishes lies
in $T$, by the absence of zero subsums. Split the nonzero differences
into minimal vanishing blocks of distinct projections. Each block
meets $T$, since otherwise it would give a zero subsum of the new
solution. Mark a member of $T$ in each block. The marks are distinct,
so their subset of $T$ and the increasing order of the marks suffice
to index the blocks. Divide each block by its mark and apply the
claim proved above. The total number of original terms in the blocks
is at most $2n$, so their sizes and all their sets of projections
cost $O(n)$. The new support is a subset of their union with $T$.
Choosing the subset and its positive multiplicities of sum $n$
also costs $O(n)$.
\end{proof}

\section{Taking differences on the middle primes}\label{h:middle}

By Proposition~\ref{h:projection} we can now fix all $hd$ and their
multiplicities. We seek the multiset of low roots $x$ at each $hd$.
For every middle prime $p$ order its digits by increasing frequency
among the original $n$ terms, breaking ties by digit. Write
$0,\ldots,p-1$ for the row indices in this order. These orders are
fixed for the entire argument.

Process the middle axes in decreasing order of prime. On an axis
of length $p$, take the differences of rows $j$ and $0$ for
$1\le j<p$. This is a coordinate isomorphism on the quotient by
constant lists. It gives a tree of equations, one child for each
$j$, with the corresponding coordinate of the fixed target on the
right. We visit the children in increasing order, completing the
whole subtree of each child before visiting the next.

We distinguish \emph{new} terms, whose lower digits still have to
be found, from \emph{old} terms, whose positions are known but whose
coefficients may still vary. We first describe the operation on the
new terms for a fixed high component $h$. The invariant at a node
is that these terms have no nonempty zero subsum in the tensor
product of the remaining axes. It holds at the root, by restricting
the original list to $h$ and dividing by $h$.

\subsection{Changing the reference row}\label{h:scan}

Let $s$ be the number of new terms at this node for the given $h$.
Write $X_i$ for the list in row $i$ with the current digit removed.
For any such list $V$ let $[V]$ be its sum on the remaining axes,
with the current signs of the coefficients. Begin with reference
list $U=X_0$ of length $m_0$.

At step $j$ choose sublists of $X_j$ and $U$ with equal sums,
maximizing the sum of their lengths. Ties can be resolved in any
fixed way. Denote the unused portions of $X_j$ and $U$ by $A_j$
and $B_j$, respectively. Send $A_j$ together with the negative of
$B_j$ to child $j$ as new terms. They have no nonempty zero subsum.
A subsum on just one side would contradict the invariant, since
each side comes from a single original row at this node. A subsum
using both sides would enlarge both chosen sublists.

Keep the shorter of the two chosen sublists as the next reference
$U$, and set aside the other one in its own row. We call the
terms set aside \emph{retired}. Finally retire the last reference.
Thus the reference always lies in a single row, although the row
can change. Let $m_j$ be its length after step $j$, put
$a_j=|A_j|$, $b_j=|B_j|$, and let $r$ be the total number retired.
We have
\begin{equation}\label{h:scanbounds}
\begin{aligned}
 \sum_j(a_j+b_j)+r&=s,&
 \sum_jm_j&\le r,& b_j&\le m_{j-1}-m_j,\\
 \sum_j j b_j&\le m_0+r,&
 \sum_j b_j&\le m_0 .
\end{aligned}
\end{equation}
Indeed the list retired at step $j$ has length at least $m_j$,
and the last two bounds follow by summing the third one, with
and without the weight $j$. Since the two chosen sums agree, the
new reference has sum $[X_0]-\sum_{i\le j}[B_i]$. Consequently
\begin{equation}\label{h:difference}
       [X_j]-[X_0]=[A_j]-[B_j]-\sum_{i<j}[B_i].
\end{equation}

\subsection{Recovery on returning from a child}\label{h:return}

Child $j$ returns, for each $h$, the multiset of positions of all
its new terms on the remaining axes. For each occurrence record
whether it came from $A_j$ or $B_j$. In the latter case also give
its row of origin $e_j<j$, the row of the reference at the start
of step $j$. This restores its sign and digit. Equal positions can
be numbered in the order in which the records produced them.
Thus the flags apply to distinct occurrences even when their
roots agree. The returning list itself identifies the high components
for which such flags are needed.

The remaining task at this node is to specify the retired terms.
Let $u_i$ be the column for row $i$ on the present axis. Each row
retires once, possibly with an empty list. Its retired sum is the
reference sum at the time it retires. Relative to the final reference
sum, the decrement $[B_j]$ must be added back precisely in rows
which retired before step $j$. These are the rows
$\{0,\ldots,j-1\}\setminus\{e_j\}$. Since $\sum_i u_i=0$, the total
tensor sum of the retired terms equals
\begin{equation}\label{h:retired}
       \sum_{j:b_j>0}
          \left(\sum_{\substack{0\le i<j\\i\ne e_j}}u_i\right)
                   \otimes [B_j].
\end{equation}
The coefficient of $[B_1]$ vanishes. All positions in the other
$B_j$ and their rows of origin are now known. Thus
\eqref{h:retired} lies in a known rational space of dimension at
most $\sum_{j\ge2}b_j\le m_1\le r$, even with all coefficients
undetermined. No nonempty subsum of the retired terms vanishes,
by the invariant at the node. By Theorem~\ref{thm:space}, the
multiset of their positions, including their present digits, costs
at most
\begin{equation}\label{h:retirecost}
                      r\log\rho(Y)+O(r).
\end{equation}
If $b_j=0$ for all $j\ge2$, then \eqref{h:retired} is zero, so
$r=0$. Conversely, a positive $b_j$ for $j\ge2$ implies $m_1>0$
and $r>0$. We can therefore specify $r$ in unary exactly when it
is positive, without any charge for absent rows or components.
Every original term retires at most once.

\subsection{Describing the leaves in advance}\label{h:paths}

The leaf equations will require the number of new terms for each
$h$ before any of the return flags can be read. We show that these
counts and all the return flags together cost $O(n)$.

Give temporary numbers to the $n$ occurrences of the known $hd$.
Give each a path all the way to a leaf. At a digit with row index
$i$ the default child is $i$ for $i>0$ and $1$ for $i=0$. A new
term sent to a different child $j$ necessarily belongs to $B_j$
and has $j>i$. For a term retiring at a node, complete the path
by default steps starting at that node. One bit per occurrence
specifies whether it actually reaches a leaf. The leaf counts for
each $h$ can now be read from the paths.

Assign mass $2^{-i-j-2}$ to each permitted nondefault step and
the remaining mass to the default step. The costs are $O(j)$ and
$O(2^{-i})$, respectively. On this axis let the original frequencies
be $N_0\le\cdots\le N_{p-1}$. The opposite ordering of the weights
and the frequencies gives
\[
          \sum_i N_i2^{-i}\le \frac np\sum_i2^{-i}\le 2n/p .
\]
At this prime the sum of $m_0$ over all nodes and $h$ is at most
$N_0\le n/p$, since each occurrence visits at most one node as a
new term. By \eqref{h:scanbounds}, the cost of all the nondefault
steps is bounded by a constant times
$\sum_{P<p\le Y}n/p+\sum r=O(n)$, using \eqref{h:mertens}.
The same bound holds for default steps, including the completions.

For each occurrence returned from child $j$ give mass $2^{-j}$
to the flag for $B_j$ and the remaining mass to that for $A_j$.
The former costs $O(j)$ even including the choice among $j$ possible
rows of origin. The latter costs $O(2^{-j})$, and on this axis the
total number of $A_j$ occurrences is at most $N_j$. Thus the same
two sums bound all return flags. The temporary numbers used for the
paths only determine the leaf counts. We do not have to match the
low roots found at a leaf to those numbers. The flags on the way
back supply all the original digits.

\subsection{The equation at a leaf}\label{h:leaves}

When child $j$ is entered, all positions and signs in the last
sum of \eqref{h:difference} have been recovered from earlier children.
Include those terms with their indicated signs as old terms.
Any old terms already present at the parent are passed on by the
full difference of rows $j$ and $0$. They take no part in selecting
the two equal sums. This gives at each leaf an equation
\begin{equation}\label{h:leaf}
        D a+\sum_{h\in T}h\otimes v_h=\beta_0,\qquad
        v_h=\sum_{i=1}^{m_h}c_{hi}x_{hi},\qquad
        m=\sum_{h\in T}m_h .
\end{equation}
Here $a$ is the integer coefficient vector of all previously located
terms, $D$ is a known rational linear map and $\beta_0$ is the
corresponding coordinate of the original target. The set $T$ of
high components with new terms and the positive counts $m_h$ are
known from the paths. The $x_{hi}$ are low roots, the $c_{hi}$ are
signed integers with $0<|c_{hi}|\le H$, and no nonempty subsum
within any $v_h$ vanishes.

Introduce an integer variable for each occurrence just once, when
its position is first recovered. For leaf terms use their signs at
that leaf, and use the return flags to adjust later maps. For
retired terms introduce variables upon recovery from
\eqref{h:retired}. This order is valid because the yet unlocated
terms canceled in the earlier equations for the actual witness,
by \eqref{h:difference}. In counting possible future targets we may
discard constraints as long as the actual witness remains feasible.
In particular we need not enforce the equalities that led to a
choice of reference. By \eqref{h:scanbounds},
\begin{equation}\label{h:once}
          \sum_{\rm leaves}m+\sum_{\rm scans}r=n,
\end{equation}
where a scan means the operation at one node for one $h$.

\section{Keeping the coefficients in an affine lattice}\label{h:coefficients}

We now show that the total cost of locating the new terms in
\eqref{h:leaf}, over all leaves, is at most
\[
                  \sum_{\rm leaves}m\log\rho(P)+O(n).
\]
Only the positions are required. Our records will determine some
linear combinations of the coefficients, leaving the other
coefficients free in an affine lattice.

\subsection{The possible old contributions}

Set $R=Y^{10}$. When $t$ positions have been recovered, keep a
known affine lattice $a_0+L$ containing the actual coefficient
vector $a$, with $L\subseteq\Z^t$ and $L=L[R]$ in the notation
of \eqref{h:potential}. Initially $t=0$. On recovering $r$ retired
positions adjoin $\Z^r$ as a new orthogonal summand. This increases
$F_R$ by exactly $r\log R$ and the full lattice is still the
maximizer. Indeed, apply \eqref{h:projectdet} to the projection
of any sublattice onto the new coordinates, whose image has
covolume at least one. Equality in the resulting upper bound for
$F_R$ holds for the full direct sum.

We may skip a leaf with $m=0$. At each other leaf put
\[
 K_0=L\cap\ker D,\qquad K_*=K_0[R],\qquad
                 \Delta=F_R(L)-F_R(K_0)\ge0 .
\]
These depend only on the data so far. Write $u$ for the orthogonal
projection of $a$ to $\Span_{\R}L\ominus\Span_{\R}K_*$ and
$E=\|u\|^2$. The component $a_\perp$ of $a$ perpendicular to
$\Span_{\R}L$ is fixed by the known translate. Since $D$ vanishes
on $\Span_{\R}K_*$, we have $Da=Da_\perp+Du$.

The lattice $K_*$ is saturated in $L$, since $K_0$ is saturated
in $L$ and $K_*$ is saturated in $K_0$. Thus $u$ lies in a known
translate of $L/K_*$. Every sublattice $U$ of this quotient satisfies
\begin{equation}\label{h:deficit}
                       \det U\ge R^{\rk U} e^{-\Delta}.
\end{equation}
In fact the objective in \eqref{h:potential} for its full inverse
image in $L$ is $F_R(K_0)+\rk(U)\log R-\log\det U$.

\subsection{Large multiplicities}

For each $h$ record first all the distinct low roots occurring
with multiplicity $\nu>Y^{1/10}$ in its new row. For each give
the root, the multiplicity and the sum of the corresponding $\nu$
signed coefficients. Since $\log m_{\mathcal L}\ll P$ and
$Y^{1/10}=P^2$, this costs
\[
              O\big(P+\log(2H\nu)+\log(2\nu)\big)=O(\nu)
\]
per such root. The list lengths and separators cost $O(m)$ as
$|T|\le m$. Subtract these known contributions from the target.
Continue to write $v=(v_h)_{h\in T}$ for the remaining row sums,
using zero for an empty row. Each nonempty row retains the subsum
condition. In the column model for $\Lambda$, orthogonal projection
is a contraction. If $\nu_{hx}$ are the remaining multiplicities,
\begin{equation}\label{h:energy}
        \|v\|^2=\sum_h\|v_h\|^2
            \le H^2\sum_{h,x}\nu_{hx}^2
            \le H^2Y^{1/10}m .
\end{equation}
The recorded sums are auxiliary. When updating the affine lattice
we will use the original equation with all $m$ new terms.

\subsection{A joint lattice for the two contributions}

The value of $Du+Bv$ is now known, with $B$ as in
Lemma~\ref{h:tensor-lattice}. Under the scaling
\[
            \sigma(w,z)=(w/Y^3,z/Y^{1/5}),
\]
the point $\sigma(u,v)$ belongs to a known translate of
\[
 J=\sigma\big(\{(w,z)\in(L/K_*)\oplus\Lambda^T:
                                    Dw+Bz=0\}\big).
\]
Indeed, take any solution in the specified affine lattice and
subtract it from the remaining solutions. All the maps in these
equations are rational in the column model, and these choices of
representatives require no additional information.

For any sublattice of $J$ let $a'$ be the rank of its projection
onto the first factor and $b'$ the rank of the kernel of that
projection. The projected lattice is discrete, being contained
in the scaled quotient. By \eqref{h:projectdet}, \eqref{h:deficit}
and \eqref{h:tensor}, its two factors give a lower bound for the
covolume of the sublattice of
\begin{equation}\label{h:joint}
 e^{-\Delta}Y^{7a'}\big(c\sqrt{Y/P}/Y^{1/5}\big)^{b'}
                 \ge e^{-\Delta}Y^{7a'+b'/4}.
\end{equation}
Here $P=Y^{1/20}$ and $Y$ is sufficiently large.

Take $J_1=J[Y^{1/10}]$ and $J_2=J[Y]$, so that $J_1\subseteq J_2$.
Write $d_i=\rk J_i$. Since both maxima are nonnegative,
\eqref{h:joint} implies
\begin{equation}\label{h:ranks}
       d_1\le 10\Delta/\log Y,\qquad
       d_2\le 2|T|d+\Delta/\log Y .
\end{equation}
For the first inequality the excess over $(a'+b')/10$ in the
exponent is at least $3(a'+b')/20$. For the second we have
$6a'\le 3b'/4+\Delta/\log Y$ and $b'\le |T|d$.

Record the projection of $\sigma(u,v)$ off $\Span_{\R}J_1$,
which lies in a translate of $J/J_1$. The sublattice $J_2/J_1$
of this quotient satisfies \eqref{h:quotient} with lower scale
$Y^{1/10}$, and the remaining quotient $J/J_2$ satisfies it with
scale $Y$. Use \eqref{h:gaussian} at $t=1$, first in the fibres
and then in the quotient. The logarithm of the Gaussian sum is at most
\begin{align*}
 C d_2 e^{-cY^{1/5}}+C(n+|T|d)e^{-cY^2}
       &\le C\big(m+\Delta/\log Y+n e^{-cY^2}\big).
\end{align*}
In this step $|T|\le m$ and $d\le e^{CP}$ with $P=Y^{1/20}$.
Using the two quotients ensures that the factor $n$ from the old
variables is multiplied by $e^{-cY^2}$.

Give each projected point mass proportional to its Gaussian weight.
By \eqref{h:energy} the squared norm of the recorded point is at most
\[
       E/Y^6+H^2Y^{-3/10}m\le E/Y^6+m.
\]
The cost of the record is therefore at most
\begin{equation}\label{h:record}
          C\big(m+\Delta/\log Y+n e^{-cY^2}+ E/Y^6\big).
\end{equation}
This record confines $v$ to a known rational affine space of dimension
at most $d_1$. In fact, fix a representative of the recorded
projection in the given translate. All differences of representatives
are in $J_1$ by saturation. Undo the scaling and take the rational
span of their second components, which belong to $\Lambda^T$.
Applying \eqref{h:rows} to the nonempty remaining rows and using
\eqref{h:ranks} gives all the low root multisets at further cost
\begin{equation}\label{h:rowcost}
                 m\log\rho(P)+O(m+\Delta/\log Y).
\end{equation}

\subsection{Updating the allowed coefficients}

All positions of the new terms at this leaf are known. Write the
full equation \eqref{h:leaf} as $Da+Qc=\beta_0$, where
$c\in\Z^m$ consists of the new signed coefficients and $Q$ is known.
The actual pair $(a,c)$ lies in a known translate of
\[
            A=\{(w,z)\in L\oplus\Z^m:Dw+Qz=0\}.
\]
For any sublattice of $A$ its projection to the $z$ coordinates
has covolume at least one and the kernel lies in $K_0\times\{0\}$.
Thus \eqref{h:projectdet} gives
\begin{equation}\label{h:added}
                      F_R(A)\le F_R(K_0)+m\log R.
\end{equation}
One bit specifies which of the two following updates we use.

\paragraph{If $E\le mY^3$.}
Set $L'=A[R]$. Record the projection of $(a,c)$ onto
$\Span_{\R} A\ominus\Span_{\R}L'$, and let $E'$ be its squared
norm. This fixes the next affine lattice, since the component off
$\Span_{\R} A$ is known and $L'$ is saturated in $A$. The projection
belongs to a translate of $A/L'$. By \eqref{h:quotient} and
\eqref{h:gaussian}, with $a$ in the latter estimate equal to
$R=Y^{10}$ and with $t=Y^3$, its cost is at most
\begin{equation}\label{h:iterationcost}
                    \pi E'/Y^6+C n e^{-cY^{14}} .
\end{equation}

\paragraph{If $E>mY^3$.}
Give the entire vector $c$ at cost $O(m\log(2H))$. Now $Da$ is
fixed, so the remaining old vectors form a translate of $K_0$.
Their projections $u$ lie in a translate of $K_0/K_*$. Record $u$
in full and set $L'=K_*\times\{0\}$. Together with $c$ this fixes
the next translate. By \eqref{h:quotient} and \eqref{h:gaussian}
the cost of $u$ again satisfies \eqref{h:iterationcost}, now with
$E'=E$. A fixed component of the translate perpendicular to the
quotient span is allowed in \eqref{h:gaussian}.

\subsection{Summing over the tree}

In either case $L'=L'[R]$ and
\[
 F_R(L')\le F_R(K_0)+m\log R
          =F_R(L)-\Delta+m\log R
\]
by \eqref{h:added} or the definition of $K_*$. The initial value of
$F_R$ is zero, its final value is nonnegative, and each new coordinate
adds at most $\log R$, including the retired terms. Summing along
the actual order of recovery gives
\begin{equation}\label{h:sumdeficit}
                       \sum_{\rm leaves}\Delta\le n\log R.
\end{equation}

To sum the squared norms $E'$, place all variables in a final
$\R^n$ using the signs at their first appearance. The changes of
order and sign when returning up the tree are orthogonal signed
permutations. At each update the subspace used for $E'$ lies in
the sum of the previous allowed direction space $\Span_{\R}L$
and the newly added coordinate space. In both cases it is orthogonal
to $\Span_{\R}L'$. All future directions lie in the latter space
plus coordinates added later, which are also orthogonal to the
subspace just used. The projections defining $E'$ are therefore
onto mutually orthogonal subspaces and come from a single actual
coefficient vector of squared norm at most $nH^2$. In particular
\begin{equation}\label{h:orthogonal}
  \sum E'\le nH^2,\qquad
  \sum_{E>mY^3}m\le nH^2/Y^3,\qquad
  \sum E/Y^6\le n/Y^3+nH^2/Y^6 .
\end{equation}
For the last bound use $E\le mY^3$ in the first case and $E=E'$
in the second. The cost of giving the integer vectors in the second
case is $O(n)$ by the middle bound.

The number of leaves is at most
$\prod_{P<p\le Y}(p-1)\le e^{CY}$. Thus the terms with a factor $n$
and exponential decay in \eqref{h:record} and
\eqref{h:iterationcost} sum to $O(n)$. By
\eqref{h:sumdeficit}, \eqref{h:orthogonal} and $\log R=10\log Y$,
the total cost at the leaves is bounded by
$\sum m\log\rho(P)+O(n)$, as asserted. Combining this estimate
with \eqref{h:retirecost}, the paths and flags, and
Proposition~\ref{h:projection}, we obtain by \eqref{h:once}
and \eqref{h:mertens} a total cost of at most
\[
     \sum_{\rm leaves}m\log\rho(P)
       +\sum_{\rm scans}r\log\rho(Y)+O(n)
               \le n\log\rho(H)+O(n).
\]
This bounds the number of multisets in a single finite problem by
$[C\rho(H)]^n$. The coset reduction gives the first inequality of
\eqref{h:bounds} with cutoff $H$.

For the homogeneous count, if $k\le Y$ then a normalized minimal
relation uses only primes at most $k$ and has squarefree common
order, by the same prime axis argument. Remove its last term.
The remaining sum belongs to the rational line, so
Theorem~\ref{thm:space} bounds the unordered choices by
$C^k\rho(Y)^{k-1}$. If $k>Y$, specify the last coefficient in at
most $2H$ ways and apply the affine bound to the other $k-1$ terms.
The factor $2H$ is then absorbed by $C^{k-1}$. This proves the
second height bound after allowing for orderings.

\section{The cutoff in terms of the length}\label{h:length}

We return to the original $n$, allow arbitrary nonzero rational
coefficients in \eqref{h:affine}, and consider a finite problem
of length $s\le n$ in $\mu_{D_n}$. We may assume $n$ sufficiently
large, since bounded $n$ gives bounded $D_n$. The main point is
that on primes larger than a fixed power of $\log(2n)$, a small
set of distinct roots is nearly independent over $\Q$.

\subsection{Large prime projections and rank}

Write $r(S)=\dim_\Q\Span_\Q S$. If the order primes of a set $S$
all exceed $y>2$ and $|S|\le2n$, then for every $S'\subseteq S$
we have
\begin{equation}\label{h:thin}
 r(S')\ge (1-\delta_y)|S'|,\qquad
                \delta_y=\frac{\log(4n)}{(y-1)\log(y-1)} .
\end{equation}
Indeed, apply \eqref{eq:density} with $u=1+1/((y-1)\log(y-1))$.
For every $p>y$ we have $p/(p-1)^u\le1$, by
$\log(1+1/(p-1))\le1/(p-1)$. Thus $|S'|\le r(S')^u$ and
\eqref{h:thin} follows from $e^{-t}\ge1-t$.
Give the elements of $S$ nonnegative integer weights and choose
a basis greedily in decreasing order of weight, with fixed tie
breaking. Above each positive integer threshold the chosen elements
of at least that weight form a basis for the corresponding subset.
Summing \eqref{h:thin} over thresholds, the total weight outside
the basis is at most $\delta_y$ times the total weight.

Call a finite set of roots connected if it admits no partition into
two nonempty parts with rational spans in direct sum. Every set
splits into connected pieces whose spans are mutually independent.
If a connected set has at least two elements, it admits a rational
relation with no vanishing proper nonempty subsum. In fact, for
each proper nonempty subset the two spans across that cut meet
nontrivially. A nonzero vector in the intersection gives a relation
whose partial sum on that subset is nonzero. Avoiding the finitely
many corresponding proper subspaces of the relation space gives the
required relation, with all coefficients nonzero.

Split the order primes into two groups and let $X,Z$ be the two
projections of a connected set of size $l\ge2$. Both are connected,
since a direct sum decomposition of a projection would persist
after tensoring with the other field. Also
\begin{equation}\label{h:rankbudget}
                          r(X)+r(Z)\le l .
\end{equation}
Indeed, view the set as $l$ edges of $X\times Z$ and form matrices
with $l$ columns consisting of the coordinates of the respective
endpoints in rational bases. If these matrices are $U,V$, the
relation gives $U\diag(c_e)V^{\mathsf T}=0$ with all $c_e\ne0$.
The two matrices have ranks $r(X),r(Z)$, proving the inequality.

\subsection{Counting connected sets}\label{h:connected}

Take $y=(\log(4n))^4$. We claim that for $l\le2n$ the number of
connected $l$ element sets containing $1$ on primes $p\mid D_n$
with $p>y$ is at most $C^l$. The singleton case is immediate.
For every other set, sort the primes actually used and recursively
split the list into two nearly equal halves. At each node use the
projection onto its primes. Each such projection contains $1$, has
at least two elements and is connected. At a single prime $p$ it
must be the whole $\mu_p$, since any proper subset is independent.

By \eqref{h:thin} and \eqref{h:rankbudget} the sum of the two
child sizes at any split is at most the parent size divided by
$1-\delta_y$. The depth is $O(\log(4n))$ and
$\delta_y\log(4n)=o(1)$. Thus the total size on each level is
$O(l)$, retaining any earlier leaves unchanged. The last level
shows that there are $O(l/y)$ primes to record. Since each is at
most $2n$, the entire prime list costs $O(l\log(4n)/y)$, including
its length.

Reconstruct the sets from the leaves upwards. At a split with $t$
parent edges give the vertices in each of the two child sets their
degrees as weights. Choose the preceding greedy bases separately.
At most $2\delta_y t$ edges touch a vertex outside these bases.
Record those edges, flagging their endpoints that lie outside the
bases. This identifies both bases since every vertex occurs.
There is at least one recorded edge, because the tensors in the
product of two bases are independent. Thus the number of recorded
edges and the records themselves cost $O(\delta_y t\log(4n))$.

Expand the relation in the product basis. The coefficient at each
position of the basis rectangle, interpreted as zero for an absent
edge, is now a fixed linear form in the recorded edge coefficients.
For $N$ linear forms in $q$ variables there are at most $(N+1)^q$
possible sets of forms vanishing at a point. Choose a basis from
the vanishing forms and record its indices padded to length $q$.
Precisely those forms in the span of the chosen ones vanish.
Here $N\le(2n)^2$ and $q\le2\delta_y t$, so the support on the
rectangle costs another $O(\delta_y t\log(4n))$. The costs at a
node can be read without knowing its size in advance by first
giving $q$ in unary and then using the known child sets. Summing
over the tree gives cost
\[
        O\big(l\log(4n)/y+\delta_y l\log^2(4n)\big)=O(l),
\]
proving the claim.

\subsection{Finishing the count}

Let $T_0$ be the set of distinct projections above $y$ of one
reference solution in the finite problem of length $s$. Let $S_0$
be that of another solution. Split $T_0\cup S_0$ into connected
pieces with independent rational spans. These spans remain
independent over the field of the primes at most $y$, by the tensor
product identification. Every piece meets $T_0$, since otherwise
projecting the difference of the two solutions onto the piece
would give a nonempty zero subsum of the new solution. Mark one
member of $T_0$ in each piece and divide the piece by that mark.
The normalized piece still uses only the allowed primes above $y$,
and contains $1$. The claim just proved applies to each piece,
since their total size is at most $2s\le2n$. Recording the subset
of marks, the sizes in the order of the marks, the normalized
pieces and finally the subset $S_0$ of their recovered union
therefore costs $O(s)$.

Put $Y_0=(\log(4n))^8$. The set of projections above $Y_0$ is
already determined by $S_0$. Give their positive multiplicities
at cost $O(s)$ and choose a basis with these weights.
At most $h\le s\delta_{Y_0}$ occurrences have projections outside
the basis. Specify their complete roots. Each has at most $s$
choices above $y$ from $S_0$, and the remaining digits cost $O(y)$
by Chebyshev's estimate. The total cost is
$O(h(\log(4n)+y))=O(s)$.

Expand the full equation in the chosen basis over the field of the
primes at most $Y_0$. This is possible whenever the data are feasible,
and independence persists over that field. Each basis element gives
one row of roots with order primes at most $Y_0$. The vector of
row sums is the coordinate vector of the given target minus the
contributions of the $h$ specified occurrences. It therefore lies
in a known rational affine space of dimension at most $h$, as only
their rational coefficients remain free. No nonempty subsum in a row
vanishes, since multiplication by the basis element would produce
one in the original list. By \eqref{h:rows} the remaining cost is
at most
\[
        s\log\rho(Y_0)+O(s)
               \le s\log\rho(\log(2n))+O(s),
\]
the last step following from Mertens' estimate.

The finite reduction and the ordering of the roots give the first
bound of \eqref{h:bounds} at the cutoff $\log(2n)$. In a normalized
homogeneous relation move the last term to the right and divide
all the other coefficients by this nonzero rational target.
This gives the affine problem of length $k-1$ and target $1$.
The second length bound follows. Combining the two cutoffs proves
Theorem~\ref{h:general}. For all primes, Mertens' estimate now
gives the upper bound in Theorem~\ref{thm:height}.

\section{A matching lower bound with restricted primes}\label{lb:height}

We turn a lower bound for a chromatic number into many representations
of the same length and the same target. Successive expansions at
unused primes supply the independent directions. Two relations of
height one give coprime increments of the length, even when the
small primes are missing.

\begin{theorem}\label{lb:restricted}
For a set of primes $\calP$ put
\[
 \Theta_{\calP}(x)=\sum_{\substack{p\in\calP\\p\le x}}\log p,
 \qquad
 \rho_{\calP}(x)=\prod_{\substack{p\in\calP\\p\le x}}(1-1/p)^{-1}.
\]
Suppose that
\begin{equation}\label{lb:growth}
               \liminf_{x\to\infty}\frac{\Theta_{\calP}(x)}{\log x}>1 .
\end{equation}
There is an absolute constant $c>0$ such that, for $k\ge k_0(\calP)$
and all positive integers $H$,
\begin{equation}\label{lb:bound}
 R_{H,\calP}(k)\ge (k-1)!
      \big[c\,\rho_{\calP}(\min\{H,\log(2k)\})\big]^{k-1}.
\end{equation}
The same lower bound holds for $A_{H,\calP}(k-1;1)$. In the
homogeneous count we may require all $k$ roots to be distinct and
the coefficient of the last root $1$ to be $-1$.
\end{theorem}

\begin{proof}
Choose $0<\eps\le 1/20$ so that
$\Theta_{\calP}(x)\ge(1+6\eps)\log x$ for all sufficiently large $x$.
We may increase $k_0(\calP)$ throughout the proof. All implied constants
are absolute and independent of $\eps$.

Let $p<q$ be the first two odd primes of $\calP$, and let $\omega$ be
a primitive $p$th root. All signs in the construction belong to the
coefficients. Write $N=k-1$, $U=\min\{H,\log(2k)\}$ and put
\[
 y=\min\{\floor{H/2},\floor{\eps(\log k)/2}\},\qquad
 \mathcal S=\{s\in\calP:q<s\le y\},\qquad
 m=\prod_{s\in\mathcal S}s .
\]
Set $E=\K{pqm}$ and $Y=\max\{q,y\}$. For all sufficiently large $k$,
$Y\le\eps(\log k)/2$, so $\sum_{s\le Y,\ s\ {\rm prime}}\log s$ is bounded by the
corresponding sum up to $\eps(\log k)/2$, which is at most
$\eps\log k$ for large $k$ by the prime number theorem. In particular
\begin{equation}\label{lb:small}
               m\le\prod_{s\le Y,\ s\ {\rm prime}}s\le k^\eps .
\end{equation}
We also have
\begin{equation}\label{lb:product}
                   \rho_{\calP}(U)\ll m/\varphi(m).
\end{equation}
To see the uniformity, omit the factors for $2,p,q$ at bounded cost.
If $y=\floor{H/2}$, the product over the remaining omitted primes
is at most the product over all primes in $(\floor{H/2},H]$, bounded
by Mertens' estimate \cite{MV}. In the other case it is at most the
product over all primes in $(\floor{\eps(\log k)/2},\log(2k)]$.
This tends to one for each fixed $\eps>0$ and so is at most two
after increasing $k_0(\calP)$.

\paragraph{Finding many supports of one size.}
First suppose $m>1$. On $\mu_m$ use as edges the sets admitting
a relation with nonzero integer coefficients of absolute value at
most $y$ and no nonempty proper vanishing subsum. Every relation
of height at most $y$ on distinct roots contains such a subrelation,
so the hypergraph has chromatic number $\chi_y(\mu_m)$.
Let $D_j$ count the edges of size $j$ through $1$. By rotation
the number is the same at every vertex. Put
\[
              T=\max_{2\le j\le m}D_j^{1/(j-1)} .
\]
A prime cycle in $\mu_m$ gives $T\ge1$. Lemma~\ref{lem:hypercolour}
with $A=\ceil{T}$, Theorem~\ref{thm:finitechi} and
\eqref{lb:product} give
\begin{equation}\label{lb:many}
             8T\ge\chi_y(\mu_m)\gg m/\varphi(m)
                                      \gg\rho_{\calP}(U).
\end{equation}

Fix a maximizing $j$. We have $j>p$, since otherwise every prime
axis of $\mu_m$ would have a missing digit, making the used tensor
columns independent. Ordering the other $j-1$ roots of each edge
gives $(j-1)!D_j\le R_{y,\mathcal S}(j)$. Thus
Theorem~\ref{h:general} gives the uniform estimate
\begin{equation}\label{lb:loss}
 \log T\le\log C+\log\rho_{\mathcal S}(\log(2j))
   \le \log C+\frac{\log(2j)}p\ll\frac jp ,
\end{equation}
since each prime $s\in\mathcal S$ contributes at most $1/(s-1)$
to the logarithm. This keeps the constant independent of $p$.

\paragraph{A common target.}
For each of the $D_j$ edges fix a witness, delete $1$ and choose
the overall sign so that the remaining weighted terms
$u_1,\ldots,u_{j-1}$ sum to an integer $a$ with $1\le a\le y$.
Then
\begin{equation}\label{lb:block}
       \sum_{i=1}^{j-1}\omega u_i+
                 a\sum_{i=2}^{p-1}\omega^i+(a+1)\cdot1=1 .
\end{equation}
All coefficients are within the height bound since $y+1\le H$.
In a vanishing subsum the sums in the $p$ directions must agree
over $\K{m}$. In directions $1$ and $\omega^2$ the respective
possibilities are $0,a+1$ and $0,a$, forcing the common value
to be zero. In the $\omega$ direction the original subsum condition
then forces the empty choice. The roots in \eqref{lb:block} are
distinct, and their set recovers the original edge by selecting
the members of $\omega\mu_m$, dividing by $\omega$ and adjoining $1$.

Thus for $d=j+p-2$ we have $T^{d-p+1}$ distinct sets of $d$ roots
in $E$ representing $1$ with no nonempty vanishing subsum.
If $m=1$, take $d=p-1$, $T=1$ and the single representation
$-\sum_{i=1}^{p-1}\omega^i=1$. Its roots are independent over $\Q$.
By \eqref{lb:product}, \eqref{lb:many} and \eqref{lb:loss}, both
cases satisfy
\begin{equation}\label{lb:parameters}
 2\le d\le k^\eps+p,\qquad T\gg\rho_{\calP}(U),\qquad
                             p\log T\ll d .
\end{equation}

\paragraph{Two increments of the length.}
Replacing a single term by the representation from the $p$th roots
increases the length by $A=p-2$. For a second increment choose
sets $X\subset\mu_p$ and $Z\subset\mu_q$, each of size two and
containing $1$. With complements in the respective groups,
\[
          \left(\sum_{x\in X}x\right)\left(\sum_{z\in Z}z\right)
       =  \left(\sum_{x\in X^c}x\right)\left(\sum_{z\in Z^c}z\right).
\]
The relation on the two rectangles is nondegenerate. Indeed, in
each factor the spans of the two complementary sets meet in exactly
the line of the displayed sum, since the full cycle has only one
relation and both subsets are independent. The two tensor product
spans therefore meet in a line, as is seen by extending a basis of
the intersection in each factor to bases of the two spans and then
of their sum. Each rectangle is independent. Thus the displayed
relation spans the whole relation space and has no zero coefficient.
Isolating $1$ gives a representation of $1$ by distinct roots in
$E$, with coefficients $\pm1$ and no nonempty zero subsum. Its
length exceeds one by
\[
              B=2+(p-2)(q-2).
\]
Since $A$ is odd and $B\equiv2\pmod A$, the increments are coprime.
Put $F=AB$. For every $r\ge F$ choose $0\le v<A$ with
$vB\equiv r\pmod A$. Then $vB<F$ and $r=uA+vB$ with $u,v$
nonnegative integers.

\paragraph{Independent directions.}
Increase $k_0(\calP)$ so that $p+F\le k^\eps$. Put
\[
 b_0=\ceil{N/d}+d+F,\qquad X_0=k^{1-2\eps},\qquad
 \mathcal V=\{s\in\calP:Y<s\le X_0\}.
\]
Then $d\le2k^\eps$, so $X_0<b_0\le k$ for large $k$.
There are enough unused primes to give at least $b_0$ independent
directions. Indeed $(1+6\eps)(1-2\eps)\ge1+3\eps$, and hence
\[
 \Theta_{\calP}(X_0)-\Theta_{\calP}(Y)
      \ge (1+3\eps)\log k-\eps\log k
      =(1+2\eps)\log k
\]
by \eqref{lb:small}. This has removed all primes up to $Y$, including
those in $m$. By Mertens' estimate,
\begin{equation}\label{lb:capacity}
 \prod_{s\in\mathcal V}(s-1)
   \ge k^{1+2\eps}\prod_{\substack{s\le X_0\\s\ {\rm prime}}}(1-1/s)
   \ge \frac{c_1 k^{1+2\eps}}{\log k}\ge k^{1+\eps}
\end{equation}
for an absolute $c_1>0$ and all sufficiently large $k$.

Start with the term $1$ and process the primes of $\mathcal V$
in order. At prime $s$ replace each current signed term $z$ by
the $s-1$ terms $-z\zeta_s^i$, $1\le i<s$. Each replacement
preserves the sum and adds $s-2$ terms. Stop as soon as the number
$b$ of terms reaches $b_0$, making only the necessary replacements
in the final round. By \eqref{lb:capacity} we reach
\[
                             b_0\le b\le b_0+X_0.
\]
Since $X_0<b_0$, the first round is complete.

The resulting signed terms $v_1,\ldots,v_b$ are independent over
$E$. Indeed the old terms belong to the field obtained from $E$
by the earlier primes. Independence over $E$ persists over
$E(\mu_s)$ by linear disjointness, since $s$ divides none of the
previous orders or $pqm$. In a relation among the new terms, group
them by their old term. Each group must separately vanish, and
within each replaced group the nontrivial $s$th roots are independent
over $E$. This proves independence by induction, including the partial
last round. Every underlying root retains a nontrivial component
at the first prime used.

\paragraph{Prescribing the length.}
For sufficiently large $k$ we have $b+F\le N$ by
\eqref{lb:parameters} since $d+F=O(k^\eps)$ and $X_0=o(k)$. Write
\[
             N-b=(d-1)l+r,\qquad F\le r<F+d-1 ,
\]
so $l\ge0$. Then $b-l=(db-N+r)/(d-1)\ge F+d$ by the choice
of $b_0$. Express $r=uA+vB$ as above. In each of the first $l$
directions multiply an independently chosen representation of length
$d$ by $v_i$. Use the representations with increments $A$ and $B$
in another $u$ and $v$ directions, respectively, and keep the rest
as single terms. There are enough directions since $u+v\le r$.

The resulting $N$ terms sum to $1$. A vanishing subsum would have
to vanish separately in each direction by independence over $E$,
forcing the empty choice. The
lines $Ev_i$ recover the separate choices from the root set.
The roots are distinct and none equals $1$, since they retain
their nontrivial components at the first expansion prime. All order
primes belong to $\calP$.

Ordering these $N$ roots and appending $1$ with coefficient $-1$
gives a nondegenerate relation, since a proper vanishing subsum
containing the last term would have a nonempty vanishing complement.
For both counts this gives at least $N!\,T^{(d-p+1)l}$ tuples.
Finally
\[
 N-(d-p+1)l=b+(p-2)l+r=O(pN/d+d+F+X_0).
\]
Multiplication by $\log T\ll d/p$ gives $O(N)$, since
$d+F\le 3k^\eps$ and $X_0d\le2k^{1-\eps}$. Hence
$T^{(d-p+1)l}\ge e^{-CN}T^N$, proving \eqref{lb:bound}.
\end{proof}

The hypothesis \eqref{lb:growth} holds in particular if each
$(2^a,2^{a+1})$ for sufficiently large $a$ contains a prime of
$\calP$. One such prime per interval already gives
$\Theta_{\calP}(x)\gg(\log x)^2$ for large $x$. For all primes
Mertens' estimate and Theorem~\ref{h:general} now give both bounds
in Theorem~\ref{thm:height}.

Conversely, the existence of even one normalized nondegenerate
rational relation on $k$ distinct roots in $\mu(\calP)$ requires
$\Theta_{\calP}(k)\ge\log k$. Indeed the prime axis reduction of
Section~\ref{h:setup} puts all its roots in the group of order
$\prod_{s\in\calP,\,s\le k}s$, which must have at least $k$ elements.

\begin{remark}\label{lb:critical}
The strict inequality in \eqref{lb:growth} cannot be relaxed to a
weak one in a statement for every $\calP$, even with repetitions
allowed. Start with an odd prime $p_1$, set $M_i=\prod_{a\le i}p_a$,
$k_i=\ceil{M_i\log M_i}$ and take a prime
$2k_i<p_{i+1}<4k_i$ by Bertrand's postulate.
For $\calP=\{p_i:i\ge1\}$ the lower limit is one, since
$\Theta_{\calP}(x)=\log M_i$ on $[p_i,p_{i+1})$ and
$\log p_{i+1}=\log M_i+\log\log M_i+O(1)$.
Every normalized rational relation counted at length $k_i$
uses only $\mu_{M_i}$, by the same order restriction. Hence
\[
 \left(\frac{R_{1,\calP}(k_i)}{(k_i-1)!}\right)^{1/(k_i-1)}
                \le \frac{eM_i}{k_i-1}\longrightarrow0,
\]
whereas the product on the right of \eqref{lb:bound} for $H=1$
equals one.
\end{remark}

\section{Fixed factors and variable rational multipliers}\label{sec:fieldcount}

There is an intermediate problem between fixed complex coefficients
and freely chosen rational coefficients. Start with a vector over a
field $E$ and multiply each coordinate by a rational number that can
vary with the tuple. Only the primes needed to describe the abelian
part of $E$ require an extra factor.

\begin{theorem}\label{thm:fieldcount}
Let $E\subseteq\C$ be a field with
$E\cap\Q^{\rm ab}\subseteq\Q(\mu(\mathcal R))$, for a set of primes
$\mathcal R$. Fix $a_1,\ldots,a_n\in E^\times$ and $\beta\in\C^\times$.
The number of $(z_i)\in\mu(\calP)^n$ admitting $b_i\in\Q^\times$
with $\sum_i a_i b_i z_i=\beta$ and no nonempty zero subsum on the left
is at most
\begin{equation}\label{eq:fieldeffective}
        n!(C L_*)^n,\qquad
 L_*=\prod_{\substack{p\in\calP,\ p\le n+1\\
                p\le\log(2n)\ \mathrm{or}\ p\in\mathcal R}}
                       (1-1/p)^{-1} .
\end{equation}
\end{theorem}

Thus if $E\cap\Q^{\rm ab}$ is contained in a cyclotomic field
supported on primes at most $(\log(2n))^A$, the bound for all roots
is $n!(C_A\log\log(3n))^n$. This applies in particular to every
fixed number field, with a constant depending on the field. When the
intersection is $\Q$ the constant is absolute. One may multiply each
$a_i$ separately by any member of $\mu(\calP)$ by changing the
corresponding variable.

\begin{proof}
Here we give a second way of handling the anchor positions. We
use the projective argument of Section~\ref{sec:projective} after
a change of variables whose degrees depend on the row sizes.

Take a nonempty finite sample and one coefficient vector $b$ per
sample point. Assume $n$ large, since bounded $n$ follows directly
from Theorem~\ref{thm:general} with an extra term $-\beta$.
Let $\mathcal H=\{p\in\calP:p>(\log(4n))^4,\ p\notin\mathcal R\}$,
write $\mathcal D=\calP\setminus\mathcal H$ and write
$z_i=x_i y_i$ with $x_i\in\mu(\mathcal H)$, $y_i\in\mu(\mathcal D)$.
The rational spans of roots from $\mu(\mathcal H)$ preserve their
ranks over $F=E(\mu(\mathcal D))$. Indeed, on any finite group of
these roots an arbitrary cyclotomic automorphism can be combined with
the identity on all primes of $\mathcal D\cup\mathcal R$. It extends
over $E$ because it fixes $E\cap\Q^{\rm ab}$. This follows by the
same restriction argument as in Section~\ref{sec:projective}, or
by applying it to each finite compositum. Thus the cyclotomic
degree at the primes of $\mathcal H$ does not drop over $F$.

Compare the projection set of a tuple with that of a fixed reference
tuple. Split their union into connected pieces as in
Section~\ref{h:connected}. Independence over $F$ and nondegeneracy
imply that each piece meets the reference set. A piece of size
at least two has a nondegenerate rational relation with all
coefficients nonzero, as shown before \eqref{h:rankbudget}.
After division by a marked reference element, its common order
therefore divides the product of the primes in $\mathcal H$ up to
$2n$. For a singleton the normalized set is $\{1\}$. The connected
set estimate of Section~\ref{h:connected} now gives at most $C^n$
possibilities for the set of distinct $x_i$, by the same choice of
marks and sizes as there.
For fixed multiplicities $q_j$ of these distinct roots, the position
cost is $n!/\prod_j q_j!$. There are at most $2^n$ multiplicity lists.
By the greedy basis estimate following \eqref{h:thin}, choose a
basis of the projections with
$h=O(n/(\log(2n))^2)$ positions outside it. Call their index set $I$.
Let $I_j$ be the $q_j$ positions in a basis row.

Fix an ordered list of projections $(x_i)$ that occurs in the
sample. Any one witness shows that $\beta\in\Span_F\{x_i\}$,
so its basis coordinates $\beta_j$ are fixed and unique.
Expand the equation over $F$. For each basis row this gives
\begin{equation}\label{eq:fieldrow}
   \sum_{i\in I_j}a_i b_i y_i
           =\beta_j+\sum_{i\in I} e_{ji} a_i b_i y_i ,
       \qquad e_{ji}\in\Q,\quad \beta_j\in F ,
\end{equation}
with $e_{ji},\beta_j$ fixed. The right side is nonzero at every
sample point, and the left side has no nonempty zero subsum.

Set $D_i=\ceil{n/q_j}$ on $I_j$ and $D_i=1$ on $I$. Write $M$
for the common order of the $y_i$ across this class and take the
product $\rho$ of Corollary~\ref{cor:cut} with $k=n+1$, $c=1$
and allowed primes $\mathcal D$. By Mertens' theorem $\rho\ll L_*$.
Apply Lemma~\ref{lem:shift} once with $T=\ceil{C_0(n+1)^2\rho}$.
As in the proof of Corollary~\ref{cor:cut} we choose $C_0$ so that
$q_T\gg1/\rho$ and $Tq_T>16(n+1)^2$. Keep the resulting $A$
and $B=1+A$ fixed for the entire class. Use the points of
$\PP^n\times\PP^n$ with coordinates
\[
         [1:u_1:\cdots:u_n],\qquad [1:w_1:\cdots:w_n],
         \qquad u_i^{D_i}=y_i,\quad w_i=b_i y_i^B .
\]
Include all choices of the $u_i$. For each admissible $t$ fix one
automorphism $\sigma_t$ of $\C$ extending
$\zeta_M\mapsto\zeta_M^{B+t}$, common to the entire class.
Since the $b_i$ are rational and $D_i=1$ on $I$, the conjugate
of \eqref{eq:fieldrow} on the affine chart is
\[
 \sum_{i\in I_j}\sigma_t(a_i)w_i u_i^{D_i t}
 =\sigma_t(\beta_j)+\sum_{i\in I}e_{ji}\sigma_t(a_i)w_i u_i^t .
\]
After homogenization the bidegree is at most
$(t\ceil{n/q_j},1)$. No action on the preimages $u_i$ is needed.

On a retained irreducible component let $d$ be the transcendence
degree of the $u_i$ over $\C$. Suppose $d>2h$. Let $K_0$ be the
relative algebraic closure of $\C(u_i,w_i:i\in I)$ in the function
field of this component. Write $d_j$ for the transcendence degree
of the $u_i$ in row $I_j$ over $K_0$. Since
$\trdeg_{\C}K_0\le2h$, the tower law gives
\[
        \sum_j d_j\ge d-2h,\qquad
        \max_j d_j/q_j\ge (d-2h)/n .
\]
Use a maximizing row. The right side of its conjugated equation is
an element of $K_0$, nonzero at a retained sample point. If the
equation holds identically, it is nondegenerate with the right
side treated as a single term, by evaluation at that point.
The proof of
Theorem~\ref{thm:exceptional} works over the chosen constant field:
it is relatively algebraically closed in the function field and
has characteristic zero. Alternatively extend scalars to its algebraic
closure, which preserves the transcendence degree and nonvanishing
of subsums. With $q_j+1$ terms and bases $u_i^{D_i}$ and $1$, the
number of exceptional $t$ is $O(q_j^2/d_j)$.

In the same shifted sequence take the prefix of length
\[
        N=\floor{16(q_j+1)\ceil{(q_j+1)/d_j}/q_T}+1\le T.
\]
By \eqref{eq:prefix} this prefix contains more admissible exponents
than the exceptional bound in \eqref{eq:twosided} for this row.
Consequently there is a proper cut with $t\le N\ll\rho q_j^2/d_j$
and hence first degree
\[
                  \ll \rho n q_j/d_j\le \rho n^2/(d-2h)
\]
up to an absolute factor.

If $1\le d\le2h$, use the full prefix $1\le t\le T$ and the
unsplit equation with coefficients $a_i x_i$ and target $\beta$.
The bases $u_i^{D_i}$ and $1$ have transcendence degree $d$.
Since $Tq_T>16(n+1)^2$, the exceptional exponent bound
\eqref{eq:twosided} for $n+1$ terms gives a proper cut of first
degree at most $nT\ll\rho n^3$, using $D_i\le n$.
All these cuts have second degree one.

As in \eqref{eq:path}, use the nonincreasing degree thresholds
$C\rho n^2/\max(1,d-2h)$ for $d>2h$ and $C\rho n^3$ below.
With at most $2n$ rounds, the number of first projections is bounded by
\[
        \binom{2n}{n}(C\rho n)^n n^{4h}
                   \frac{n^{n-2h}}{(n-2h)!}
             \le (C'\rho n)^n ,
\]
since $h\log n=O(n)$ and $n^j/j!\le e^n$. We may take $2h<n$.
For this fixed ordered projection list, each tuple contributes
$\prod_iD_i$ distinct first projections, since the $u_i$ recover
all $y_i$. Division therefore leaves at most
\[
                (C\rho)^n n^h\prod_{j\ \mathrm{basis}}q_j^{q_j}
                       \le(C' L_*)^n\prod_j q_j!.
\]
This cancels the position denominators and proves \eqref{eq:fieldeffective}.
\end{proof}

\section{Many tuples in one cyclic group}\label{sec:bases}
We prove Theorem~\ref{thm:rational}. The upper bounds follow from
Theorem~\ref{h:general} with $H=\infty$. The lower bound in one
specific group will use a family of bases. The freedom to choose the
coefficients after choosing the roots enters through a finite union
of proper subspaces.

\subsection{Two elementary facts about bases}
\begin{lemma}\label{lem:bases}
Let $d_0=\varphi(n)$. The number of unordered $\Q$-bases of
$\K n$ contained in $\mu_n$ is at least $(n/d_0)^{d_0}$.
\end{lemma}
\begin{proof}
Fix one such basis, which exists since the powers of $\zeta_n$ span
$\K n$. Its $n$ translates by multiplication by $\mu_n$ are bases,
counted with repetitions. Each root appears $d_0$ times. An
$i$-dimensional rational subspace $U$ contains at most $i$ elements
of each translate. Hence $|\mu_n\cap U|\le ni/d_0$.
An ordered independent list of length $i$ thus has at least
$n(1-i/d_0)$ extensions by one root. Multiply from $i=0$ to $d_0-1$
and divide by $d_0!$.
\end{proof}

\begin{lemma}\label{lem:bridge}
Let $v_1,\ldots,v_k$ be nonzero vectors over $\Q$, some of which form
a basis $\mathcal E$ of their span. Suppose a sublist $C$ supports a
relation with no vanishing nonempty proper subsum. Suppose further that
each basis coordinate occurs with nonzero coefficient in the expansion
of at least one vector of $C$. Then the whole list supports a relation
with all coefficients nonzero and with no vanishing nonempty proper
subsum.
\end{lemma}
\begin{proof}
In the space of all relations, fix a subset $S$ of positions and
suppose the partial sum over $S$ vanishes for every relation.
The given relation on $C$ forces the positions of $C$ to be either
all inside $S$ or all outside. Apply the same test to a vector minus
its basis expansion. Every basis vector used by that vector must have
the same membership in $S$ as the vector itself, by independence.
The hypothesis first propagates the membership to the full basis and
then to every other position. Thus $S$ is empty or full.
Each nonempty proper $S$ therefore defines a proper linear subspace
of the relation space. A finite union of such subspaces over $\Q$
cannot cover the space. Avoiding them includes avoiding the singleton
subsets, as desired.
\end{proof}

\subsection{Choosing the common order}
Let $p$ be the first prime for which $N=\prod_{\ell\le p,\ \ell\ \mathrm{prime}}\ell$ satisfies
$\varphi(N)>k/3$, and put $u=3\varphi(N)/k$. Thus $1<u\le p-1$.
Choose the smallest prime $\ell$ with $\ell-1\ge u$. It is at most $p$,
and Bertrand's postulate supplies a prime strictly between
$\ceil u$ and $2\ceil u$. Thus $\ell-1\le 2\ceil u-2\le2u$.
Set $m=N/\ell$. Write $q$ for the largest prime dividing $m$ and
$n=m/q$. For all sufficiently large $k$,
\begin{equation}\label{eq:orders}
  \frac{k}{6}\le\varphi(m)\le\frac{k}{3},\qquad
  q\asymp p\sim\log k,\qquad
  \frac{m}{\varphi(m)}\asymp\log\log k .
\end{equation}
Indeed the prime number theorem and Mertens' theorem give
$\log\varphi(N)=p+o(p)$ and $N/\varphi(N)\asymp\log p$.
The definition of $p$ gives $\log\varphi(N)=\log k+O(\log p)$.
Deleting one prime changes the product of the density factors by at
most two, and the preceding prime is comparable to $p$. In particular
all primes of $m$ belong to $\calP_k$. With $d_0=\varphi(n)$ and
$b=(q-1)d_0$ we have $b=\varphi(m)\asymp k$ and
$d_0=O(k/\log k)$.

\subsection{Connecting the bases and counting the choices}
For squarefree $n$ take the basis
\[
   \mathcal E_0=\left\{\prod_{\ell\mid n}\zeta_\ell^{i_\ell}:
                              1\le i_\ell<\ell\right\}
          \quad\text{of }\K n\text{ over }\Q ,
\]
with products over prime divisors. This is a basis by multiplication
of cyclotomic degrees for coprime conductors. Its sum is $1$ or $-1$.
Thus $C=\mathcal E_0\cup\{1\}$ supports a relation using every member
and having no vanishing proper subsum. Here $n>1$, so $1\notin\mathcal E_0$.

For each $1\le j<q$ choose independently an unordered basis
$\mathcal E_j\subseteq\mu_n$ of $\K n$. Since the nontrivial powers
of $\zeta_q$ are a basis over $\K n$, the set
\[
                \mathcal E=\bigcup_{j=1}^{q-1}\zeta_q^j\mathcal E_j
\]
is a rational basis of $\K m$. For $a\in C$ the identity
$a=-\sum_{j=1}^{q-1}\zeta_q^j a$ describes its expansion after expressing
$a$ in each $\mathcal E_j$. As $C$ spans $\K n$, every coordinate of
every $\mathcal E_j$ occurs for some $a\in C$. Lemma~\ref{lem:bridge}
therefore applies to $C\cup\mathcal E$ together with any additional
$m$th roots.

Fix the positions of $C$, with the final coordinate equal to $1$.
Reserve $b$ further positions and permute $\mathcal E$ in them.
The $q$-primary components recover the chosen bases from the resulting
list. The common order is exactly $m$, since $C$ contains a primitive
$n$th root and $\mathcal E$ has nontrivial $q$-primary components.
Fill the remaining positions with unused members of $\mu_m$,
keeping all coordinates distinct. Since $m/k\to\infty$, we have at
least $m/2$ choices at every such step. By Lemma~\ref{lem:bases} the
number of tuples is at least
\begin{equation}\label{eq:basiscount}
            b!\,(n/d_0)^b\,(m/2)^{k-b-d_0-1}.
\end{equation}
Now $b\,n/d_0=(q-1)n\ge m/2$ and $b!\ge(b/e)^b$.
The loss $m^{d_0+1}$ is $\exp(O(k))$ by \eqref{eq:orders}.
Thus \eqref{eq:basiscount} is at least $m^k\exp(-O(k))$, proving
Theorem~\ref{thm:rational}. The coefficients chosen in
Lemma~\ref{lem:bridge} depend on the list of bases.

\subsection{Exactly when an exponential factor suffices}
If $\sum_{p\in\calP}1/p<\infty$, the product in
\eqref{eq:rhoR} is bounded. For the converse, suppose this sum
diverges and let $m$ run through products of initial segments of
the primes in $\calP$. Write $q$ for the last prime, $n=m/q$,
$b=\varphi(m)$ and $k=3b$. We have $m/k\to\infty$, and
$\log m=O(q)$ by the prime number theorem. In particular
$(\varphi(n)+1)\log m=O(k)$. The construction giving
\eqref{eq:basiscount} applies verbatim, since $b+\varphi(n)+1\le k$
and $m\ge2k$ eventually. It yields
\[
            R_{\calP}(k)\ge m^k\exp(-O(k)).
\]
Thus no bound $k!C_{\calP}^k$ holds. This proves the last assertion
of Theorem~\ref{thm:rational}.

\division{IV}{A uniform bound for fixed complex coefficients}

\section{Sampling solutions and recovering the rows}\label{uc:sampling}

We prove Theorem~\ref{thm:complex} and the upper bound in
Theorem~\ref{thm:constants}. Fix the coefficients in \eqref{eq:basic} and a finite set of $M>0$ distinct
nondegenerate solutions.  We shall show that $M\le k!\,2^{494k}$.
We sample many solutions and rotate each independently.
Recording how often each root occurs in each column
gives the main term in the estimate.  To measure the information lost
when we forget which entries came from the same row, we give the rows
random binary labels and reveal one bit at a time.

In the proof of this bound, $\log$ denotes the logarithm to base two,
$H$ denotes Shannon entropy in bits and $I$ denotes mutual information.
We write $\ln$ for the natural logarithm.  All entropies involve
only finitely many random variables with finite ranges.  For binary
vectors, $+$ means addition over $\mathbb F_2$ and $\odot$ denotes
coordinatewise multiplication.

\subsection{The distribution of the hidden partition}

Choose a common multiple $m_1$ of the orders of all entries of the
$M$ solutions.  For any positive integer $N$ put
\[
             m=m_1\ceil{kN/m_1},\qquad d=Nk.
\]
Thus $d\le m$ and $m/N\to k$ as $N\to\infty$.  Independently in
each of $N$ rows choose a uniform solution from the given set and
multiply all its entries by a uniform element of $\mu_m$, independently
of the solution.  The last entry gives the multiplier and division
by it recovers the solution.  The resulting ordered array $\mathbf R$
therefore has entropy $N\log(mM)$.

Apply a uniform random permutation, independent of the array, to its
$d$ positions.  We call the positions in the new order \emph{slots}.
Let $Y^*$ list the column index and root in each slot, and let $P$
be the unlabelled partition of the slots by the original rows.
For each row generate a sequence of fair bits, all bits independent
of one another and of the array and the permutation.  Let $W_i$
be the vector on the slots obtained by copying the $i$th bit of
each row to all its slots.  For $j\ge0$ write
\[
 \begin{gathered}
 \mathcal F_j=(Y^*,W_1,\ldots,W_j),\qquad
 T_j=H(W_{j+1}\mid\mathcal F_j)=N+d h_j,\\
 g_j=h_j-h_{j+1},\qquad I_j=d g_j .
 \end{gathered}
\]
Given $P,Y^*$, the masks $W_i$ are independent and uniform on the
space of vectors constant on each block of $P$.  Each has conditional
entropy $N$, so $0\le h_j\le1$.  Given $\mathcal F_j$, the next
two masks have the same marginal law.  Hence
\[
 I_j=I(W_{j+1};W_{j+2}\mid\mathcal F_j)\ge0,\qquad
 \sum_{j\ge0}g_j\le h_0\le1 .
\]

At depth $j$ the slots with a given prefix of $j$ bits form a
\emph{node}.  Its number of rows equals its number of slots in the
first column.  A possible row in that node has one slot from each
column and, on division by its last entry, gives one of the $M$
solutions.  For a realization $f$ of $\mathcal F_j$ and any compatible
unlabelled partition $p$ into such rows,
\[
       \Prob(\mathcal F_j=f,\ P=p)
          =\frac{N!}{d!\,(mM)^N\,2^{jN}} .
\]
Indeed there are $N!$ assignments of row indices to the blocks.
Each assignment specifies the array, the permutation of the original
positions and all row prefixes.  Even two slots with identical entries
in the same column have distinct positions in the permutation.
The compatible partitions form the Cartesian product of the sets
of possible partitions in the individual nodes.  Thus, given
$\mathcal F_j$, the local partitions are independent, each uniform
on its own set of possibilities.

We shall use deterministic rules for partitioning a node, based only
on the relative order of its slots and the conditional distribution
of its masks.  Multiplying all entries in one node by the same element
of $\mu_m$ preserves every test for a possible row.  It therefore
preserves the conditional law of the local partition and of all
subsequent masks in the node.  In particular the rules give the same
blocks after this rotation.

\subsection{The information lost in the permutation}

Let $Y_0$ give the multiplicities of the roots in each column.  The
list $Y^*$ determines $Y_0$ and, given $Y_0$, is independent of
$\mathbf R$, since it is a uniform ordering of a given multiset.
Once $P,Y^*$ are known, only the assignment of row indices is needed
to recover $\mathbf R$.  Consequently
\[
 \begin{aligned}
 H(\mathbf R)
   &=H(Y_0)+H(\mathbf R\mid Y^*)\\
   &\le k\log\binom{m+N-1}{N}+H(P\mid Y^*)+\log(N!).
 \end{aligned}
\]
At depth $J$, number the rows within each node by the order of their
slots in the first column.  Giving the row number of every slot
recovers $P$.  If $n(u)$ denotes the number of rows in the node of
slot $u$, the conditional support bound gives
\[
 H(P\mid\mathcal F_J)\le \E\sum_u\log n(u)
                   \le d\log\big(1+(N-1)2^{-J}\big).
\]
For the last inequality sum over the original positions instead.
The node of any fixed original position contains its own row and
$\operatorname{Bin}(N-1,2^{-J})$ other rows, so Jensen's inequality
applies.  By the chain rule,
\[
 I(P;W_1,\ldots,W_J\mid Y^*)=\sum_{j=0}^{J-1}(T_j-N)
                            =d\sum_{j=0}^{J-1}h_j .
\]
Letting $J\to\infty$ with $N,m$ fixed gives
$d\sum_{j\ge0}h_j=H(P\mid Y^*)<\infty$ and
\begin{equation}\label{uc:1}
 N\log(mM)\le k\log\binom{m+N-1}{N}+\log(N!)
                        +d\sum_{j\ge0}h_j .
\end{equation}
Our task is to bound the series uniformly in $N,m$ and the sample
of solutions.

\subsection{Doubling the distribution of a mask}

Given the data at depth $j$, let $X,Y$ denote the restrictions of
the next two masks to a single node.  They use the same hidden
partition and are independent given that partition.  Let $X'$ be an independent
copy of $X$ under its local marginal law.  Thus $X,X'$ are drawn
independently after averaging over the hidden partition.  Write
$L_j$ for the expected sum of $H(X+X')-H(X)$ over the nodes, where
the local entropies are calculated with the data fixed.  Then
\begin{equation}\label{uc:2}
     L_j\le 3d g_{j-1}\quad(j\ge1),\qquad
     \E\sum_{\text{nodes}}I(X;Y)=I_j .
\end{equation}
The second identity follows from independence across nodes.

For the first bound fix the data at depth $j-1$, let $U,V$ be the
next two masks on all slots and put $Z=U+V$.  Given the true
partition, any two of $U,V,Z$ are independent and uniform on the
same vector space.  Thus $(U,Z)$ and $(U,V)$ have the same law
also after averaging over that partition.  Given $Z$, draw two
conditionally independent copies $(U_1,V_1),(U_2,V_2)$ of the
pair $(U,V)$ with this sum.  Set
\[
             T=U_1+V_2=U_2+V_1=U_1+U_2+Z .
\]
The triple $(T,U_1,V_1)$ determines both pairs, whose joint entropy
is $2H(U,V)-H(Z)$.  By submodularity,
\[
 \begin{aligned}
 H(T)+2H(U,V)-H(Z)
   &=H(T)+H(T,U_1,V_1)\\
   &\le H(T,U_1)+H(T,V_1)\le4H(U).
 \end{aligned}
\]
Indeed $(T,U_1)$ is determined by $(V_2,U_1)$ and $(T,V_1)$ by
$(U_2,V_1)$.  Since $H(Z)=H(U)$, we obtain
\[
 \begin{aligned}
 H(U_1+U_2\mid Z)&=H(T\mid Z)\le H(U)+2I(U;V),\\
 H(U\mid Z)&=H(U)-I(U;V).
 \end{aligned}
\]
Revealing $Z$ has the same effect on the law of $U$ as revealing
one new mask and then sampling the next.  Conditional on $Z$ the
new nodes are independent, and $U_1,U_2$ are independent draws from
this conditional law.  Thus the difference of the two left sides,
averaged over the data at depth $j-1$, is $L_j$.  The corresponding
upper bound is $3I_{j-1}$, proving \eqref{uc:2}.

\section{Linear constraints on the two parts of a node}\label{uc:linear}

We first approximate the distribution of the next mask by a uniform
law on a subspace.  When that mask splits the node, the following
mask has independent restrictions to the two parts.  We use this
independence to estimate how many linear constraints in the original
subspace link the two parts.

For laws $P,Q$ on a finite vector space over $\mathbb F_2$ define
their entropic Ruzsa distance by
\[
            d(P,Q)=H(P'+Q')-\tfrac12\big(H(P)+H(Q)\big),
\]
where $P',Q'$ are independent draws from the respective laws.
Here $d$ with two arguments denotes distance, while $d$ alone is
the number of slots.  We use a random variable and its law
interchangeably in entropy and distance formulas.  For the uniform
law $U_V$ on a subspace $V$ put
\[
 f_V(X)=2d(X,U_V)=2H(X\bmod V)+\dim V-H(X),
 \qquad e(X)=\min_V f_V(X).
\]
Indeed adding an independent uniform element of $V$ makes the result
uniform within each coset and preserves the coset probabilities.
We keep separate constants $c_1,c_2\ge1$ in the inequalities
\begin{equation}\label{uc:3}
 \begin{aligned}
 e(X)&\le c_1\ell,\qquad \ell=H(X+X')-H(X),\\
 \min_V\big[d(P,U_V)+d(Q,U_V)\big]&\le c_2 d(P,Q).
 \end{aligned}
\end{equation}
By Liao~\cite[Theorem~4]{Liao} we may take $c_1=c_2=10$ in every
dimension.  The first inequality with $c_1=c_2$ follows by taking
both laws in the second to be the law of $X$.

For independent $Z_1,Z_2$ in $G_1,G_2$ we have
$e(Z_1,Z_2)=e(Z_1)+e(Z_2)$.  To see this, let $V\le G_1\oplus G_2$,
let $V_1$ be its projection onto $G_1$ and put
$V_2=\{z_2:(0,z_2)\in V\}$.  The coset of $(Z_1,Z_2)$ modulo $V$
determines $Z_1\bmod V_1$.  Once $Z_1$ itself is given, the coset
and $Z_2\bmod V_2$ determine one another.  Conditioning on $Z_1$
and using independence therefore gives
\[
 H((Z_1,Z_2)\bmod V)\ge H(Z_1\bmod V_1)+H(Z_2\bmod V_2).
\]
Since $\dim V=\dim V_1+\dim V_2$, this proves the lower bound for
$e(Z_1,Z_2)$.  For the upper bound take the direct sum of two
minimizing subspaces.

\subsection{One subspace for two families of laws}

Let $P_i,Q_j$ be two finite families of laws on $G$, with the
indices $i,j$ sampled independently.  There is a single subspace
$W\le G$ such that
\begin{equation}\label{uc:4}
 \E_i d(P_i,U_W)+\E_j d(Q_j,U_W)
                 \le c_2\E_{i,j}d(P_i,Q_j).
\end{equation}
We give the product argument from \eqref{uc:3}.  See also
Song and Yue~\cite[Lemma~4.3]{SongYue} and Uyar~\cite[\S4]{Uyar}.

Draw $i$ once and then take $n$ independent samples from $P_i$.
Denote their joint law, averaged over $i$, by $P^{(n)}$.  Independently
form $Q^{(n)}$ in the same way using $j$.  Given both indices, the
entropy of the sum of the two vectors is the sum of the coordinate
entropies.  Removing the conditioning increases it by at most
$H(i)+H(j)$.  For the separate vectors bound each entropy below by
its conditional entropy.  This gives
\[
 d(P^{(n)},Q^{(n)})\le n\E_{i,j}d(P_i,Q_j)+H(i)+H(j).
\]
For $L\le G^n$ let $W_l$ be the projection onto coordinate $l$ of
the vectors in $L$ whose first $l-1$ coordinates vanish.  Successive
projection onto the first remaining coordinate gives
$\dim L=\sum_{l=1}^n\dim W_l$.  Conditioning on $i$ and iterating
the preceding quotient entropy inequality for independent variables,
we find
\[
 H(P^{(n)}\bmod L)\ge\sum_{l=1}^n\E_i H(P_i\bmod W_l).
\]
Since $H(P^{(n)})\le n\E_iH(P_i)+H(i)$, it follows that
\[
 d(P^{(n)},U_L)\ge\sum_{l=1}^n\E_i d(P_i,U_{W_l})-\tfrac12 H(i).
\]
Use the analogous bound for $Q^{(n)}$ with the same $L$.  Let $a_*$
be the minimum of the left side of \eqref{uc:4} over $W\le G$.
Each coordinate contributes at least $a_*$ to the sum of the two
bounds before subtracting the index entropies.  Choosing $L$ by
\eqref{uc:3} for the two laws on $G^n$ gives
\[
 n a_*\le n c_2\E_{i,j}d(P_i,Q_j)
             +(c_2+\tfrac12)\big(H(i)+H(j)\big).
\]
Divide by $n$ and let $n\to\infty$.  The minimum is attained since
$G$ has finitely many subspaces, proving \eqref{uc:4}.

\subsection{Replacing a graph by a direct sum}

Temporarily let $Y=(Y_0,Y_1)$ have independent components in $G_0,G_1$, and
let $V\le G_0\oplus G_1$.  Write $L_i=V\cap G_i$, identifying each
$G_i$ with its coordinate subspace, and let $P_i$ be the projection
of $V$ onto $G_i$.  The number of dimensions of $V$ linking the
two sides is
\[
                     r=\dim V-\dim L_0-\dim L_1 .
\]
We claim that
\begin{equation}\label{uc:5}
                      r\le c_2\big[f_V(Y)-e(Y)\big].
\end{equation}

Both $P_i/L_i$ have dimension $r$, and $V/(L_0\oplus L_1)$ is the
graph of an isomorphism between them.  Indeed, complete any $p_0\in P_0$
to $(p_0,p_1)\in V$.  The class of $p_1$ modulo $L_1$ is uniquely
determined by the class of $p_0$ modulo $L_0$, and conversely.
Use this isomorphism to identify both quotients with
$\mathsf H=\mathbb F_2^r$.  By choosing linear complements write the coordinates
of $Y_i\bmod L_i$ as $\zeta_i\in G_i/P_i$ and $Z_i\in\mathsf H$.  The coset
$Y\bmod V$ and the triple $(\zeta_0,\zeta_1,Z_0+Z_1)$ determine one
another, since the graph in these coordinates is the diagonal in
$\mathsf H\oplus\mathsf H$.

Let $\mu_i$ be the conditional law of $Z_i$ given $\zeta_i$.
These laws are selected by independent indices $\zeta_0,\zeta_1$.
For $W\le\mathsf H$ set
\[
 D=\E d(\mu_0,\mu_1),\qquad
 G(W)=\E\big[d(\mu_0,U_W)+d(\mu_1,U_W)\big].
\]
Let $V_W$ be the direct sum of the inverse images of $W$ under the
two maps $P_i\to P_i/L_i=\mathsf H$.  Then
$\dim V_W=\dim V-r+2\dim W$, and the quotient by $V_W$ records
$\zeta_0,\zeta_1,Z_0\bmod W,Z_1\bmod W$.  Put
$A=\tfrac12\sum_{i=0}^1 H(Z_i\mid\zeta_i)$.  By independence of
the two sides and the distance formulas,
\[
 \begin{aligned}
 H(Y\bmod V)&=H(\zeta_0,\zeta_1)+A+D,\\
 H(Y\bmod V_W)&=H(\zeta_0,\zeta_1)+A+G(W)-\dim W.
 \end{aligned}
\]
Consequently, for every $W$,
\[
 F:=f_V(Y)-e(Y)\ge f_V(Y)-f_{V_W}(Y)=r+2D-2G(W).
\]
We have $G(0)=A$ and $G(\mathsf H)=r-A$.  Averaging the two bounds gives
$F\ge2D$.  Next choose $W$ by \eqref{uc:4} so that $G(W)\le c_2D$.
This proves \eqref{uc:5}, since
\[
                  r\le F+2(c_2-1)D\le c_2 F.
\]

For a second bound, $G(0)=H(Z_0+Z_1\mid\zeta_0,\zeta_1)-D$
is at most $H(Y\bmod V)-D$.  Using $W=0$ gives
$r\le F+2H(Y\bmod V)-4D$.  Take this inequality with weight
$(c_2-1)/(c_2+1)$ and $r\le F+2(c_2-1)D$ with the complementary
weight.  The terms in $D$ cancel, yielding
\begin{equation}\label{uc:6}
          r\le F+\kappa H(Y\bmod V),\qquad
          \kappa=\frac{2(c_2-1)}{c_2+1}.
\end{equation}

\subsection{Summation over depths}

Return to the two successive masks $X,Y$ in a fixed nonempty node
with $n$ slots.  Choose $V\le\mathbb F_2^n$ minimizing $f_V(X)$
and put
\[
 b=\dim V,\qquad q=H(X\bmod V),\qquad
 u=b-H(X\mid X\bmod V),\qquad e(X)=q+u.
\]
All choices depend only on the local law and the order of the slots,
with ties broken by a fixed rule.  Empty nodes contribute zero.
Every minimizing $V$ contains the vector $\mathbf1$ of all ones.
Indeed $X$ and $X+\mathbf1$ have the same law, since all row bits
can be flipped together.  If $\mathbf1\notin V$, adjoining it merges
pairs of equiprobable cosets.  This decreases $q$ by one and leaves
$u$ unchanged, contradicting minimality.

For $X=x$ of positive probability, write $Y^x$ for a draw from the
conditional law of $Y$ given $X=x$.  Define
\[
 D_x y=\big(y\bmod V,(x\odot y)\bmod V\big),\qquad
 r(x)=\rank(D_x|_V),\qquad \mathcal R=\E_X r(X).
\]
Take $G_i$ to be the coordinate space supported on the slots where
$x$ equals $i$.  A vector belongs to $\ker D_x$ precisely when
both its restrictions, extended by zero, belong to $V$.  Thus
$\ker D_x=(V\cap G_0)\oplus(V\cap G_1)$, so $r(x)$ is exactly the
dimension $r$ in \eqref{uc:5} and \eqref{uc:6}.  The two restrictions
of $Y^x$ are independent by the conditional partition law in
Section~\ref{uc:sampling}, applied after revealing $x$.  Hence
$e(Y^x)$ is the sum of the two minima in the child nodes.

Since $Y$ has the same marginal law as $X$, the chosen $V$ also
minimizes $f_V(Y)$.  Expanding the two conditional entropies gives
\[
 \begin{aligned}
 \E_X f_V(Y^X)
   &=2H(Y\bmod V\mid X)+b-H(Y\mid X)\\
   &=e(Y)+I(X;Y)-2I(X;Y\bmod V)\\
   &\le e(X)+I(X;Y).
 \end{aligned}
\]
Also $\E_X H(Y^X\bmod V)\le q$.  Write
$e_j,q_j,u_j,\mathcal R_j$ for the expected sums at depth $j$ of
$e(X),q,u,\mathcal R$, respectively.  The minima in the child
nodes contribute $e_{j+1}$ after averaging.  Applying
\eqref{uc:5} and \eqref{uc:6} conditionally and using \eqref{uc:2},
we obtain
\begin{equation}\label{uc:7}
 \begin{aligned}
 \mathcal R_j&\le c_2(e_j+I_j-e_{j+1}),\\
 \mathcal R_j&\le e_j+I_j-e_{j+1}+\kappa q_j .
 \end{aligned}
\end{equation}

At depth zero the full space is a candidate, giving
$e_0\le d-T_0=d-N-dh_0$.  From \eqref{uc:7} we have
$e_1\le e_0+I_0$.  Since $\sum_{j\ge0}I_j\le dh_0$, for every
$J\ge1$ we get
\[
 \sum_{j=1}^J(e_j+I_j-e_{j+1})
       \le e_0+\sum_{j=0}^J I_j\le d-N .
\]
Moreover, by \eqref{uc:2} and \eqref{uc:3},
$\sum_{j\ge1}e_j\le c_1\sum_{j\ge1}L_j\le3c_1d$.
Define
\[
       (Q,U,R)=\frac1d\sum_{j\ge1}(q_j,u_j,\mathcal R_j).
\]
All terms are nonnegative.  Summing \eqref{uc:7} and using
$e_j=q_j+u_j$ now yields
\begin{equation}\label{uc:8}
            Q+U\le3c_1,\qquad R\le\min\{c_2,\,1+\kappa Q\}.
\end{equation}

\section{Conditional entropy on two disjoint bases}\label{uc:bases}

Work in one nonempty node, with its data fixed. Use the subspace
$V\le\mathbb F_2^n$ chosen in Section~\ref{uc:linear}, of dimension
$b$. Choose a set $E$ of $b$ slots on which restriction gives an
isomorphism $V\to\mathbb F_2^E$. In these coordinates
\[
             V=\{(x,B^{\mathsf T}x):x\in\mathbb F_2^E\}.
\]
The columns of $B$ are indexed by the remaining slots, called extra
slots. Choose a set $D$ of $s$ extra slots and two disjoint sets
$I_0,I_1\subseteq E$ of $s$ rows each so that both $B_{I_0,D}$ and
$B_{I_1,D}$ are invertible, with $s$ as large as possible. The empty
choice is allowed. Let $C\le\mathbb F_2^E$ be the span of the columns
in $D$, so $\dim C=s$. Resolve ties by the fixed order of the slots.

We shall bound
\[
 K=H(X_{I_0},X_{I_1}\mid X_D)
 \quad\text{in terms of}\quad \mathcal R=\E r(X)
 \quad\text{and}\quad \iota=I(X;Y).
\]
The two masks come from independent fair bits on the same random
row partition. In particular $X,Y,X+Y$ all have the same law.
The next lemma lets us use this symmetry even after revealing some
coordinates of the masks.

\subsection{An entropy inequality for four atoms}

Throughout the argument take $\lambda_0=9/4$ and $\beta=4$. Write
$g(t)=-t\log t$, with $g(0)=0$, and $h(t)=g(t)+g(1-t)$.

\begin{lemma}\label{uc:bfour}
Let $P$ be a law on $\mathbb F_2^2$. For each of the two bits and
their sum, let $p_i$ be the smaller of the probabilities of its two
values. Then
\begin{equation}\label{uc:9}
 \beta H(P)\le \frac{2\beta-1}{3}\sum_{i=1}^3 h(p_i)
                 +\frac{\lambda_0}{3}\sum_{i=1}^3 p_i .
\end{equation}
The inequality still holds with each $\lambda_0 p_i$ replaced by
$\min\{\lambda_0 p_i,1\}$.
\end{lemma}

\begin{proof}
The three projections give all three ways to split the four atoms
into two pairs. We can therefore arrange the masses in decreasing
order $a\ge b\ge c\ge d$ without changing the sums in \eqref{uc:9}.

We first reduce to $a+d\ge1/2$. If $a+d<1/2$, replace each mass $z$
by $1/2-z$. The new masses are nonnegative and sum to one. Each
pair exchanges its mass with the complementary pair, and the largest
and smallest new masses sum to more than $1/2$. To see that the
entropy can only increase, put
\[
 m=(a+d)/2,\qquad n=(b+c)/2,\qquad x=(a-d)/2,\qquad y=(b-c)/2.
\]
Then $n>m$ and $0\le y\le x\le m$. For
\[
 K(t)=g(n+t)+g(n-t)-g(m+t)-g(m-t)
\]
we have, on $0<t<m$,
\[
 K'(t)=\log\frac{n-t}{n+t}-\log\frac{m-t}{m+t}\ge0.
\]
The change in entropy is $K(x)-K(y)\ge0$, including the endpoints
by continuity.

With $a+d\ge1/2$, write $s=b+c+d$ for the moment. The smaller
pair masses are $s-b,s-c,s-d$, of sum $2s$. Fix $a$ and put
$\nu=(2\beta-1)/(3\beta)\le2/3$. We maximise
\[
 H(P)-\nu\sum_i h(p_i)=g(a)+\Phi(b)+\Phi(c)+\Phi(d),
 \qquad \Phi(t)=g(t)-\nu h(s-t).
\]
For two of the three masses $x\ge y>0$, with third mass $z$,
\[
 \Phi'(x)-\Phi'(y)
 =-\log(x/y)+\nu\log\frac{(a+x)(x+z)}{(a+y)(y+z)}\le0 .
\]
Indeed $(x+z)/(y+z)\le x/y$, and $(a+x)/(a+y)\le\sqrt{x/y}$
follows by expanding $(x-y)(a^2-xy)\ge0$. Moving $x,y$ towards
their mean thus increases the objective weakly. This also holds
for $y=0$ by continuity. The smallest mass cannot decrease, so the
condition on the pair masses persists. Averaging the largest and
smallest of $b,c,d$ repeatedly at least halves their range each
time. The maximum is therefore attained when all three are equal.

Put $b=c=d=p/2$, where $0\le p\le1/2$. It remains to prove
\[
 F(p)=(2\beta-1)h(p)+\lambda_0 p
       -\beta\big[g(1-3p/2)+3g(p/2)\big]\ge0 .
\]
We have $F(0)=0$ and
\[
 (\ln 2)F''(p)=
 \frac{2-\beta+3(\beta-1)p}{p(1-p)(2-3p)}.
\]
Thus $F$ is concave up to $2/9$ and convex thereafter. The tangent
at $t=11/30$ has equation $\log A+p\log B$, where
\[
 A=\frac{(1-3t/2)^\beta}{(1-t)^{2\beta-1}},\qquad
 B=2^\lambda_0\left(\frac{1-t}{t}\right)^{2\beta-1}
              \left(\frac{t}{2-3t}\right)^{3\beta/2}.
\]
Both endpoint values of the tangent on $[0,1/2]$ are positive, since
\[
 A=\frac{3^{15}5^3}{2\cdot19^7}>1,\qquad
 A^8B^4=2\left(\frac{3^{12}5^6}{11\cdot19^7}\right)^4
        >2\left(\frac{27}{32}\right)^4>1.
\]
The tangent gives a lower bound on $[2/9,1/2]$. On $[0,2/9]$ use
the chord between the endpoints. This proves \eqref{uc:9}.

For the stronger assertion, it remains to consider the case where
some $\lambda_0 p_i\ge1$. Reorder the projections so that
$p_1\le p_2\le p_3$ and put
\[
 x_i=1-2p_i,\qquad f(x)=1-h((1-x)/2),\qquad
 J=2\sum_i h(p_i)-3H(P).
\]
Here $0\le x_3\le1/9$. The first two projections determine the
atom, so $H(P)\le h(p_1)+h(p_2)$ and
\[
 J\ge f(x_1)+f(x_2)-2f(x_3).
\]
The desired inequality reads
$4J\ge\sum_i[h(p_i)-\min\{\lambda_0 p_i,1\}]$.
Only the first $m\le2$ terms, those with $\lambda_0 p_i<1$, can be
positive. Since $f$ increases on $[0,1]$,
\[
 4J-\sum_{i\le m}[h(p_i)-\lambda_0 p_i]
 \ge \sum_{i\le m}\left[5f(x_i)-\frac98x_i+\frac18-4f(x_3)\right].
\]
This includes $m=0$. The expansion
\[
 f(x)=\frac1{\ln 2}\sum_{l\ge1}\frac{x^{2l}}{(2l)(2l-1)}
\]
follows by integrating the series for $f'$ and taking the limit at
one. The first term gives $f(x)\ge(18/25)x^2$, and summing a
geometric majorant gives $f(1/9)\le1/(160\ln 2)<19/2048$.
Here $0.69<\ln 2<25/36$ follows from the first two terms of
$2\sum_{j\ge0}3^{-2j-1}/(2j+1)$ with remainder at most $1/540$.
The minimum of $(18/5)x^2-9x/8+1/8$ is $19/512$. Thus every
bracket on the right is nonnegative.
\end{proof}

\subsection{Reading the basis coordinates}

Read the slots of $D$ first, then the two bases in succession. Fix
the order within each group. For now either order of the two bases
will do. For a slot $i$ in this list, let $X_{<i}$ denote the bits
already read, and use the same convention for $Y$. Write
\[
 \begin{aligned}
 h_i^{\rm loc}&=H(X_i\mid X_{<i}),&
 H_i^{(2)}&=H(X_i,Y_i\mid X_{<i},Y_{<i}),\\
 \psi(p)&=\min\{\lambda_0 p,\lambda_0(1-p),1\},&
 v_i'&=\E\psi\big(\Prob(X_i=1\mid X_{<i})\big).
 \end{aligned}
\]
Apply the stronger form of \eqref{uc:9} to the conditional law of
$(X_i,Y_i)$ given both pasts. For each of $X,Y,X+Y$ keep only its
own past. This replaces each conditional probability by a conditional
average, so the expected values of $h$ and $\psi$ can only increase
by concavity. The three masks have identical laws since, given the
true partition, all three are uniform on its space of vectors constant
on each row. We obtain
\[
 \beta H_i^{(2)}\le(2\beta-1)h_i^{\rm loc}+v_i',
 \qquad h_i^{\rm loc}\le v_i'+\beta(2h_i^{\rm loc}-H_i^{(2)}).
\]
By conditional subadditivity $2h_i^{\rm loc}-H_i^{(2)}\ge0$. Summing these
differences over the entire list gives the mutual information of
the two restricted masks by the chain rule, at most $\iota$.
The sum of $h_i^{\rm loc}$ over just the two bases is $K$, hence
\begin{equation}\label{uc:10}
             K\le \sum_{i\in I_0\cup I_1}v_i'+\beta\iota .
\end{equation}

To estimate the sum in \eqref{uc:10}, fix a mask $x$. For $y\in V$
the second component of $D_xy$ from Section~\ref{uc:linear} can be
represented by
\[
 (x\odot y)_{E^c}+B^{\mathsf T}(x_E\odot y_E),
\]
since $z\mapsto z_{E^c}+B^{\mathsf T}z_E$ has kernel $V$.
Restrict the output to $D$ and the input $y_E$ to vectors supported
on $I_0\cup I_1$. The resulting matrix consists of two blocks
side by side,
\[
 \left[\,\diag(x_D)M_t+M_t\diag(x_{I_t})\,\right]_{t=0,1},
 \qquad M_t=B_{I_t,D}^{\mathsf T}.
\]
Its rank $r_*$ is at most $r(x)$. Once $x_D$ is known, each column
has the form $c_i+x_i v_i$, with $v_i$ the corresponding column of
$M_t$ and $c_i=\diag(x_D)v_i$.

For each value of $x_D$ select one of $c_i,c_i+v_i$ as $w_i$ for
every $i$, so that the chosen vectors in each group form a basis.
Indeed, expanding $\det M_t$ by multilinearity using
$v_i=c_i+(c_i+v_i)$ gives a nonzero term. Make these selections
by a fixed rule. Call a column active if its actual value is $w_i$.
Let $B_t$ count active columns in group $I_t$. Order the groups
by their expected counts, so that $\E B_0\le\E B_1$, and read
$I_0$ first. These expectations use the full mask law at the node,
averaging also over $X_D$. Thus the order used in \eqref{uc:10}
is fixed before any bits are read.

Write $C_*=\sum_{i\in I_0\cup I_1}v_i'$. At each step the cost
inside the expectation is at most one and at most $\lambda_0$ times
either conditional probability, of activity or of inactivity.
Indeed $w_i$ is known before that step and $v_i\ne0$. The first
group therefore costs at most $\lambda_0\E B_0$. In the second group
call $i$ covered if $w_i$ is in the span of the preceding actual
columns. This is decided before reading $X_i$. If $S$ counts the
uncovered active columns, the uncovered steps cost at most
$\lambda_0\E S$. Each such column increases the rank, and the first
group already contains $B_0$ independent columns. Hence
$S\le r_*-B_0$.

The covered positions and the uncovered active positions in the
second group give distinct members of its chosen basis in the final
column space. Thus at most $r_*-S$ positions are covered. Likewise
the covered inactive positions together with all $B_1$ active
positions give distinct members of that basis in the final space.
At most $r_*-B_1$ covered positions are inactive. Applying the two
bounds for the cost of the covered steps gives
\[
 \begin{aligned}
 C_*&\le\E[\lambda_0 B_0+\lambda_0 S+r_*-S]
                 \le\lambda_0\mathcal R+\E B_0,\\
 C_*&\le\E[\lambda_0 B_0+\lambda_0 S+\lambda_0(r_*-B_1)]
                 \le2\lambda_0\mathcal R-\lambda_0\E B_1.
 \end{aligned}
\]
Multiply the first bound by $\lambda_0$, add the second, and divide
by $\lambda_0+1$. The term involving $\E B_0-\E B_1$ is nonpositive.
Together with \eqref{uc:10} this proves
\begin{equation}\label{uc:11}
 K\le \rho\mathcal R+\beta\iota,\qquad
 \rho=\lambda_0+1-\frac1{\lambda_0+1}=\frac{153}{52}.
\end{equation}
For $s=0$ both bases are empty and $K=0$.

\section{Two partitions of the slots}\label{uc:partition}

We need a partition $\mathcal A$ determined by the data at the node.
Write $A$ for the space of binary vectors constant on its blocks and
$r=\dim A$ for the number of blocks. Its two costs are
\[
 a=H(X\bmod A),\qquad
 b_0=r-H(X\mid X\bmod A)=r-H(X)+a .
\]
Here $a$ measures the information needed to specify a coset and
$b_0$ the entropy deficit within that coset. We shall choose between
two partitions by comparing a fixed linear combination of these costs.

\subsection{Setting the selected coordinates to zero}

In $V$ set the coordinates on $I_0,I_1,D$ equal to zero, obtaining
a subspace $V'$. We claim that on $V'$ each extra coordinate is
zero or agrees with one of the remaining coordinates of $E$.

Indeed, let $w$ be the column at an extra slot $j\notin D$.
For each $t=0,1$
subtract a combination of the columns of $D$ to make $w$ vanish
on $I_t$, calling the result $w_t$. This is possible by the
invertibility of $B_{I_t,D}$. If there were distinct rows
$i_0,i_1\in E\setminus(I_0\cup I_1)$ with $(w_t)_{i_t}=1$ for
$t=0,1$, then the rows $I_t\cup\{i_t\}$ would give two disjoint
invertible minors on the columns $D\cup\{j\}$. In fact after the
column operation the new column is zero on the old rows and one
on the new row. This contradicts the maximality of $s$. Thus for
at least one $t$ the support of $w_t$ outside $I_0\cup I_1$ has
size at most one. On $V'$ the two columns $w,w_t$ give the same
coordinate function, proving the claim.

Group the slots with identical restrictions to $V'$. If $s>0$,
there are at most $b-2s$ remaining coordinate functions and one
zero function, so $r\le b-2s+1$. The all-ones vector $\ind$ lies
in $V$ by Section~\ref{uc:linear} and is constant on each block.
Since it does not lie in $V'$,
\[
                  W:=V'\oplus\langle\ind\rangle\subseteq V\cap A .
\]
Given $X\bmod V$, the bits $X_D,X_{I_0},X_{I_1}$ determine
$X\bmod V'$, since two representatives agreeing on these slots
differ by an element of $V'$. The entropy of those bits is
$H(X_D)+K\le s+K$. Complementing every bit preserves the law of
$X$ and exchanges the two $V'$-cosets in each $W$-coset. Conditional
on any $W$-coset of positive probability these two alternatives
are therefore equiprobable. Consequently
\[
 \begin{aligned}
 H(X\bmod A\mid X\bmod V)
 &\le H(X\bmod W\mid X\bmod V)\\
 &=H(X\bmod V'\mid X\bmod V)-1\le s+K-1.
 \end{aligned}
\]
Since $H(X)=b+q-u$, this gives $a\le q+s+K-1$ and
$b_0\le u-s+K$.

When $s=0$, every extra column has support of size at most one,
since two nonzero entries would give disjoint minors of size one.
Every column has a nonzero entry because $\ind\in V$. The partition
then groups the copies of each free coordinate and $A=V$. Thus in
both cases the first construction gives
\begin{equation}\label{uc:12}
              a+b_0\le e(X)+2K,\qquad b_0\le u+K-s .
\end{equation}

\subsection{A criterion for two disjoint row bases}

For the second construction we need a criterion that describes all
the obstructions to enlarging $D$. For any $C\le\mathbb F_2^E$ put
\[
 C_T=C\cap\mathbb F_2^T,\qquad f(T)=|T|-2\dim C_T
                 \quad(T\subseteq E),
\]
where vectors on $T$ are extended by zero.

\begin{lemma}\label{uc:browbases}
Form a matrix whose columns are a basis of $C$. Its rows contain
two disjoint bases of the row space if and only if $f(T)\ge0$ for
every $T\subseteq E$.
\end{lemma}

\begin{proof}
The rows on $E\setminus T$ have rank $\dim C-\dim C_T$, by
restricting the column space to those coordinates. Each row basis
thus needs at least $\dim C_T$ rows from $T$, proving necessity.

Conversely, take two disjoint independent sets of rows $I_0,I_1$
of maximum total size. Use the row indices as vertices of a directed
graph. Draw an edge $p\to q$ labelled $i$ if $p\notin I_i$,
$q\in I_i$, and replacing $q$ by $p$ keeps $I_i$ independent.
Call $p$ a terminal vertex if some $I_i$ with $p\notin I_i$ stays
independent upon adjoining $p$.

Suppose a path leads from an unused row to a terminal vertex.
Choose a shortest such path $v_0,\ldots,v_\ell$, possibly of length
zero. For each edge replace its head by its tail in the indicated
set, making all replacements simultaneously. For $j<\ell$ the
row $v_j$ is not terminal, so it lies in the original span of the
set indicated by its outgoing edge. In its unique expansion in
that set, the coefficient of $v_{j+1}$ is nonzero. Every row removed
later from the same set has coefficient zero, since a nonzero
coefficient would allow an edge directly to that row, shortening
the path. In each set, modulo its unchanged rows, the matrix of
replacement coefficients in path order is triangular with nonzero
diagonal. Hence the replacements preserve both independence and span.

Now adjoin $v_\ell$ to a set that could originally accept it.
The path has no repeated vertex. Each previously used row on the
path leaves its old set and enters the other one, while $v_0$ was
unused. Thus the two resulting sets are disjoint and their total
size has increased by one, a contradiction.

Let $R$ be the set reachable from the unused rows, including those
rows themselves. There is no terminal vertex in $R$. For each $i$,
a row in $R\setminus I_i$ lies in the span of $I_i$, and every
row with nonzero coefficient in its expansion belongs to $R$
by the exchange edges. Thus $I_i\cap R$ is a basis of the rows
on $R$. All rows in $T=E\setminus R$ are used. Writing $\rank(R)$
for the rank of the rows on $R$, we get
\[
 |I_0|+|I_1|=|T|+2\rank(R)
           =2\dim C+f(T)\ge2\dim C .
\]
Both sets must be bases.
\end{proof}

\subsection{Sets with one row to spare}

Return to the maximal choice of $D$ in Section~\ref{uc:bases} and
its column span $C$. We have $f\ge0$ by Lemma~\ref{uc:browbases}.
For every extra column $w$,
\begin{equation}\label{uc:13}
          w\in C+\mathbb F_2^T\quad
          \text{for some }T\subseteq E\text{ with } f(T)\le1 .
\end{equation}
For $w\in C$ take $T=\varnothing$. Otherwise the matrix obtained
by appending $w$ to the columns of $D$ cannot have two disjoint
row bases. By the lemma, for some $T$ the value of $f(T)$ becomes
negative when $C$ is enlarged to $C+\langle w\rangle$. The
dimension of the subspace supported on $T$ increases by at most one,
so it must increase by one and the original $f(T)$ is at most one.
A new vector supported there has the form $w+c$ for some $c\in C$,
giving \eqref{uc:13}.

The function $f$ is submodular, since
\[
 C_{T_1}+C_{T_2}\subseteq C_{T_1\cup T_2},\qquad
 C_{T_1}\cap C_{T_2}=C_{T_1\cap T_2}.
\]
By nonnegativity the union $T_0$ of all sets with $f=0$ also has
$f(T_0)=0$. Put $s_0=\dim C_{T_0}$, so $|T_0|=2s_0$. Project
$C$ onto $E'=E\setminus T_0$ to obtain $C'$. For $U\subseteq E'$
the projection maps $C_{T_0\cup U}$ onto $C'_U$ with kernel
$C_{T_0}$. Hence
\[
 \dim C'_U=\dim C_{T_0\cup U}-s_0,\qquad
 f'(U):=|U|-2\dim C'_U=f(T_0\cup U).
\]
By maximality of $T_0$, every nonempty $U$ has $f'(U)\ge1$.
In particular each singleton has value one. If two sets of value
one meet, submodularity and the lower bound on the intersection
give value one for their union. The maximal sets of value one
therefore partition $E'$. Denote the partition by $\mathcal T$,
taking the empty partition when $E'=\varnothing$.

For the set $T$ in \eqref{uc:13} we have
\[
 f'(T\setminus T_0)=f(T\cup T_0)
       \le f(T)+f(T_0)-f(T\cap T_0)\le1 .
\]
Thus after projection to $E'$ and subtraction of a vector in $C'$,
each extra column is zero or is supported on a single block of
$\mathcal T$.

\subsection{One bit for each remaining block}

Put $p=|\mathcal T|$, $r_{B_0}=\dim C'_{B_0}$ for $B_0\in\mathcal T$,
and
\[
              t=\dim C'-\sum_{B_0\in\mathcal T}r_{B_0}.
\]
The local spaces have disjoint supports, so $0\le t\le s$.
Since $|B_0|=2r_{B_0}+1$ and $\dim C'=s-s_0$,
\[
 b=2s_0+\sum_{B_0\in\mathcal T}(2r_{B_0}+1)=2s-2t+p .
\]

In $\mathbb F_2^{B_0}$ choose a nonzero vector
$w_{B_0}\perp C'_{B_0}$, possible since the orthogonal complement
has dimension $r_{B_0}+1$. Take vectors $x\in\mathbb F_2^E$
that vanish on $T_0$ and have restriction $y_{B_0}w_{B_0}$ on each
$B_0$, with one free bit $y_{B_0}$ per block. This gives a space of
dimension $p$. Impose also $x\perp C$. Since $x$ vanishes on $T_0$,
this requires orthogonality to $C'$ on $E'$. Orthogonality to the
direct sum of the local spaces already holds, so at most $t$
independent equations are added.

Extend the resulting vectors to $V$ by $x\mapsto(x,B^{\mathsf T}x)$
and denote their image by $W$. Then $\dim W\ge p-t$. On $W$ each
coordinate in $E$ is zero or the restriction of one of the bits
$y_{B_0}$. The same is true of every extra coordinate. Indeed the
part of its column on $T_0$ contributes zero, as does the part in
$C'$ after projection. The remaining part on a single block $B_0$
contributes a scalar multiple of $y_{B_0}$ over $\mathbb F_2$.

Group all slots with equal restrictions to $W$. The resulting space
$A$ of vectors constant on the blocks contains $W$, so $W\subseteq
V\cap A$. If a slot restricts to zero, then $r\le p+1$ and
$\ind\in V\cap A$ is outside $W$, giving $\dim(V\cap A)\ge p-t+1$.
Otherwise $r\le p$ and $\dim(V\cap A)\ge p-t$. In both cases
\[
 b-\dim(V\cap A)\le2s-t,\qquad r-\dim(V\cap A)\le t .
\]
A coset of $V$ meets exactly $2^{b-\dim(V\cap A)}$ cosets of $A$.
It follows that
\[
 \begin{aligned}
 a&\le q+b-\dim(V\cap A)\le q+2s-t,\\
 b_0&=r-H(X)+a\le u+r-\dim(V\cap A)\le u+t .
 \end{aligned}
\]
In particular the second construction gives
\begin{equation}\label{uc:14}
                  a+b_0\le q+u+2s,\qquad b_0\le u+s .
\end{equation}

\subsection{Choosing the partition and summing the costs}

Fix $\xi,\eta>0$. At each node use the partition with the smaller
value of $\xi(a+b_0)+\eta b_0$. Make all choices using only the
order of slots within the node and the posterior mask law there.
In particular a common rotation of all entries of the node preserves
the partition, as in Section~\ref{uc:sampling}. At an empty node
use the empty partition with both costs zero.

The bounds \eqref{uc:12} and \eqref{uc:14} give, after subtracting
$\xi e(X)+\eta u$, the respective upper bounds
\[
          (2\xi+\eta)K-\eta s,\qquad (2\xi+\eta)s .
\]
The minimum is bounded by their convex combination with weight
$\eta/[2(\xi+\eta)]$ on the second. The $s$ terms cancel, giving
\begin{equation}\label{uc:15}
 \xi(a+b_0)+\eta b_0\le \xi e(X)+\eta u+LK,\qquad
 L=\frac{(2\xi+\eta)^2}{2(\xi+\eta)} .
\end{equation}
Using just the first construction and $K\le2s$ gives
\eqref{uc:15} with $L=2\xi+\eta/2$.

Combine the node partitions at depth $j$ into $\mathcal A_j$.
Let $A_j$ be the space of vectors constant on its blocks and
$r_j=\dim A_j$. Put
\[
 \begin{aligned}
 a_j&=H(W_{j+1}\bmod A_j\mid\mathcal F_j),\\
 b_j&=\E r_j-H(W_{j+1}\mid\mathcal F_j,W_{j+1}\bmod A_j).
 \end{aligned}
\]
Conditional on $\mathcal F_j$ the node masks are independent and
$A_j$ is the direct sum of the local spaces. Thus $a_j,b_j$ are
the expected sums of $a,b_0$ over the nodes and
$\E r_j=T_j-a_j+b_j$. Write
\[
 A=\frac1d\sum_{j\ge1}a_j,\qquad B=\frac1d\sum_{j\ge1}b_j,
 \qquad C=3c_1 .
\]
By \eqref{uc:2} and \eqref{uc:11}, the expected sum of $K$ over
all nodes at levels $j\ge1$, divided by $d$, is bounded by
$\rho R+\beta\sum_{j\ge1}I_j/d\le\rho R+\beta$. Summing
\eqref{uc:15} and using \eqref{uc:8} gives
\[
 \begin{aligned}
 \xi(A+B)+\eta B
 &\le \xi(Q+U)+\eta U+L(\rho R+\beta)\\
 &\le \xi C+\eta U+
      L\big[\rho\min\{c_2,1+\kappa(C-U)\}+\beta\big].
 \end{aligned}
\]
All the costs are nonnegative, so one can first sum to finite depth.
For $\eta\le\rho L\kappa$ and $C\ge(c_2+1)/2$, the last expression
is maximised on $0\le U\le C$ at $U_*=C-(c_2+1)/2$. Indeed the
two terms in the minimum agree there by \eqref{uc:6}, and the slopes
on the two sides are $\eta$ and $\eta-\rho L\kappa$, respectively.
We conclude that
\begin{equation}\label{uc:16}
       \xi(A+B)+\eta B\le \xi C+\eta U_*+L(\rho c_2+\beta).
\end{equation}

\section{Block sums across several levels}\label{uc:blocks}

The data at each level determine the partition constructed in
Section~\ref{uc:partition}. A block that occurs again several levels
later must have received a single label throughout. We will predict
this label from the sums of earlier blocks. For each possible label
we measure how much the new block sum increases the entropy of a
random subset sum. We charge the increase for the true label and
the shortfall from one bit for each of the other labels.

Fix an integer $w\ge11$ and put $m_0=2^w$. Read the next $w$ bits
together as a label in a set of $m_0$ colours, and write
$Z_j=(W_{j+1},\ldots,W_{j+w})$ for the vector of labels. Thus
\begin{equation}\label{uc:17}
 H(Z_j\mid\mathcal F_j)=wN+d\sum_{t=0}^{w-1}h_{j+t}.
\end{equation}
Each node at depth $j$ has one descendant at depth $j+w$ for each
colour, possibly empty. We call these the terminal nodes for this
step. A block of $\mathcal A_j$ \emph{survives} if the very same set
of slots is a block of $\mathcal A_{j+w}$. Otherwise it
\emph{disappears}. A block split by the labels necessarily disappears.

Give a slot in column $i$ with root $z$ the weight $a_i z$, and
call the sum of the weights in a block its block sum. Let $z_j$
count the blocks of $\mathcal A_j$ with sum zero. Write
\[
 D_{j,w}=\E|\mathcal A_j\setminus\mathcal A_{j+w}|
        =D^0_{j,w}+D^+_{j,w},
\]
where the two terms count in expectation the disappearing blocks
with zero and nonzero sums, respectively.

\subsection{How many blocks disappear}

Given $\mathcal F_{j+w}$, the residues of $W_{j+w+1}$ modulo $A_j$
and $A_{j+w}$ together determine its residue modulo their
intersection. The first residue has conditional entropy at most
$a_j$, since on retaining only $\mathcal F_j$ in the conditioning
the fresh bit has the same law as $W_{j+1}$. The second costs
$a_{j+w}$. Each coset of the intersection contains at most
$2^{\dim(A_j\cap A_{j+w})}$ vectors. Hence
\[
 \E\dim(A_j\cap A_{j+w})\ge T_{j+w}-a_j-a_{j+w}.
\]
The dimension on the left counts the classes of the equivalence
relation generated by both partitions. If one class contains
$\ell$ old and $v$ terminal blocks, there is no loss when
$\ell=v=1$. Otherwise $\ell\le2(\ell-1)+(v-1)$. Thus the number
lost is at most $2r_j+r_{j+w}-3\dim(A_j\cap A_{j+w})$. Substitution
of $\E r_j=T_j-a_j+b_j$ and its terminal counterpart gives
\begin{equation}\label{uc:18}
 D_{j,w}\le 2d(h_j-h_{j+w})+2b_j+a_j+2a_{j+w}+b_{j+w}.
\end{equation}

By nondegeneracy a block of sum zero contained in one true row
must be the whole row. There are at most $N$ such blocks. Given
$\mathcal F_j$ and the true row partition $P$, a block meeting
at least two rows is split by the labels with probability at least
$1-1/m_0$. Consequently
\begin{equation}\label{uc:19}
                 \E z_j\le N+\frac{D^0_{j,w}}{1-1/m_0}.
\end{equation}

\subsection{The entropy of sums of unsplit blocks}

For a labelled list $B$ of vectors over $\C$, let $\mathcal H(B)$
be the entropy of the sum obtained by selecting each entry with an
independent fair bit. Repeated entries have separate bits. Put
\[
      \Delta(v;B)=\mathcal H(B\sqcup\{v\})-\mathcal H(B).
\]
This is the mutual information of the new bit with the enlarged
sum. In particular $0\le\Delta(v;B)\le1$, and adding entries to
$B$ can only decrease the increment, by data processing with
independent additive noise.

Form the list $\mathcal U$ of sums of all blocks of $\mathcal A_j$
on which $W_{j+1}$ is constant. Place sums from distinct nodes in
distinct coordinates of a complex vector space, so that their list
entropies add. We claim that
\begin{equation}\label{uc:20}
                         \E\mathcal H(\mathcal U)\le2b_j.
\end{equation}

We adapt the coupling of Li~\cite[Lemma~2.1]{Li} to a general
distribution on a fibre. Let $T(u)=\sum_{i=1}^n u_i v_i$ for fixed vectors
$v_i$, and suppose a random bit vector $U$ satisfies $T(U)=\tau$
almost surely. Take $V$ uniform on the binary cube and independent
of $U$. The bitwise sum $Z=U+V$ modulo two is independent of $U$,
and
\[
                  I(T(V);Z)\le I(V;Z)=n-H(U).
\]
For $Z=z$ put $I=\{i:z_i=0\}$, and use subscripts on $T$ for
partial sums. On this event $T(V)$ is a translate of $2T_I(U)$.
Since $T_I(U)+T_{I^c}(U)=\tau$, either partial sum determines the
other. Independence of $U$ and $Z$ gives
\[
 \begin{aligned}
 H(T(V)\mid Z=z)&\le H(T_I(U))
      =I(T_I(U);T_{I^c}(U))\\
    &\le I(U_I;U_{I^c})\le n-H(U).
 \end{aligned}
\]
Adding the two bounds gives $H(T(V))\le2(n-H(U))$.

Now give the residue of $W_{j+1}$ modulo $A_j$. It identifies
the split blocks and gives the bits in each block up to a common
flip. For each split block give the bit at its first slot as well.
If there are $c$ split blocks, the resulting message $J$ satisfies
$H(J\mid\mathcal F_j)\le a_j+\E c$. Given $\mathcal F_j,J$, the
remaining $n=r_j-c$ common bits $U$ determine $W_{j+1}$ and
conversely. Their sum weighted by $\mathcal U$ is fixed. Indeed,
in each node the slots with bit one form a union of true rows,
of total weight zero, and the contribution from the split blocks
is known. Apply the preceding bound in this conditional law and
average. Since $J$ is determined by $\mathcal F_j,W_{j+1}$,
\[
 \E\mathcal H(\mathcal U)
 \le 2\bigl(\E r_j-\E c-T_j+H(J\mid\mathcal F_j)\bigr)
 \le 2(\E r_j-T_j+a_j)=2b_j,
\]
as claimed.

\subsection{Scores for the colours}

Within each parent node process the surviving blocks of nonzero sum
in a fixed order of slots, for instance by their first slots. Start
with an empty list $B_c$ for each colour $c$. For the current sum
$v$ assign colour $c$ the score
\[
             t_c=\Delta(v;B_c)+\sum_{a\ne c}(1-\Delta(v;B_a)).
\]
Then append $v$ to the list of its true colour. Write $R_{j,w}$
for the expected sum of the scores of the true colours over all
these blocks and nodes. With $\delta=1/860$ from
Proposition~\ref{uc:dprop} in Section~\ref{uc:density}, we have
\begin{equation}\label{uc:21}
        R_{j,w}\le 2b_{j+w}+2^{-w}D_{j,w}+\delta^{-1}d\,2^{-j}.
\end{equation}

For the first term of the score, the increments telescope in each
list. To bound the resulting sum of list entropies, expose one
further bit $W_{j+w+1}$ and delete from the lists every block it
splits. Each deletion costs at most one bit. What remains is a
sublist of the unsplit blocks at level $j+w$, so its expected
entropy is at most $2b_{j+w}$ by \eqref{uc:20}.

Given $\mathcal F_j,P$, consider a parent block meeting $h\ge2$
true rows. For it to survive and then be deleted, all $h$ labels
must agree and the next bits must differ somewhere. This happens
with probability at most
\[
        2^{-w(h-1)}(1-2^{1-h})\le2^{-w}(1-2^{1-h}).
\]
The last parenthesis is the probability that $W_{j+1}$ already
splits the block, forcing its disappearance. A block in one row is
never split. The expected number of deletions is therefore at most
$2^{-w}D_{j,w}$. The extra bit is used only in this estimate.

For the other terms let $C_c$ be the list of \emph{all} nonzero
block sums at the terminal node of colour $c$ in a given parent.
By monotonicity of $\Delta$ and nonnegativity of the costs, the
contribution for this parent is at most
\[
                   \sum_{c\ne a}\sum_{v\in C_c}
                                (1-\Delta(v;C_a)).
\]
This expression has discarded the parent's partition, the list
of survivors and the order of processing. That allows us to rotate
the rows in one terminal node without any restriction from the
parent.

In fact, fix the row prefixes through depth $j+w$, the shuffle
and the normalized rows. Multiplying all the row multipliers in
node $c$ by one independent uniform $g\in\mu_m$ preserves their
joint law. By the local rule of Sections~\ref{uc:sampling}
and~\ref{uc:partition}, this keeps the partition in $c$ fixed
and multiplies its sums by $g$. For $a\ne c$ it leaves $C_a$
unchanged.

For a fixed $v\ne0$ and list $B$, choose a dissociated
$S\subseteq\mu_m$ of size at least $\delta m$. For any $h\in\mu_m$
the fair subset sum of $hSv$ has entropy $|S|$, and adjoining $B$
cannot decrease it. Adding the elements of $hSv$ successively to
$B$ therefore gives
\[
        |S|\le\mathcal H(B\sqcup hSv)
            \le\mathcal H(B)+\sum_{s\in S}\Delta(hsv;B).
\]
Average over uniform $h$ to obtain
\[
           \E_g(1-\Delta(gv;B))\le\frac{\mathcal H(B)}{\delta m}.
\]
If the two nodes have $n_c,n_a$ rows, then $|C_c|\le kn_c$ and
$\mathcal H(C_a)\le kn_a$. Averaging the common rotation bounds
their ordered contribution by $k^2n_c n_a/(\delta m)$. Over all
parents and distinct colours the expected sum of $n_c n_a$ is
$N(N-1)2^{-j}(1-1/m_0)$, by counting ordered pairs of distinct
rows with the same prefix and different new labels. Since $Nk\le m$,
this proves \eqref{uc:21}.

\section{Encoding the labels and bounding the count}\label{uc:code}

\subsection{A distribution on the possible messages}

Given $\mathcal F_j$, first transmit the $w$ residues of the new
bits modulo $A_j$. Their joint conditional entropy is at most
$w a_j$ since each has conditional entropy $a_j$. For every
block of sum zero send the label of its first slot, at a cost of
$w$ bits per block. Process all nonzero blocks in order of their
first slots, updating the colour lists only for surviving blocks.
For each such block send one of two kinds of symbol,
\[
 \text{survives with colour }c,\qquad
 \text{disappears with first slot of colour }c.
\]
In either case the residues and the first label recover all labels
in the block. Both parties can compute the scores before reading
the symbol, since they need only the earlier surviving blocks and
their colours. Thus the entire message determines $Z_j$.

For the two kinds of symbol use the respective reference weights
\[
           \frac25\,\frac{2^{-w t_c}}{1+1/m_0},
           \qquad \frac{3}{5m_0}.
\]
To see that their total is at most one, put
$y_c=1-\Delta(v;B_c)\in[0,1]$. Then
$t_c=1+\sum_a y_a-2y_c$. The sum $\sum_c 2^{-w t_c}$ is convex
in each variable separately, so a maximum is attained at a vertex
of the cube. With $\ell$ entries equal to one it is
\[
               \ell m_0^{1-\ell}+(m_0-\ell)m_0^{-1-\ell}.
\]
For $\ell=0$ this is one, and for $\ell=1$ it is less than
$1+1/m_0$. For $\ell\ge2$ the first term is at most $2/m_0\le1$
and the second at most $1/m_0$, as required.

In this section put $\alpha=1323/1000$ and $\gamma_0=737/1000$.
The negative logarithms of the two weights are bounded by
$\alpha+w t_c$ and $w+\gamma_0$, respectively. Indeed the integer
comparisons
\[
                 5^{500}<2^{1161},\qquad
                 5^{1000}<3^{1000}2^{737}
\]
give $\log(5/2)<1.322$ and $\log(5/3)<0.737$. Also
$\log(1+2^{-w})\le2^{-11}/\ln 2<0.001$. For these and the
remaining logarithmic estimates one can use
\[
 \frac{69}{100}<s_4:=2\sum_{i=0}^3\frac{3^{-2i-1}}{2i+1}
 <\ln 2\le s_4+\frac{2\cdot3^{-9}}{9(1-3^{-2})}<\frac{25}{36},
\]
by the series for $2\operatorname{arctanh}(1/3)$.

At every step the expected negative logarithm bounds the conditional
entropy of the symbol. Indeed normalizing the weights only lowers
this cost, and the assertion follows from nonnegativity of relative
entropy. By the chain rule the right side of \eqref{uc:17} is at most
\[
  w a_j+w\E z_j+\alpha\E(r_j-z_j)
                +(w+\gamma_0-\alpha)D^+_{j,w}+wR_{j,w}.
\]
Use $\E r_j=T_j-a_j+b_j$ and \eqref{uc:19}. The coefficient of
$D^0_{j,w}$ can be bounded by the same one as that of $D^+_{j,w}$,
since
\[
 \frac{w-\alpha}{1-2^{-w}}
 =w-\alpha+\frac{w-\alpha}{2^w-1}\le w+\gamma_0-\alpha.
\]
Here $w/(2^w-1)$ decreases for integers $w\ge1$, and
$11/(2^{11}-1)<\gamma_0$. Subtracting $wN$ gives
\begin{equation}\label{uc:22}
 d\sum_{t=0}^{w-1} h_{j+t}
 \le (w-\alpha)a_j+\alpha b_j+\alpha d h_j
                        +(w+\gamma_0-\alpha)D_{j,w}+wR_{j,w}.
\end{equation}

\subsection{Summing over the levels}

Write $H_*=\sum_{j\ge11}h_j$ and $\eps=2^{-w}$. The series
converges since $d h_j=I(P;W_{j+1}\mid\mathcal F_j)$ and the sum
of these mutual informations is at most $H(P)$. As $h_i\le1$,
\[
 \sum_{j\ge11}\sum_{t=0}^{w-1}h_{j+t}
 =wH_*-\sum_{t=0}^{w-1}\sum_{i=11}^{10+t}h_i
 \ge wH_*-\frac{w(w-1)}2.
\]
Recall that $A,B$ sum $a_j/d,b_j/d$ over \emph{all} $j\ge1$.
In \eqref{uc:18} the sum of the differences $h_j-h_{j+w}$ is
at most $w$, and in \eqref{uc:21} the rotation term contributes
$\delta^{-1}\sum_{j\ge11}2^{-j}=860/1024=215/256$ after division
by $d$. It follows that
\[
 \begin{aligned}
 d^{-1}\sum_{j\ge11}D_{j,w}&\le2w+3(A+B),\\
 d^{-1}\sum_{j\ge11}R_{j,w}&\le2B+\eps[2w+3(A+B)]+215/256.
 \end{aligned}
\]
Set $p=w+\gamma_0-\alpha+w\eps$. Inserting these bounds into
\eqref{uc:22} and summing yields
\[
 \begin{aligned}
 (w-\alpha)H_*
 &\le (w-\alpha)A+(\alpha+2w)B+3p(A+B)\\
 &\qquad +2wp+\frac{215w}{256}+\frac{w(w-1)}2.
 \end{aligned}
\]
The coefficients of $A+B$ and $B$ after regrouping are $w\xi$
and $w\eta$, where
\[
          \xi=4+3\eps+\frac{3\gamma_0-4\alpha}{w},
          \qquad \eta=1+\frac{2\alpha}{w}.
\]
Use these fixed weights in the partition rule of
Section~\ref{uc:partition} from the outset. With
$L=(2\xi+\eta)^2/(2(\xi+\eta))$, whenever the conditions of
\eqref{uc:16} hold we obtain
\begin{equation}\label{uc:23}
 \begin{aligned}
 H_* \le H_{\rm bd}:=\frac{w}{w-\alpha}\bigg[&
       \xi C+\eta U_*+L(\rho c_2+\beta)\\
       &+\Big(\frac52+2\eps\Big)w
       +2(\gamma_0-\alpha)+\frac{215}{256}-\frac12\bigg].
 \end{aligned}
\end{equation}

\subsection{The explicit bound}

Return to the $M$ normalized solutions in Section~\ref{uc:sampling}.
Use $\sum_{j\ge0}h_j\le11+H_{\rm bd}$ in \eqref{uc:1}, bound
$\binom{m+N-1}{N}\le(m+N)^N/N!$ and divide by $Nk$. This gives
\[
 \begin{aligned}
 \frac1k\log\frac{M}{k!}
 \le{}&11+H_{\rm bd}+\log(m+N)
         -\Big(1-\frac1k\Big)\frac{\log(N!)}N\\
      &-\frac{\log m}{k}-\frac{\log(k!)}k.
 \end{aligned}
\]
Here $H_{\rm bd}$ is independent of $N,m$. Apply
$n!\ge(n/\ee)^n$ for $n=N,k$ and let $N\to\infty$ with
$m=m_1\ceil{kN/m_1}$, so $m/N\to k$. The terms in $\log N$
cancel, leaving
\[
 \begin{aligned}
 \frac1k\log\frac{M}{k!}
 &\le 11+H_{\rm bd}+2\log\ee+\log(1+1/k)
                              -\frac{\log k+\log\ee}{k}\\
 &< \frac{139}{10}+H_{\rm bd}.
 \end{aligned}
\]
Indeed $\log(1+1/k)\le(\log\ee)/k$ and
$11+2/\ln 2<139/10$.

For clarity, the remaining calculation uses only rational numbers.
Take $c_1=c_2=10$, $\lambda_0=9/4$, $\beta=4$ and $w=13$. Then
\[
 C=30,\qquad \kappa=\frac{18}{11},\qquad
 U_*=\frac{49}{2},\qquad \rho c_2+\beta=\frac{869}{26},
 \qquad \eps=\frac1{8192}.
\]
The formulas above give
\[
       \xi=\frac{3853687}{1024000},\qquad
       \eta=\frac{7823}{6500},\qquad
       L=\frac{3376619039994489}{440090959360000}.
\]
In particular $C\ge(c_2+1)/2$ and $\eta<2<\rho L\kappa$,
as needed in \eqref{uc:16}. The second line inside the brackets
in \eqref{uc:23} is $16215561/512000$. Substitution gives
\[
 \frac{139}{10}+H_{\rm bd}
       =\frac{5068787660682591177}{10277884264893440}
       <\frac{493175}{1000}<494,
\]
where the last comparisons follow by cross multiplication.

For any fixed coefficient vector, the argument applies to every
nonempty finite family of its normalized nondegenerate solutions.
Indeed all coordinates of such a family lie in $\mu_{m_1}$ for
the least common multiple $m_1$ of their orders, and
$\mu_{m_1}\subseteq\mu_m$ for every $N$ used above. If the full
solution set had more than $k!\,2^{494k}$ elements we could select
a finite family exceeding this bound, a contradiction. Taking the
supremum over the coefficients gives $M(k)\le k!\,2^{494k}$.
This proves Theorem~\ref{thm:complex} and the upper bound in
Theorem~\ref{thm:constants}, using the density estimate proved next.

\subsection{Dependence on the entropy estimates}\label{uc:alternative}

The choice $c_1=c_2=10$ in \eqref{uc:3} is the only numerical input
from the entropy theorem used in the bound $2^{494}$. We record
how a change of this input affects the result. Keep $\lambda_0=9/4$
and $\beta=4$, and choose $\xi,\eta$ for each $w$ as above.
The following entries follow by rational substitution in
\eqref{uc:23}. Each choice satisfies
$C\ge(c_2+1)/2$ and $\eta\le\rho L\kappa$.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$c_1$ & $c_2$ & $w$ & Upper bound for $13.9+H_{\rm bd}$
 & Exponent of $2$\\
\midrule
$11$   & $11$    & $14$ & $534.187$ & $535$\\
$10$   & $10$    & $13$ & $493.175$ & $494$\\
$6.29$ & $7.793$ & $12$ & $377.120$ & $378$\\
$4.87$ & $5.216$ & $11$ & $289.341$ & $290$\\
\bottomrule
\end{tabular}
\end{center}
The first two rows use \cite[Theorem~1.8]{GGMT} and
\cite[Theorem~4]{Liao}, respectively.
The last two are implications of the entropy estimates reported in
\cite[Corollaries~4.17 and~A.5]{SongYue} and
\cite[Theorem~1.1, parts 3 and 4]{Uyar}. The factor of two in
$f_V$ matters here. For instance, the latter estimates give
$c_1=4.87>2\cdot2.4347052$ and $c_2=5.216>5.2156652$. With these
inputs, \eqref{uc:23} gives
\[
 \frac{139}{10}+H_{\rm bd}
    =\frac{65100642669818810493}{224996839649920000}<289.341 .
\]
This would give $C_{\rm opt}\le2^{290}$. Theorem~\ref{thm:constants}
uses only the second row. The separate computational certificates
for the last row are not part of the Lean verification here.

\section{An explicit density for dissociated sets}\label{uc:density}

A family is \emph{dissociated} if its subset sums are all distinct.
Equivalently, the only relation among its members with coefficients
in $\{-1,0,1\}$ is the trivial one. We now prove the estimate used
in \eqref{uc:21}. Throughout this section $\ln$ denotes the natural
logarithm.

\begin{proposition}\label{uc:dprop}
For every integer $m\ge1$ there is a dissociated set
$S\subseteq\mu_m$ with $|S|\ge m/860$.
\end{proposition}

Put $P_0=2^{22}$. For a squarefree order $n$ with all prime factors
above $P_0$, we shall bound the number of representations of any one
subset sum using a basis of the lattice of integer relations. This
will give a dissociated set of size at least $n/20$. We then use a
basis of $\K m$ over $\K n$ to transfer this set to $\mu_m$, losing
a factor of less than $43$ in density.

\subsection{Two estimates for primes}

For integers $x\ge2$ put
\[
  \vartheta(x)=\sum_{p\le x}\ln p,\qquad
  A(x)=\sum_{p\le x}\frac{\ln p}{p},
\]
where $p$ runs over primes. Every prime in $(a,2a]$ divides
$\binom{2a}{a}\le 2^{2a}$ for integers $a\ge1$. Summing
$\vartheta(2a)-\vartheta(a)\le2a\ln2$ over powers of two up to
$2^{j-1}$ gives $\vartheta(2^j)\le 2^{j+1}\ln2$. Choosing the least
$2^j\ge x$ gives $\vartheta(x)\le4x\ln2$. Also
\[
  \sum_{h\ge2}\frac{\ln h}{h(h-1)}
   =\sum_{j\ge1}\frac{\ln(1+1/j)}{j}
   \le\sum_{j\ge1}\frac1{j^2}\le2,
\]
since $\ln h=\sum_{j<h}\ln(1+1/j)$ and the inner sum over $h>j$
telescopes. Counting the multiples of each prime power gives
\[
 x A(x)-\vartheta(x)
 \le \sum_{p\le x}\floor{x/p}\ln p
 \le \ln(x!)\le x\sum_{p\le x}\frac{\ln p}{p-1}.
\]
Using $x\ln x-x\le\ln(x!)\le x\ln x$ we obtain
\begin{equation}\label{uc:dprimes}
               \ln x-3\le A(x)\le\ln x+4\ln2.
\end{equation}

\subsection{A basis of the relation lattice}

We use $[\K r:\Q]=\varphi(r)$, where $\K r=\Q(\mu_r)$. To recall
the degree argument, let $f$ be the minimal polynomial of $\zeta_r$
and write $X^r-1=fg$ with $f,g$ monic in $\Z[X]$. If $\alpha$ is a
root of $f$ and $\ell$ is a prime not dividing $r$, then $\alpha^\ell$
must also be a root of $f$. Otherwise $f$ divides $g(X^\ell)$, so
modulo $\ell$ the reduction of $f$ divides the reduction of $g(X)^\ell$.
This would give a repeated factor of $X^r-1$ modulo $\ell$, which
its derivative excludes. Iterating shows that $f$ contains all
primitive $r$th roots, and every conjugate of $\zeta_r$ has order
$r$. This proves the formula.

Let $\calP$ be a finite set of primes above $P_0$, ordered increasingly,
and let $n=\prod_{p\in\calP}p$. The case $n=1$ follows by taking
$\{1\}$, so suppose $\calP$ is nonempty. Index $\mu_n$ by the products
$\prod_{p\in\calP}\zeta_p^{i_p}$ with $0\le i_p<p$. The orders are
coprime, so this indexing is bijective. Let $T:\Z^n\to\C$ send each
coordinate vector to its root, and put $\Lambda=\ker T$.

On each axis $p$, replace the last coordinate vector of $\Z^p$ by
$\mathbf1_p=(1,\ldots,1)$. The resulting basis is unimodular. Take
the tensor product of these bases. Each tensor with a factor
$\mathbf1_p$ maps to zero under $T$, since $\sum_{i=0}^{p-1}\zeta_p^i=0$.
The other $\prod_{p\in\calP}(p-1)=\varphi(n)$ tensors have images
spanning $\K n$ over $\Q$, as the roots span that field. Hence these
images are independent, and the tensors with at least one factor
$\mathbf1_p$ form an integer basis of $\Lambda$.

Group the basis by the first axis $p$ carrying $\mathbf1_p$. Within
this group change every later axis back to its standard basis, a
unimodular change within the group. Each earlier axis $q$ uses its
first $q-1$ coordinate vectors. Thus the group has size
\begin{equation}\label{uc:dsize}
                 \frac np\prod_{\substack{q\in\calP\\q<p}}(1-1/q).
\end{equation}
Order the groups by increasing $p$ and the vectors within each group
lexicographically by their coordinate indices.

\subsection{The orthogonalized lengths}

Apply Gram--Schmidt in this order, with the usual Euclidean inner
product. The preceding groups span the sum of the tensor spaces
having a factor in $\R\mathbf1_q$ on some axis $q<p$, as one sees
by expanding in the original tensor basis. In the orthogonal
complement each such axis is restricted to $\mathbf1_q^\perp$ and
the other axes are unrestricted. Projecting the group at $p$ onto
this complement replaces $e_i$ on axis $q<p$ by $e_i-\mathbf1_q/q$.
The first $a$ projected vectors on that axis have Gram matrix
$I_a-\mathbf1_a\mathbf1_a^{\mathsf T}/q$ of determinant $1-a/q$.
Taking the ratio of successive determinants gives squared length
$(q-a)/(q-a+1)$ for the $a$th orthogonalized vector.

In lexicographic order the tensor products of the orthogonalized
factors are the orthogonalized tensors. Indeed, they are mutually
orthogonal and the tensor product of the triangular basis changes
is triangular with diagonal entries one. Thus a vector chosen
uniformly from the group at $p$ has orthogonalized length distributed as
\[
    \sqrt p\prod_{\substack{q\in\calP\\q<p}}
                 \sqrt{\frac{r_q}{r_q+1}},
\]
where the $r_q$ are independent and uniform on $\{1,\ldots,q-1\}$.
The later axes only repeat the same lengths.

Write $\lambda_1,\ldots,\lambda_r$ for all the lengths and put
$H_a=\sum_{i=1}^a1/i$. By \eqref{uc:dsize}, the bound
$\sqrt{1+x}\le1+x/2$ for $x\ge0$, and $H_{q-1}\le1+\ln q$,
\begin{align*}
 \frac1n\sum_{i=1}^r\frac1{\lambda_i}
 &\le\sum_{p\in\calP}\frac1{p\sqrt p}
       \prod_{\substack{q\in\calP\\q<p}}
             \left(1-\frac1q+\frac{H_{q-1}}{2q}\right)\\
 &\le\sum_{p\in\calP}\frac1{p\sqrt p}
     \exp\left(\sum_{\substack{q\in\calP\\q<p}}
                        \frac{\ln q-1}{2q}\right).
\end{align*}
Put $D_p=\sum_{q\in\calP,\,q<p}1/(2q)$. The exponent is at most
\[
 \tfrac12\big(A(p)-A(P_0)\big)-D_p
 \le\tfrac12\ln(p/P_0)+3-D_p
\]
by \eqref{uc:dprimes} and $\ln2<3/4$. The negative term here uses
only the primes actually present. Since $1-e^{-1/(2p)}\ge1/(4p)$,
the differences $e^{-D_p}-e^{-D_p-1/(2p)}$ telescope along $\calP$,
giving
\begin{equation}\label{uc:dlengths}
 \frac1n\sum_{i=1}^r\frac1{\lambda_i}
 \le\frac{e^3}{\sqrt{P_0}}\sum_{p\in\calP}\frac{e^{-D_p}}p
 \le\frac{4e^3}{\sqrt{P_0}}.
\end{equation}

\subsection{Counting distinct subset sums}

For $\lambda>0$ and $u\in\R$ we have
\[
       \sum_{a\in\Z} e^{-\pi\lambda^2(a+u)^2/4}\le1+2/\lambda.
\]
Indeed, the number of integers in each superlevel interval of the
Gaussian is at most its length plus one. Integrating in the level from
zero to one gives the bound, since the Gaussian integral is $2/\lambda$.
Let $b_1,\ldots,b_r$ denote our ordered basis. In the $i$th
orthogonalized unit direction the coordinate of $x+\sum_j t_j b_j$
is $\lambda_i(t_i+u_i)$, where $u_i$ depends only on $x$ and
$t_{i+1},\ldots,t_r$. Dropping the squared norm perpendicular to the
span and summing over $t_1,\ldots,t_r\in\Z$ in that order gives
\[
   \sum_{y\in x+\Lambda}e^{-\pi\norm{y}^2/4}
         \le\prod_{i=1}^r(1+2/\lambda_i).
\]

In any nonempty fibre of $T$ on $\{0,1\}^n$, fix a vector $z_0$.
Each $z$ in the fibre gives a vector $z-\tfrac12\mathbf1_n$ of
squared norm $n/4$ in $z_0-\tfrac12\mathbf1_n+\Lambda$. The fibre
therefore has size at most
\[
 e^{\pi n/16}\prod_{i=1}^r(1+2/\lambda_i)
 \le\exp\left(n\left(\frac\pi{16}+\frac{8e^3}{\sqrt{P_0}}\right)\right)
\]
by \eqref{uc:dlengths}. Consequently the number $B$ of distinct
subset sums satisfies
\begin{equation}\label{uc:dsums}
 \frac{\ln B}n\ge\ln2-\frac\pi{16}-\frac{8e^3}{2048}
 >\frac{69}{100}-\frac{11}{56}-\frac{(11/4)^3}{256}>\frac25.
\end{equation}
For the numerical comparisons, the first two terms of
$\ln2=2\sum_{j\ge0}3^{-2j-1}/(2j+1)$ sum to $56/81$ and the
remaining terms sum to at most $1/540$, so $0.69<\ln2<0.7$.
The exponential series gives $e\le\sum_{j=0}^4 1/j!+1/100<11/4$
and $e^3>\sum_{j=0}^8 3^j/j!>20$. Polynomial division gives
$22/7-\pi=\int_0^1 x^4(1-x)^4/(1+x^2)\,dx>0$.

Let $s$ be the largest size of a dissociated subset of $\mu_n$.
Every subset sum admits a representation by nonnegative integer
coefficients of total at most $n$ and with dissociated support.
Indeed, start with its binary representation. If the support admits
a nontrivial signed relation, orient it so that its coefficient sum
is nonpositive. At least one coefficient of the relation is negative.
Add the largest integer multiple of the relation that keeps all
coefficients nonnegative. This removes at least one index from the
support and never increases the total, so the process terminates.
For a given support of size $u$ there are $\binom nu$ positive
coefficient lists of total at most $n$, by taking their successive
partial sums in a fixed order. Thus, setting $t=s/n\in(0,1]$, we get
\[
 B\le\sum_{u=0}^s\binom nu^2
  \le\left(\sum_{u=0}^s\binom nu\right)^2
  \le t^{-2s}(1+t)^{2n}\le(en/s)^{2s}.
\]
If $s\le n/20$, monotonicity of $t\ln(e/t)$ on $(0,1]$ would give
$\ln B/n\le(1+\ln20)/10<2/5$, contradicting \eqref{uc:dsums}.

\subsection{Restoring the small primes and prime powers}

To bound the loss at small primes, write
\[
    L=\prod_{p\le P_0}(1-1/p)^{-1}
      =\sum_{h:\ p\mid h\,\Rightarrow\,p\le P_0}\frac1h,
\]
where the sum runs over positive integers having all prime factors
at most $P_0$. Give such an integer $h$ probability $1/(Lh)$ and
let $Z$ denote the resulting random integer. For $p\le P_0$ the
probability that $p^a\mid Z$ is $p^{-a}$, by writing $h=p^a h'$.
Hence \eqref{uc:dprimes} and the series estimate preceding it give
\[
 \E\ln Z=\sum_{p\le P_0}\frac{\ln p}{p-1}
    \le A(P_0)+2\le26\ln2+2<20.2.
\]
On the other hand, for $t\ge0$,
$\Prob(\ln Z\le t)\le L^{-1}\sum_{h\le e^t}1/h\le(1+t)/L$.
Integrating the lower bound on the tail yields
\[
  \E\ln Z\ge\int_0^{L-1}\left(1-\frac{1+t}{L}\right)dt
           =\frac{(L-1)^2}{2L}>\frac L2-1.
\]
It follows that $L<2(20.2+1)<43$.

\begin{proof}[Proof of Proposition~\ref{uc:dprop}]
For any $m\ge1$ let $n=\prod_{p\mid m,\,p>P_0}p$. Choose a
dissociated $S_0\subseteq\mu_n$ with $|S_0|\ge n/20$, taking
$S_0=\{1\}$ if $n=1$. Since $\mu_m$ spans $\K m$ over $\Q$, it
contains a basis $H$ of $\K m$ over $\K n$. The sets $hS_0$ for
$h\in H$ are disjoint, since an overlap would make two basis elements
proportional over $\K n$. In any signed relation on their union,
collecting the coefficients of each $h$ gives a relation over $\K n$.
All these coefficients vanish by independence of $H$, and each
individual relation is trivial by dissociation of $S_0$. Thus
$S=\bigcup_{h\in H}hS_0$ is dissociated and
\[
  |S|\ge\frac n{20}\frac{\varphi(m)}{\varphi(n)}
    =\frac m{20}\prod_{\substack{p\mid m\\p\le P_0}}(1-1/p)
    \ge\frac m{20L}>\frac m{860}.
\]
\end{proof}

\division{V}{Lower bounds for fixed coefficients}

\section{A lower bound along one sequence of integers}\label{seq:section}

We return to natural logarithms. We first prescribe the frequency
of each coefficient in a finite list. The quantity
$M(a_1,\ldots,a_k)$ counts the solutions for a single such list
in the given order.

\begin{theorem}\label{seq:periodic}
For every $0<c<2e^\gamma$ there exists $t_0=t_0(c)$ with the
following property. Fix $t\ge t_0$ and pairwise distinct positive
integers $b_1,\ldots,b_t$ with $b_1=1$. For each $k$ let
$a^{(k)}\in\{b_1,\ldots,b_t\}^k$ be any vector in which each $b_i$
occurs $k/t+o(k)$ times. Then
\begin{equation}\label{seq:finite}
 \liminf_{k\to\infty}
 \left(\frac{M(a^{(k)}_1,\ldots,a^{(k)}_k)}{k!}\right)^{1/k}>c .
\end{equation}
In particular one may take the successive prefixes of the periodic
sequence obtained by repeating $1,\ldots,t$.
\end{theorem}

The threshold for the length may depend on the chosen integers and
on the errors in their frequencies. To reach $2e^\gamma$ along one
infinite sequence we will also control the intermediate lengths
as we introduce each new integer.

\subsection{The number of possible sums}

Put $a_*=e^{-\gamma}/2$. The reciprocal of this constant enters
through the number of distinct sums in a cyclotomic field.

\begin{lemma}\label{seq:values}
Fix $L\ge1$ and put $m=\prod_{p\le Y}p$, with the product over
primes. Let $N$ be the number of distinct values of
$\sum_{\zeta\in\mu_m}u_\zeta\zeta$ with $u_\zeta\in\Z$ and
$|u_\zeta|\le L$. Then
\[
             \limsup_{Y\to\infty}\frac{\log N}{m}\le a_* .
\]
\end{lemma}

\begin{proof}
Write $d=\varphi(m)$. Express each root as a product of one root
from each $\mu_p$. On the $p$th factor express the last power
of $\zeta_p$ as the negative sum of the first $p-1$ powers,
starting at $1$. The products of the retained powers span
$\K m$ and form a basis since there are $d$ of them. Thus the
integer coordinates of a sum are $Au$, where
\[
        A=\bigotimes_{p\le Y}[\,I_{p-1}\mid-\mathbf1\,],
           \qquad G=AA^{\mathsf T}.
\]
Each factor of $G$ is $I_{p-1}+\mathbf1\mathbf1^{\mathsf T}$
with eigenvalues $p$ once and $1$ with multiplicity $p-2$.
The tensor products of eigenvectors give
\[
        G\succeq I_d,\qquad
        \log\det G=d\sum_{p\le Y}\frac{\log p}{p-1}.
\]
The rows of $G^{-1/2}A$ are orthonormal, so
$\norm{G^{-1/2}Au}\le L\sqrt m$. Centre a unit cube
at each of the $N$ distinct integer vectors $Au$ and apply
$G^{-1/2}$ to all the cubes. Their interiors are disjoint, each
has volume $(\det G)^{-1/2}$, and all lie in the ball of radius
$L\sqrt m+\sqrt d/2$, since $G^{-1/2}$ is a contraction.
The unit ball in $\R^d$ has volume at most $(2\pi e/d)^{d/2}$,
as follows by integrating the standard Gaussian density on the
ball of radius $\sqrt d$. Hence
\[
 \log N\le \frac d2\sum_{p\le Y}\frac{\log p}{p-1}
       +\frac d2\log\left(2\pi e
                 \left(L\sqrt{m/d}+\tfrac12\right)^2\right).
\]
By Mertens' estimates~\cite{MV}, $d/m\sim e^{-\gamma}/\log Y$
and $\sum_{p\le Y}(\log p)/p=\log Y+O(1)$. Replacing $p$ by
$p-1$ in the denominator adds a bounded quantity. For fixed $L$
the second term in the display is $o(m)$, proving the lemma.
\end{proof}

\subsection{Rows with a common sum}

For now take any $t\ge1$ and positive integers $b_i$ with $b_1=1$.
A row $R$ is a finite multiset of pairs $(i,\zeta)$ with
$1\le i\le t$ and $\zeta\in\muu$. The pair contributes $b_i\zeta$
to the sum of the row. Call a row admissible if it has no nonempty
vanishing subsum. Write $n_i(R)$ for the number of entries of
type $i$, $n(R)=(n_i(R))_{i=1}^t$ and $|R|=\sum_i n_i(R)$.
For multiplicities $\nu_R(i,\zeta)$ and positive numbers $\lambda_i$
put
\[
    w(R)=\prod_{i,\zeta}\frac1{\nu_R(i,\zeta)!},\qquad
    w_\lambda(R)=w(R)\prod_i\lambda_i^{n_i(R)} .
\]
A family counts each multiset once. If the positions of every
type are prescribed, the number of arrangements of $R$ is
$w(R)\prod_i n_i(R)!$.

\begin{lemma}\label{seq:transfer}
Suppose a finite family of admissible rows with a common nonzero
sum has total $w_\lambda$ greater than one. Then there is a finite
family of admissible rows of sum $1$, all with the same vector of
type counts, whose total $w_\lambda$ is greater than one.
\end{lemma}

\begin{proof}
Among all such families with arbitrary common nonzero sum, choose
$\mathcal R$ minimizing the maximum row length. Write $\beta$ for
its common sum. The only subsums common to every row are $0$ and
$\beta$. Indeed, for any other common subsum $\eta$, split each
row into two nonempty parts $R_1,R_2$ with sums $\eta,\beta-\eta$,
respectively. The pair determines the original row, and the
factorials give $w_\lambda(R)\le w_\lambda(R_1)w_\lambda(R_2)$.
The two families of parts, each counted without duplication, thus
have total weights whose product exceeds one. Both have smaller
maximum length, a contradiction.

Take $E=\K M$ containing all the roots in $\mathcal R$ and $\mu_6$.
Expand the terms $b_i\zeta$ of one row as $b_i$ copies of $\zeta$
of type $1$, and delete vanishing subsums until an admissible row
$H$ remains. It has sum $\beta\ne0$. Mark one occurrence $\alpha$
in $H$.

For an arbitrarily large prime $P\nmid M$, put
$a_j=-\zeta_P^j$ for $1\le j<P$. These roots sum to $1$ and
form a basis of $E(\mu_P)$ over $E$ since the degree is $P-1$.
Take $P-1$ rows from $\mathcal R$, using every member once in
a prescribed order in the first $|\mathcal R|$ places and choosing
the rest freely. Multiply the roots of row $j$ by $a_j$ and take
the multiset union $U$. Its sum is $\beta$. If a subsum
$\sum_j a_j s_j$ belongs to $E$, say it equals $s$, then
$\sum_j a_j(s_j-s)=0$, so all $s_j=s$. The prescribed rows force
$s\in\{0,\beta\}$. Admissibility of the original rows forces the
selection to be empty in the first case and full in the second.

Adjoin to $U$ the negatives of the entries of $H$ other than the
marked occurrence, all of type $1$. The sum is now $\alpha$.
In a vanishing subsum the contribution from $U$ belongs to $E$.
An empty selection there forces the entire selection to be empty.
A full selection would require a proper part of $H$ to have sum
$\beta$, contradicting admissibility of its complement. Divide
all the roots by $\alpha$ to obtain an admissible row of sum $1$.

Before this last division the sets $a_j E^\times$ are pairwise
disjoint and disjoint from $E^\times$, by independence and
$\sum_j a_j=1$ with $P>2$. Thus all choices can be recovered
and the factorial weights multiply across the rows and the added
terms. The total weight is
\[
       C_0\left(\sum_{R\in\mathcal R}w_\lambda(R)\right)^{
                      P-1-|\mathcal R|},
\]
where $C_0>0$ depends only on the prescribed rows, the added terms
and $\lambda$. Each type count is $O(P)$, giving $O(P^t)$ possible
vectors. For large $P$ at least one vector has total weight greater
than one.
\end{proof}

\subsection{Choosing the weights}

Return to pairwise distinct positive integers $b_i$ with $b_1=1$.
Fix $0<c<2e^\gamma$ and choose $a_*<x<1/c$. We will show that
for all sufficiently large $t$, depending only on $c$ and this
choice of $x$, the following holds for every $\lambda_i>0$ with
\begin{equation}\label{seq:geometric}
                  \left(\prod_i\lambda_i\right)^{1/t}=\frac1{tc}.
\end{equation}
There is a finite family of admissible rows of sum $1$ with a
common vector of type counts and total $w_\lambda$ greater than
one. By Lemma~\ref{seq:transfer} it suffices to find a family of
some common nonzero sum, allowing the counts to vary.

If $\lambda_i\ge1$ for some $i$, the two rows with roots
$\{1\}$ and $\{-\zeta_3,-\zeta_3^2\}$, all of type $i$, have
sum $b_i$ and total weight $\lambda_i+\lambda_i^2>1$. Suppose
then that all $\lambda_i<1$. First choose an integer $D\ge3$
large enough that $x-x/D>a_*$. With $P_D=\prod_{p\le D}p$ choose
$0<\delta<1$ small enough that
\begin{equation}\label{seq:gap}
      x(1-\delta/2)-x/D-\delta\sum_{d=2}^{D-1}(P_Dx)^{d-1}>a_* .
\end{equation}
For all sufficiently large $t$ we have
$\sum_i\min(\lambda_i,\delta)\ge x$. Otherwise fewer than
$x/\delta$ terms were reduced, each by a factor at least $\delta$
in the ratio of new to old. By the arithmetic and geometric mean
inequality and \eqref{seq:geometric},
\[
 \sum_i\min(\lambda_i,\delta)
   \ge t\left(\prod_i\min(\lambda_i,\delta)\right)^{1/t}
   \ge c^{-1}\delta^{x/(\delta t)}>x
\]
for large $t$. Choose $0<\mu_i\le\min(\lambda_i,\delta)$ with
$\sum_i\mu_i=x$, by scaling the truncated weights together.
This is the only lower threshold on $t$ in the argument, and we
may take it to be at least two.

Suppose that for every nonzero target $\beta$, every finite family of
admissible rows of sum $\beta$ has total $w_\lambda$ at most one.
The same holds for $w_\mu$.
Take $m=\prod_{p\le Y}p$ and consider all subsets of
$\{1,\ldots,t\}\times\mu_m$, using each pair at most once.
Their total weight $Z$ satisfies
\[
      \log Z=m\sum_i\log(1+\mu_i)
          \ge m\sum_i(\mu_i-\mu_i^2/2)\ge mx(1-\delta/2).
\]
Write $Z_0$ for the total weight of admissible subsets, including
the empty set. Let $\mathcal T$ be the collection of all nonempty
subsets with sum zero that are minimal under inclusion. From each
subset remove members of $\mathcal T$ in a fixed order until the
remainder is admissible. The removed blocks are disjoint and hence
distinct. Their collection and the remainder determine the input,
and the weights multiply. Allowing arbitrary collections of blocks
therefore gives
\[
             Z\le Z_0\prod_{T\in\mathcal T}(1+w_\mu(T)).
\]

Fix a pair $v=(i,\zeta)$. Deleting $v$ from each $T$ containing it
gives distinct admissible rows of sum $-b_i\zeta$. Our supposition
implies $\sum_{T\ni v}w_\mu(T)\le\mu_i$. Summing over $v$, we get
\[
             \sum_{\substack{T\in\mathcal T\\|T|\ge D}}w_\mu(T)
                       \le mx/D .
\]
For a block of size $2\le d<D$ and a prime $p\mid m$ with $p>D$,
collect its terms by their $\mu_p$ component. The only relation
over $\K{m/p}$ among the $p$ powers of $\zeta_p$ is a multiple
of their sum. The coefficients of those powers are therefore
all equal. At least one is zero because its class is empty, so
all vanish. Minimality forces a single occupied class. Applying
this at every such $p$ shows that all ratios of roots in the
block belong to $\mu_{P_D}$.

List each block in a fixed order. There are at most $mP_D^{d-1}$
lists of roots. For each list, once the first $d-1$ types are
given, the vanishing equation specifies the last coefficient.
Distinctness of the $b_i$ leaves at most one last type, of weight
at most $\delta$. Summing the weights of the other types gives
at most $x^{d-1}$ per list. Thus
\[
 \frac{\log Z_0}{m}\ge x(1-\delta/2)-x/D
                  -\delta\sum_{d=2}^{D-1}(P_Dx)^{d-1}.
\]
By \eqref{seq:gap} this exceeds $a_*$ by a fixed positive amount.
Yet each admissible sum has weight at most one, including zero
since only the empty set contributes. At any root the combined
integer coefficient is at most $L=\sum_i b_i$, fixed as
$Y\to\infty$. Lemma~\ref{seq:values} gives
$\limsup_{Y\to\infty}m^{-1}\log Z_0\le a_*$, a contradiction.
This proves the assertion following \eqref{seq:geometric}.

\subsection{Balancing the type counts}

Index by $j$ the nonempty finite families of admissible rows of
sum $1$ in which the type counts have a common vector $n_j$.
Let $W_j$ be the sum of $w$ in family $j$ and put
\[
 g_j=\log W_j-|n_j|\log(tc),\qquad |n_j|=\sum_i(n_j)_i,\qquad
 H=\{u\in\R^t:\textstyle\sum_i u_i=0\}.
\]
For $u\in H$ the weights $\lambda_i=e^{u_i}/(tc)$ satisfy
\eqref{seq:geometric}. The logarithm of the total $w_\lambda$
in family $j$ is $g_j+u\cdot n_j$, which is positive for some
$j$ by the preceding assertion. We use these inequalities to choose
a fixed finite list of families whose combined counts are equal
in all coordinates.

First we reduce to finitely many indices. Take a prime $P$ with
$s=P-1>\sum_i(b_i-1)$. For each $i$ form a family consisting
of the single row with the $s$ roots $-\zeta_P^l$, $1\le l<P$,
of type $i$, and $b_i-1$ copies of $-1$ of type $1$. The row
has sum $1$. The first $s$ roots form a rational basis of $\K P$
and sum to $1$. A rational subsum of them must therefore use
equal coefficients, so it can only be the empty or full sum.
A zero subsum of the row would require such a subsum equal to
$j'/b_i$ with $0\le j'<b_i$, forcing the empty choice throughout.
The vectors
\[
           v_i=s\mathbf e_i+(b_i-1)\mathbf e_1
\]
are linearly independent, where the $\mathbf e_i$ are the standard
basis vectors. With $\eta=s^{-1}\sum_i(b_i-1)<1$ they satisfy
\[
              (1-\eta)v_1+\sum_{i=2}^t v_i=s\mathbf1 .
\]
For any nonzero $u\in H$ it follows that $\max_i u\cdot v_i>0$,
since otherwise every dot product would vanish. By compactness
this maximum is bounded below by a positive constant on the unit
sphere in $H$. The maximum of the affine functions for these
$t$ families therefore tends to infinity with $\norm u$ in $H$.
On a sufficiently large closed ball in $H$ the open sets
$g_j+u\cdot n_j>0$ have a finite subcover. Including the preceding
$t$ families gives a finite index set $J$ for which
\[
 f(u)=\max_{j\in J}(g_j+u\cdot n_j)>0\quad(u\in H),
 \qquad f(u)\longrightarrow\infty\quad(\norm u\to\infty,\ u\in H).
\]

Let $u_0$ minimize $f$ on $H$. Project onto $H$ the vectors
$n_j$ attaining the maximum at $u_0$. Their convex hull contains
zero. Otherwise the negative of the point of that hull nearest
zero has strictly negative dot product with every projected
vector. A sufficiently small step in this direction decreases
all the maximizing functions while the other finitely many
functions stay below $f(u_0)$, a contradiction.

Thus there are nonnegative $\theta_j$ of sum one supported on the
maximizers with $\sum_j\theta_j n_j=h_0\mathbf1$ for some $h_0>0$,
since each $|n_j|$ is positive. The $\theta_j$ can be taken rational.
Indeed, the projected vectors $n_j-(|n_j|/t)\mathbf1$ are rational,
and a convex representation of zero of minimal support uses
affinely independent points. Their coefficients are the unique
solution of rational linear equations. Since $u_0\in H$,
\[
       \sum_j\theta_j g_j
          =\sum_j\theta_j(g_j+u_0\cdot n_j)=f(u_0)>0 .
\]
Clearing denominators gives nonnegative integers $r_j$ and a
positive integer $h$ with
\begin{equation}\label{seq:balanced}
    \sum_{j\in J}r_j n_j=h\mathbf1,\qquad
    W_*:=\prod_{j\in J}W_j^{r_j}>(tc)^{th}.
\end{equation}
Fix a list of $A_0=\sum_j r_j$ families, with family $j$ repeated
$r_j$ times. Choosing one row in each uses $h$ entries of each
type, and the sum of the products of their weights is $W_*$.

\subsection{Filling the prescribed positions}

We give two elementary constructions for the remaining lengths.
Fix a prime $q>10$ dividing none of the orders of the roots in
our finite list of families.

\paragraph{Independent multipliers.}
For every sufficiently large integer $m_0$ choose a prime
$m_0/8<P\le m_0/2$ by Bertrand's postulate applied to
$\floor{m_0/4}$. We may assume $P>q$. Start with the $P-1$ multipliers
$-\zeta_P^j$, $1\le j<P$. Choose
\[
             \ceil{\frac{m_0-P+1}{q-2}}
\]
of these multipliers and replace each chosen $a$ by the $q-1$
multipliers $-a\zeta_q^l$, $1\le l<q$. There are enough to
replace since $(P-1)(q-1)\ge m_0$ for large $m_0$. Each
replacement preserves the sum and adds $q-2$ terms. The
resulting $m'$ multipliers sum to $1$ and satisfy
\begin{equation}\label{seq:multipliers}
                       m_0\le m'<m_0+q-2 .
\end{equation}
They are linearly independent over every $E=\K M$ with
$\gcd(M,Pq)=1$. Indeed, in a relation over $E$ first group by
the original multipliers, which are independent over $E(\mu_q)$.
The coefficients within each replaced group then vanish by
independence of the nontrivial $q$th roots over $E$. Both
independence assertions follow from multiplicativity of
cyclotomic degrees for coprime orders.

Assign an admissible row of sum $1$ with roots in $E$ to each
multiplier, multiply the roots of each row by its multiplier,
and take the multiset union. The result has sum $1$. Independence
forces a vanishing subsum to vanish separately in every row,
so the result is admissible. The multipliers lie in distinct
cosets of $E^\times$. Hence the union determines the chosen rows,
and its weight $w$ is the product of their weights.

\paragraph{Rows for the remaining counts.}
For $u=1$ or $2q<u<P$ there is a set $D_u$ of $u$ distinct
roots of orders coprime to $Pq$ with sum $1$, whose only subsets
of rational sum are the empty set and the whole set. Take
$D_1=\{1\}$. For $2q<u<P$ use Bertrand's postulate to choose
\[
          \ceil{u/2}<p<2\ceil{u/2},\qquad p\ \text{prime}.
\]
Then $q<p\le u<P$ and $p-1\le u\le2(p-1)$. Start with the
$p-1$ roots $-\zeta_p^l$, $1\le l<p$. Choose $u-(p-1)$
of them and replace each by its products with $-\zeta_3$ and
$-\zeta_3^2$. The original roots form a basis of $\K{6p}$ over
$\K6$ and sum to $1$. In a subset with rational sum $s$ the
coefficient of every basis element must equal $s$. In each group
the only rational coefficients available are $0$ and $1$, obtained
only from the empty and full choices. This proves the claim,
with distinctness following from the distinct $\mu_p$ components
of the groups.

For a type with coefficient $b$, give all roots in $D_u$ that
type and adjoin $b-1$ copies of $-1$ of type $1$. The sum is
$1$. A vanishing subsum would use a subset of $D_u$ with sum
$j/b$, where $0\le j\le b-1$, so it must be empty. The weight
of this row is $1/(b-1)!$, independent of $u$. We also use this
construction for $b=1$.

\begin{proof}[Proof of Theorem~\ref{seq:periodic}]
Reserve one prescribed position of type $1$ and write $N_i$
for the counts in the remaining $k-1$ positions. They satisfy
$N_i=k/t+o(k)$. Fix an integer $M_0>\sum_i(b_i-1)+4q+10$ and set
\[
      L_0=\floor{\frac{\min_i N_i-M_0}{h}},\qquad
      e_i=N_i-hL_0 .
\]
Then $L_0=k/(th)+o(k)$ and $M_0\le e_i=o(k)$. Use
\eqref{seq:multipliers} with $m_0=A_0 L_0+t$. Write
$m'=A_0 L_0+\Delta$, so $t\le\Delta<t+q-2$. Assign $L_0$
copies of our list of families to the first $A_0L_0$ multipliers,
choosing a row freely in each family.

For each $i=2,\ldots,t$ use one more multiplier for the row
constructed from $D_{e_i}$ with coefficient $b_i$. Assign
$\Delta-t$ multipliers singleton rows of type $1$ with root $1$.
On the last multiplier use a row of type $1$ with roots $D_u$,
where
\[
               u=e_1-\sum_{i=2}^t(b_i-1)-(\Delta-t).
\]
The choice of $M_0$ gives $u>2q$. All the lengths $e_i$ and $u$
are less than $P$ for sufficiently large $k$, since they are
$o(k)$ and $P>m_0/8$ grows at least linearly in $k$. Also $P$
eventually divides none of the finitely many root orders in the
fixed families. Thus the roots of all the rows lie in a common
$\K M$ with $\gcd(M,Pq)=1$, by taking the least common multiple
of their orders. The construction with independent multipliers
gives admissible rows of sum $1$ and exactly the counts $N_i$.
Their total weight is at least
\begin{equation}\label{seq:unions}
           K W_*^{L_0},\qquad K=\prod_{i=2}^t\frac1{(b_i-1)!}>0 .
\end{equation}

Arrange each row in the given positions of each type and place
the root $-1$ in the reserved position. This gives a vanishing
sum. A nonempty proper vanishing subsum containing the reserved
position would have a nonempty vanishing complement, so the sum
is minimal. Divide all roots by the last one. This normalization
is injective on the constructed tuples, since the root in the
reserved position after division determines the original last
root. Thus the reserved position need not be last.

By the arrangement count and the multinomial theorem,
\begin{equation}\label{seq:arrange}
 M(a^{(k)}_1,\ldots,a^{(k)}_k)
     \ge K W_*^{L_0}\prod_i N_i!
     \ge K W_*^{L_0}\frac{(k-1)!}{t^{k-1}} .
\end{equation}
After division by $k!$ and passage to $k$th roots, the lower
limit is at least $W_*^{1/(th)}/t>c$ by \eqref{seq:balanced}.
For fixed $t$ and fixed $b_i$ the resulting $k$th root exceeds
$c$ for all sufficiently large lengths uniformly when the original
counts differ by at most one. Indeed, then $L_0=k/(th)+O(1)$ and
all the $e_i$ are bounded independently of the positions.
\end{proof}

\subsection{Introducing a new coefficient}

\begin{proof}[Proof of the assertion on one sequence in Theorem~\ref{thm:constants}]
We construct one sequence of positive integers $(a_i)_{i\ge1}$
such that
\begin{equation}\label{seq:infinite}
 \liminf_{k\to\infty}
       \left(\frac{M(a_1,\ldots,a_k)}{k!}\right)^{1/k}
                     \ge 2e^\gamma .
\end{equation}
Choose nondecreasing $1<c_t<2e^\gamma$ tending to $2e^\gamma$
with $t\ge t_0(c_t)$ for all sufficiently large $t$. For example,
take $1<d_j<2e^\gamma$ increasing to $2e^\gamma$ and
strictly increasing integer thresholds $T_j\ge t_0(d_j)$, and
put $c_t=d_j$ on $T_j\le t<T_{j+1}$. For each such $t$ fix
the families in \eqref{seq:balanced} and the auxiliary prime $q$
for $b_i=i$, $1\le i\le t$, and $c=c_t$. All these choices may
depend on $t$.

Suppose each of $1,\ldots,t$ has occurred $N$ times. We append
$r$ occurrences of $t+1$ and seek a bound valid simultaneously
for $0\le r\le N$, with $k=tN+r$. Choose an integer $R>64h/A_0$
and put $J=(2q+2)R$. Reserve one position of type $1$ and set
\[
 \begin{gathered}
      M_0>\sum_{i=2}^t(i-1)+4q+10+(t+1)J,\qquad M_0\in\Z,\\
      L_0=\floor{\frac{N-1-M_0}{h}},\qquad
      e_1=N-1-hL_0,\qquad e_i=N-hL_0\quad(2\le i\le t).
 \end{gathered}
\]
Here $M_0$ is fixed before $N$ is chosen, so $L_0=N/h+O_t(1)$
and $M_0\le e_i=O_t(1)$. Use \eqref{seq:multipliers} with
$m_0=A_0L_0+t+J$. For all sufficiently large $N$ this gives
\[
       P>\frac{A_0N}{16h},\qquad m'=A_0L_0+\Delta,\qquad
                   t+J\le\Delta<t+J+q-2.
\]

If $r\le J$, use $r$ singleton groups of the new type, with
no groups when $r=0$. If $r>J$, divide the $r$ occurrences into
$R$ groups whose sizes differ by at most one. Each size $u$
then satisfies
\[
        2q<\floor{r/R}\le u\le\ceil{N/R}<P-1
\]
for large $N$, by the choices of $J,R$ and the lower bound on $P$.
For each group use the row formed from $D_u$ with coefficient
$t+1$ and $t$ extra copies of $-1$ of type $1$. This includes
the singleton case $u=1$. The weight of each such row is $1/t!$.
Write $j$ for the number of groups, so $0\le j\le J$.

Use $L_0$ copies of the list in \eqref{seq:balanced} and the
$j$ new rows. As before, assign one row from $D_{e_i}$ to each
old type $i=2,\ldots,t$, with $i-1$ additional entries of type
$1$. Include $\Delta-t-j$ singleton rows of type $1$ and one
final row of type $1$ with roots $D_v$, where
\[
          v=e_1-\sum_{i=2}^t(i-1)-tj-(\Delta-t-j).
\]
Here $\Delta-t-j\ge0$ and $v>2q$ by the choice of $M_0$.
Since $v=O_t(1)$, the final row and all the rows for old types
exist for large $N$. These choices use precisely $m'$ multipliers
and all prescribed counts outside the reserved position.
The bounds ensure that every root order before multiplication
is coprime to $Pq$, with a single lower threshold for $N$
independent of $r$.

The new rows together contribute at least $(t!)^{-J}$ in weight.
Arrange and normalize as in \eqref{seq:arrange}, applying the
multinomial estimate only to the $tN-1$ old positions and counting
the $r$ new positions separately. With positive constants $K_t,K'_t$
independent of $N,r$ this gives
\[
 \frac{M(a_1,\ldots,a_k)}{k!}
 \ge K_t W_*^{L_0}\frac{(tN-1)!\,r!}{t^{tN-1}k!}
 \ge K'_t\frac{c_t^{tN}}{tN\binom{k}{r}} .
\]
The second inequality uses $W_*^{1/(th)}>tc_t$ and
$L_0=N/h+O_t(1)$.

Put $H(z)=-z\log z-(1-z)\log(1-z)$ with continuous endpoint
values. The binomial theorem at $z=r/k$ gives
$\binom{k}{r}\le\exp(kH(r/k))$. Since $H$ is increasing on
$[0,1/2]$ and $r/k\le1/(t+1)$, for fixed $t$ and sufficiently
large $N$ the entire interval $0\le r\le N$ satisfies
\begin{equation}\label{seq:transition}
 \left(\frac{M(a_1,\ldots,a_k)}{k!}\right)^{1/k}
 \ge c_t^{t/(t+1)}
        \exp\left(-H\left(\frac1{t+1}\right)-\frac1t\right).
\end{equation}
Indeed the $k$th root of $K'_t/(tN)$ is at least $e^{-1/t}$
uniformly for $k\ge tN$ once $N$ is large.

Start at a sufficiently large $t$ and repeat $1,\ldots,t$
until each has appeared $N_t$ times. Append $N_t$ copies of
$t+1$. The first $t+1$ types now have equal counts. Repeat
$1,\ldots,t+1$ until each has appeared $N_{t+1}$ times, and
continue. Choose the integers $N_t$ successively and strictly
increasing. At each step take $N_t$ large enough both for
\eqref{seq:transition} at level $t$ and for the uniform conclusion
of Theorem~\ref{seq:periodic} with $c_{t+1}$ at every length
at least $(t+1)N_t$ with counts differing by at most one.
These requirements concern only two fixed finite lists at that
step. The cyclic repetitions keep the counts within one of
each other. Their lower bounds $c_t$ and the bounds in
\eqref{seq:transition} both tend to $2e^\gamma$, proving
\eqref{seq:infinite}.
\end{proof}

\section{Sampling on cosets of the sixth roots}\label{eqnew:section}

We now take all coefficients equal to one.
We allow each root to occur up to six times. Sampling separately on
each coset of $\mu_6$ excludes the shortest vanishing sums at the
outset. The remaining loss can be estimated by counting small supports
and bounding the rest by a deletion argument.

\begin{proposition}\label{eqnew:rate}
The growth constants of \eqref{eq:rates} satisfy
\[
                    \lambda\ge\lambda_{\rm ord}>
                    \frac{7709}{2500}=3.0836 .
\]
In particular, for every sufficiently large $k$,
\[
       N(k)\ge (7709/2500)^k,\qquad
       \Mone(k)\ge (k-1)!\,(7709/2500)^k .
\]
\end{proposition}

\subsection{The weight available at a single target}

Put $x=2500/7709$. For a multiset $V$ of roots write
\[
       w(V)=\prod_\xi\frac1{\nu_V(\xi)!},\qquad
       r(V)=|V|,\qquad d(V)=|\supp V|.
\]
All submultisets are taken with multiplicities. Suppose for a
contradiction that $\lambda_{\rm ord}\le1/x$. Then
\begin{equation}\label{eqnew:target}
              \sum_{V\in\mathcal F} w(V)x^{r(V)}\le1
\end{equation}
for every finite family of distinct multisets of a common nonzero
sum $\beta$, each having no nonempty zero subsum. Indeed, for
$\beta=1$ this follows from \eqref{g:critical} with $c_n=v_n$,
since $x\le\Lambda_v^{-1}$. A violation for any other target
would give one for $1$ by Lemma~\ref{seq:transfer}, with a single
type, $b_1=1$ and $\lambda_1=x$.

Let $m=\prod_{p\le Y}p$ with $Y\ge19$. Write $Z_m$ for the sum of
$w(V)x^{r(V)}$ over all multisets in $\mu_m$ having no nonempty
zero subsum and having every multiplicity at most six. Include the
empty multiset. Each possible sum contributes at most one by
\eqref{eqnew:target}, since only the empty multiset contributes at
zero. Lemma~\ref{seq:values} with $L=6$ therefore gives
\begin{equation}\label{eqnew:volume}
          \limsup_{Y\to\infty}\frac{\log Z_m}{m}
                       \le a_*=\frac{e^{-\gamma}}2 .
\end{equation}
We shall obtain a lower bound strictly larger than $a_*$, uniformly
in $Y$.

\subsection{Deletion and the minimal sums in the thirtieth roots}

In this section we count actual multisets in $\mu_m$, keeping all
their rotations. For each minimal vanishing multiset $T$ subject
to the multiplicity bound, delete one copy of a prescribed
$\xi\in\supp T$ and multiply the remaining terms by $-1/\xi$.
The result has sum one and no nonempty zero subsum. For fixed $\xi$
the operation is injective and multiplies the factorial weight by
$\nu_T(\xi)$. Applying \eqref{eqnew:target} and summing over $\xi$
gives
\begin{equation}\label{eqnew:deletion}
          \frac1m\sum_T r(T)w(T)x^{r(T)}\le x .
\end{equation}

Let $p=p(T)$ be the largest prime dividing the order of some ratio
of two members of $T$, and put $M_p=\prod_{\ell<p,\ \ell\ {\rm prime}}\ell$.
Such a prime exists since a nonempty sum of equal roots cannot vanish.
As $m$ is squarefree, $T$ lies in one coset of $\mu_{pM_p}$.
Divide by a fixed representative of that coset and write the terms
as $\zeta_p^j$ times rows in $\mu_{M_p}$, for $0\le j<p$.
The rows have the same sum $\beta$ after the powers of $\zeta_p$
are removed, by the degree $p-1$ of $\zeta_p$ over $\K{M_p}$.
At least two rows occur by the choice of $p$. Minimality then
forces $\beta\ne0$, every row to be nonempty and every row to have
no nonempty zero subsum. In particular $d(T)\ge p$. These facts
hold without any bound on the multiplicities.

For $p=2,3$ we get just opposite pairs and equilateral triangles.
Indeed the entries of each row are then equal to $1$ or $-1$,
with just one sign present, and minimality permits only one copy
in each row. A multiset in $\mu_6$ has no nonempty zero subsum
precisely when its support lies among three consecutive vertices
of the hexagon. Avoiding opposite pairs leaves at most three
vertices. Of the eight triples taking one vertex from each opposite
pair, two are alternating triangles and the other six are consecutive.
Conversely three consecutive vertices lie in an open half plane
bounded by a line through the origin.

For $p=5$ each row thus uses at most three consecutive sixth roots.
Combine pairs of the two outer vertices into the middle vertex
until only two adjacent directions remain. The resulting multiset
is determined by $\beta$. Indeed the six sectors between adjacent
rays have disjoint interiors, the two bounding vectors are linearly
independent over $\R$, and a target on a ray uses only that ray.
Each resulting root is the sum of a submultiset of the original
row. If this reduced multiset had size at least two, taking one common
member from all five rows would give a proper vanishing subsum.
Consequently $\beta\in\mu_6$ and a row consists either of $\beta$
or of its two neighbours. If all five rows are pairs, taking the
same neighbour from every row again gives a proper vanishing subsum.
Conversely, in a vanishing subsum a singleton row forces the common
sum of the selected subrows to be $0$ or $\beta$. Since no row has
a nonempty zero subsum, the selection is then empty or full.

In particular no minimal vanishing multiset in $\mu_{30}$ has a
repeated member. There are $m/30$ cosets and six choices of $\beta$
in each for $p=5$. The counting polynomial for $p\le5$, divided by
$m$, is therefore
\[
           G(v)=\frac{v^2}{2}+\frac{v^3}{3}
                      +\frac{(v+v^2)^5-v^{10}}5 .
\]
For any $u\in\mu_m$, the counting polynomial of multisets in
$u\mu_{30}$ with sum $u$ and no nonempty zero subsum is
\begin{equation}\label{eqnew:rowpoly}
        H(v)=G'(v)=v+v^2+(v+v^2)^4(1+2v)-2v^9 .
\end{equation}
Appending $-u$ gives a minimal vanishing multiset. Conversely, every
minimal sum with $p(T)\le5$ containing $-u$ lies in $u\mu_{30}$.
Delete $-u$ without rescaling. By rotation, exactly a fraction $1/m$
of the marked sums have marked value $-u$. All these factorial weights are one. Subtracting
the contribution $xH(x)$ from \eqref{eqnew:deletion} gives
\begin{equation}\label{eqnew:tailbudget}
       \frac1m\sum_{p(T)\ge7} r(T)w(T)x^{r(T)}
                         \le U:=x(1-H(x)).
\end{equation}

\subsection{Independent choices on the hexagons}

On each coset of $\mu_6$ choose independently a multiset $V$
with no nonempty zero subsum and with multiplicities at most six,
giving it probability $w(V)x^{r(V)}/W$. The numbers of possible
supports of sizes one, two and three are $6,12,6$, so
\[
      m_a=\frac{x^a}{a!},\qquad y=\sum_{a=1}^6 m_a,\qquad
      W=1+6y+12y^2+6y^3 .
\]
The probabilities of including a specified vertex and of including
both vertices of a specified pair at angle $120^\circ$ are respectively
\[
          A=\frac{y(1+4y+3y^2)}W,\qquad
          B=\frac{y^2(1+y)}W .
\]
An adjacent pair has two possible extensions to a triple.
Thus for one, two or three prescribed distinct vertices the respective
probabilities are at most
\[
          P_1=A,\qquad P_2=\frac{y^2(1+2y)}W,\qquad P_3=\frac{y^3}W.
\]
Put
\[
       q=\frac{169}{250},\qquad c=\frac{1009}{1000},\qquad
       \alpha=cq,\qquad t=\alpha x.
\]
We have $1/2\le\alpha<1$ and $P_j\le(qx)^j$ for $1\le j\le3$,
as checked below. Conditional on the support, the positive
multiplicities are independent. For a specified occupied vertex
the probability of multiplicity at least $a$ satisfies
\[
         \frac{\sum_{j=a}^6 x^j/j!}{y}\le\frac{x^{a-1}}{a!},
\]
by $a!/(a+l)!\le1/(l+1)!$ for $a\ge1$ and $l\ge0$.

For every minimal vanishing $T$ in $\mu_m$ with multiplicities at
most six and $p(T)\ge5$, let $E_T$ be the event that the sample
contains $T$. Let $e(T)$ count the cosets of $\mu_6$ it meets and set
\[
       \rho_T=c^{e(T)}\Prob(E_T),\qquad
       R=\frac1m\sum_T\rho_T,\qquad
       \sigma=\frac1m\sum_T e(T)\rho_T .
\]
Each coset meets $T$ in a proper submultiset and so contains at
most three distinct members of $T$. Multiplying the support and
multiplicity bounds and using
$e(T)\le d(T)$ gives
\begin{equation}\label{eqnew:event}
       \rho_T\le\alpha^{d(T)}w(T)x^{r(T)}\le t^{r(T)} .
\end{equation}
For the second inequality use $a!\ge2^{a-1}\ge\alpha^{1-a}$
at every occupied vertex.

Join distinct events if they use a common coset. By rotation,
the sum of $\rho_T$ over the events using any given coset is
$m\sigma/(m/6)=6\sigma$. Suppose that $6\sigma\le\log c$.
Then the sum over an event and its neighbours is at most
$e(T)\log c$. With $\ell_T=1-\exp(-\rho_T)$ we get
\[
       \ell_T\prod_{J\sim T}(1-\ell_J)
       =(e^{\rho_T}-1)\exp\left(-\rho_T-\sum_{J\sim T}\rho_J\right)
       \ge \rho_T c^{-e(T)}=\Prob(E_T).
\]
The Lov\'asz local lemma gives probability at least
$\prod_T(1-\ell_T)=e^{-mR}$ of avoiding every event.
Indeed, conditional on avoiding any collection of other events,
the probability of $E_T$ is at most $\ell_T$, by induction on the
size of the collection. First condition on avoiding the events in
the collection that are not neighbours of $T$. They jointly use
only cosets disjoint from those of $T$, so this leaves $\Prob(E_T)$
unchanged.
The conditional probability of avoiding the remaining neighbours
is at least the product of their $1-\ell_J$, by exposing them in turn
and using the induction hypothesis. Dividing by this positive lower
bound proves the induction step. The same multiplication gives the
claimed probability for the full collection.

The sampling rule already excludes opposite pairs and triangles.
Every multiset with a vanishing subsum contains a minimal one.
Thus the probability just bounded is $Z_m/W^{m/6}$ and
\begin{equation}\label{eqnew:prob}
        \frac{\log Z_m}{m}\ge\frac{\log W}{6}-R
                      \qquad\text{if }6\sigma\le\log c .
\end{equation}

\subsection{Estimating the event weights}

\paragraph{The prime five.}
The five rows occupy different cosets of $\mu_6$. A singleton
requires an event of probability $A$, and a pair one of probability
$B$. Excluding the choice of five pairs, the exact contribution
to $R$ is
\[
             R_5=\frac{(c(A+B))^5-(cB)^5}{5}.
\]
Its contribution to $\sigma$ is $5R_5$.

\paragraph{The prime seven with fewer than twenty distinct roots.}
The seven rows lie in $\mu_{30}$ after removal of their common
coset representative and their powers of $\zeta_7$. One row has
at most two distinct members. We first show that this row has
no repetitions.

If it consists of $a$ copies of $u$, append $a$ copies of $-u$
to each row and partition each resulting multiset into minimal
vanishing sums. Every part uses an appended member, since the
original row has no nonempty zero subsum. It uses at most one copy of
$-u$ by the classification in $\mu_{30}$. Thus every row contains
a submultiset of sum $u$, forcing $a=1$ by minimality.

Otherwise let the chosen row contain $a$ copies of $u$ and $b$
copies of $v$ with $a\ge b\ge1$. Here $u$ and $v$ are distinct
and not opposite. Append $a$ copies of $-u$ and $b$ of $-v$
to each row and partition as before. Each part uses one or both
kinds of appended member, at most once each. If $a>b$, every row
has a part using just $-u$ among the appended members. This gives
the common proper subsum $u$. If $a=b\ge2$, every row supplies
$u+v$, either from a part using both kinds or from two parts
using one each. This is again a common proper subsum.
Consequently $a=b=1$.

When $\abs{\beta}=1$ there are $30$ possible targets. Indeed if
$\abs{u+v}=1$ then $v/u=\zeta_3^{\pm1}$ and
$u+v=u\zeta_6^{\pm1}\in\mu_{30}$. For each such target the row
polynomial is $H(t)$ by \eqref{eqnew:rowpoly}.
For every other target fix one witnessing pair $u,v$ and append
the same $-u,-v$ to every row.
Two separate parts give row weight at most $H(t)^2$, using the
bound $t^{r(T)}$ in \eqref{eqnew:event} so that lengths add even
when the two parts share an original root.

If both appended members are in one part, it is the only part.
It cannot be a pair or triangle. In the description by five rows
the two appended members must be in different rows, since a pair
in one row has sum of modulus one. For a fixed appended member,
as the common sixth root of the five rows varies, the weights of
its row after removing that member are a permutation of
$(1,t,t,0,0,0)$. The first choice is a singleton and the next two
are the possible pairs. The scalar product of the two weight
vectors is at most $1+2t^2$ by Cauchy--Schwarz. Each of the other
three rows contributes at most $t+t^2$. Thus the row weight for
a fixed pair with $\abs{u+v}\ne1$ is at most
\[
             L=H(t)^2+(1+2t^2)(t+t^2)^3 .
\]
There are at most $30\cdot26/2=390$ unordered pairs to consider,
excluding equality, opposite points and both points at angle
$120^\circ$ from the first. There are $m/210$ cosets of $\mu_{210}$.
Taking the product over the seven rows bounds this contribution
to $R$ by
\[
                    R_7=\frac{H(t)^7+13L^7}{7}.
\]

\paragraph{The primes $11,13,17,19$ with fewer than twenty distinct roots.}
Here $2p>19$, so one row consists of $a$ copies of a single root
$u\in\mu_{M_p}$, with $1\le a\le6$. The common target is $au$.
For each $a$ there are $M_p$ choices of $u$ and $m/(pM_p)$ cosets,
giving a factor $1/p$ after division by $m$. The first bound in
\eqref{eqnew:event} factors over the rows, since their supports
are disjoint.

For $a=1$, the rows contained in $u\mu_{30}$ contribute $H(t)$.
For any other row, appending $-u$ gives a minimal vanishing sum
containing a ratio whose order has a prime divisor at least seven.
The original row
therefore has at least six distinct members. By \eqref{eqnew:target}
the total factorial weight at $x$ of these other rows is at most
$1-H(x)$. The bound for one row is consequently
\[
                       H_*=H(t)+\alpha^6(1-H(x)).
\]
For $a\ge2$, the only representation of $au$ on one vertex is
$a$ copies of $u$. Its weight in the first bound of
\eqref{eqnew:event} is $\alpha m_a$. All representations on
more than one vertex together contribute at most
$\alpha^2(1-m_a)$ by \eqref{eqnew:target}. At most $19-p$ rows
use more than one vertex. The combined contribution
of the four primes to $R$ is therefore at most
\[
 R'=\sum_{p\in\{11,13,17,19\}}\frac1p
     \left[H_*^p+\sum_{a=2}^6\sum_{i=0}^{19-p}
          \binom pi(\alpha m_a)^{p-i}
                  \big(\alpha^2(1-m_a)\big)^i\right].
\]

\paragraph{The remaining supports.}
Every remaining event has $p(T)\ge7$ and $d(T)\ge20$.
By \eqref{eqnew:tailbudget} and \eqref{eqnew:event} these events
together contribute at most $T_0=\alpha^{20}U/20$ to $R$ and at most
$20T_0$ to $\sigma$, since $e(T)\le r(T)$. In particular
\begin{equation}\label{eqnew:totals}
 \begin{aligned}
     R&\le\overline R=R_5+R_7+R'+T_0,\\
     \sigma&\le\overline\sigma=5R_5+19(R_7+R')+20T_0 .
 \end{aligned}
\end{equation}
The factor $19$ applies to the actual events bounded by $R_7$
and $R'$. Their row counts were enlarged only after imposing the
support restriction on the events.

\subsection{A rational certificate}

For $v>1$ put $r_v=(v-1)/(v+1)$. The identity
\[
             \log v=2\sum_{j\ge0}\frac{r_v^{2j+1}}{2j+1}
\]
gives lower bounds by truncation. To bound $a_*$ from above, use
the trapezoid bound for the strictly convex function $1/u$ on
each interval $[i,i+1]$. For $N\ge1$ it gives
\[
 \begin{aligned}
  \sum_{i=1}^N\frac1i-\log N-\gamma
   &=\sum_{i=N}^\infty\left(\log(1+1/i)-\frac1{i+1}\right)\\
   &<\frac12\sum_{i=N}^\infty\left(\frac1i-\frac1{i+1}\right)
   =\frac1{2N}.
 \end{aligned}
\]
Take $N=400$ and $z=\sum_{i=1}^N 1/i-1/(2N)>0$. Define
\[
     D_-=\frac13\sum_{j=0}^{24}\frac{r_W^{2j+1}}{2j+1}
                         -\overline R,\qquad
     D_+=\frac{N}{2\sum_{j=0}^{40}z^j/j!}.
\]
Then $D_-<(\log W)/6-\overline R$ and
$a_*<Ne^{-z}/2<D_+$. For the support probabilities put
$\delta_j=(qx)^j-P_j$. The table gives $\floor{10^9 v}$ for
each indicated rational number $v$, using \eqref{eqnew:totals}. For example,
evaluate the two truncated series by starting with $L_{25}=0$ and
$E_{40}=1$ and proceeding downwards by
\[
     L_j=\frac1{2j+1}+r_W^2 L_{j+1},\qquad
     E_{j-1}=1+\frac{z}{j}E_j .
\]
Then $D_-=r_W L_0/3-\overline R$ and $D_+=N/(2E_0)$.
Take integer parts only at the end.

\begin{center}
\small
\begin{tabular}{@{}lr@{\qquad}lr@{\qquad}lr@{}}
\toprule
$v$ & $\floor{10^9v}$ & $v$ & $\floor{10^9v}$ & $v$ & $\floor{10^9v}$\\
\midrule
$\delta_1$ & 8\,229\,253 & $R_5$ & 198\,596 & $\overline R$ & 222\,636\\
$\delta_2$ & 36\,952 & $R_7$ & 18\,412 & $6\overline\sigma$ & 8\,722\,216\\
$\delta_3$ & 120\,076 & $R'$ & 1\,664 & $D_-$ & 280\,731\,926\\
$W$ & 5\,396\,374\,698 & $T_0$ & 3\,963 & $D_+$ & 280\,729\,887\\
\bottomrule
\end{tabular}
\end{center}

In particular the three $\delta_j$ are positive, and
\[
        6\overline\sigma<\frac{89}{10000}
                    <2\,\frac{c-1}{c+1}<\log c .
\]
Thus \eqref{eqnew:prob} gives, for every $Y\ge19$,
\[
       \frac{\log Z_m}{m}>D_->0.280731
                   >0.280730>D_+>a_*,
\]
contradicting \eqref{eqnew:volume}. This proves
$\Lambda_v>7709/2500$. By Theorem~\ref{thm:limits} and
\eqref{eq:weight}, the two limits are $\lambda_{\rm ord}=\Lambda_v$
and $\lambda=\Lambda_u\ge\Lambda_v$. Their strict lower bounds
give both inequalities in Proposition~\ref{eqnew:rate} for every
sufficiently large $k$.

\division{VI}{Applications and remaining questions}
\section{Rational directions and rational distances}\label{sec:edges}

A direction in the plane is rational if its angle with the real axis
is a rational multiple of $\pi$. Equivalently the unit vector in
either orientation is a root of unity. The question considered by
Schwartz, Solymosi and de Zeeuw \cite{SSZ} is how many pairs of
points have both a rational direction and a rational distance.
For $N$ points with at most $N^\alpha$ on a line, $0<\alpha<1/2$,
their Theorem 2.3 gives $N^{1+\alpha+6/\sqrt{\log N}}$.
For $\alpha\ge1/2$ they obtain $O(N^{1+\alpha})$ in Theorem 2.4.
Their Theorems 2.1 and 2.2 give the first bound with $\alpha=0$
for unit distances and for point sets with no three collinear.

\begin{theorem}\label{thm:edges}
For $2\le B\le N$ integers, let $e(N,B)$ be the maximum number
of unordered pairs with rational direction and positive rational
distance among $N$ points with at most $B$ on a line. Put
$s=\ceil{\log N/\log B}$. For absolute positive constants one has
\begin{equation}\label{eq:edges}
                   c N B s\le e(N,B)\le C N B s\log\log(3s).
\end{equation}
In particular $e(N,\floor{N^\alpha})=\Theta_\alpha(N^{1+\alpha})$
for every fixed $0<\alpha\le1$.
\end{theorem}
\begin{proof}
For the upper bound take the graph of such pairs. If it has $e>0$
edges, deleting vertices of degree less than $e/N$ leaves a nonempty
subgraph of minimum degree $D\ge e/N$. From a fixed point construct
walks of $s$ steps with direction vectors independent over $\Q$.
At each stage the rational span of the previous vectors contains
at most $C s\log\log(3s)$ roots of unity by
Theorem~\ref{thm:subspace}. Each forbidden direction removes at most
$B$ neighbors. Unless the asserted bound already holds, there are
at least $(D/2)^s$ such walks.

For a fixed endpoint the displacement $\beta$ is nonzero. The list
of directed unit vectors is counted by $A_{\infty,\calP}(s;\beta)$ with all
primes allowed. Independence ensures that the rational lengths are
uniquely determined and that no nonempty subsum is zero. The walk is
then determined. Theorem~\ref{h:general} gives
\[
         (D/2)^s\le N s!\big(C\log\log(3s)\big)^s .
\]
Since $N^{1/s}\le B$, the upper bound follows.

For the lower bound put $d=\floor{\log N/\log B}\ge1$.
Choose a prime $p>2^{d+1}$ and map the grid $\{0,\ldots,B-1\}^d$
to the plane by the directions $u_i=\zeta_p^{2^i}$, $0\le i<d$.
The map is injective by independence of the nontrivial $p$th roots.
If two grid differences $a,b$ have collinear images, conjugating
and subtracting gives
\[
               \sum_{i\ne j}(a_i b_j-a_j b_i)
                          \zeta_p^{2^i-2^j}=0.
\]
The ordered differences $2^i-2^j$ for $i\ne j$ are nonzero and
distinct modulo $p$, by their signs and valuations at two.
Thus all the minors vanish. Collinearity in the image implies
collinearity in the grid, whose lines contain at most $B$ points.
Each axis contributes $B^d(B-1)/2$ pairs. Take $\floor{N/B^d}$
translates of this configuration and add the remaining points in
general position. Avoiding finitely many lines at each step prevents
new collinear triples involving more than one copy. This gives the
claimed bound, as $d\ge s/2$. At $B=2$ the counted pairs are all
at unit distance.
\end{proof}

\subsection{One prescribed length in each direction}\label{sec:prescribed}

\begin{theorem}\label{thm:prescribed}
Prescribe an arbitrary positive rational length for each unoriented
rational direction. Among $N$ planar points there are at most
$C N\log(2N)$ pairs having a rational direction and its prescribed
length. The order of magnitude is attained for unit lengths.
\end{theorem}

By Corollary~\ref{cor:dechamps}, each finite group $\mu_m$
contains a dissociated subset of size at least $\delta m$ for
some absolute $\delta>0$. We now transfer this property to a
system of directions whose rational lengths can differ.

\begin{lemma}\label{lem:tensorholder}
Let $L_m$ be the discrete additive group generated by $\mu_m$, and let
$\chi$ be a Haar random character on $L_m$. For $v\in\mu_m$ let
$f_v$ be functions on the unit circle with absolutely summable,
nonnegative real Fourier coefficients. Then
\begin{equation}\label{eq:holder}
 \mathbb E\prod_{v\in\mu_m} f_v(\chi(v))
 \ \le\ \prod_{v\in\mu_m}
       \left(\mathbb E\prod_{w\in\mu_m} f_v(\chi(w))\right)^{1/m}.
\end{equation}
\end{lemma}
\begin{proof}
By Fourier expansion it suffices to treat finite series. Suppose
$m$ is squarefree and take $p\mid m$. For $0\le j<p$ let
$F_j(g)$ be the product of the factors in the slice
$\zeta_p^j\mu_{m/p}$ evaluated using a character $g$ of $L_{m/p}$.
Write $\widehat F_j(u)$ for its nonnegative Fourier coefficients.
By orthogonality and the unique relation among the powers of
$\zeta_p$ over $\K{m/p}$, the left side of \eqref{eq:holder} equals
\[
       \sum_{u\in L_{m/p}}\prod_{j=0}^{p-1}\widehat F_j(u)
       \le\prod_{j=0}^{p-1}\left(\sum_{u\in L_{m/p}}\widehat F_j(u)^p
                           \right)^{1/p}.
\]
Each sum on the right is the original expectation with the functions
from one slice repeated on every slice. Iterate over all primes, since
repetition along a new coordinate preserves earlier repetitions.
This proves \eqref{eq:holder}. In general the translates of
$\mu_{\operatorname{rad}(m)}$ split the group into independent
summands, since their dimensions add to $\varphi(m)$ by the cyclotomic degree
formula. Apply the squarefree result on each and multiply.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prescribed}]
Choose one orientation $v$ per direction that occurs. By a common
dilation we may take the prescribed lengths $a_v$ to be positive
integers. Put all the directions in $\mu_m$. We claim
\begin{equation}\label{eq:subgauss}
  \mathbb E\exp\!\left(t\,\operatorname{Re}\sum_v c_v\chi(a_vv)\right)
           \le \exp\!\left(C t^2\sum_v|c_v|^2\right)
\end{equation}
for arbitrary $c_v\in\C$ and real $t$. First, for a dissociated
$D\subseteq\mu_m$ and $|u|\le1/2$,
\[
 \mathbb E\exp\!\left(u\operatorname{Re}\sum_{v\in D}\chi(v)\right)
    \le e^{Cu^2 |D|}\mathbb E\prod_{v\in D}(1+u\operatorname{Re}\chi(v))
    =e^{Cu^2 |D|}.
\]
The inequality follows from $e^x\le(1+x)e^{Cx^2}$ for $|x|\le1/2$.
Only the constant term survives by dissociation. For larger $|u|$
the bound follows by increasing $C$. Take $|D|\ge\delta m$ by
Corollary~\ref{cor:dechamps}. Averaging its multiplicative translates
and using convexity
gives the same estimate on $\mu_m$ with an absolute change of constant,
since each root occurs in $|D|$ translates. This estimate is unchanged
by replacing all frequencies by one common positive integer multiple,
by character orthogonality.

For each $v$, the Fourier coefficients of
$\exp(t\operatorname{Re}(c_v z^{a_v}))$ have absolute values bounded by
the corresponding coefficients of
$f_v(z)=\exp(|tc_v|\operatorname{Re}(z^{a_v}))$, by the exponential
series. Take $f_v=1$ on unused directions. Apply
Lemma~\ref{lem:tensorholder} and the estimate on the full group to
obtain \eqref{eq:subgauss}.

By the exponential tail estimate for real and imaginary parts and
integration, the $L^p$ norm of $\sum_v c_v\chi(a_vv)$ is at most
$C\sqrt p\,(\sum_v |c_v|^2)^{1/2}$ for $p>2$. For $1<p\le2$ the same estimate
follows from orthogonality and $\|f\|_p\le\|f\|_2$.
The weighted
extraction theorem of Bourgain \cite[\S2, (2)$\Rightarrow$(4)]{Bourgain}, in the form
(CR) $\Rightarrow$ (CB) of \cite[\S4]{Kahane}, gives a
dissociated subfamily retaining at least a fixed proportion of any
nonnegative weights. The proportion is uniform. Put the countably many finite systems of
oriented roots of unity with positive integer lengths, one orientation
per direction, in distinct summands of a direct sum. Independence gives \eqref{eq:subgauss}
with the same constant on the union, so the theorem need only be
applied once.

Write $\mathcal X$ for the point set and give a displacement $v'$
weight $e_{v'}=|\mathcal X\cap(\mathcal X-v')|$. Let $D'$ be the
extracted set of displacements, $X$ uniform on $\mathcal X$ and
$Y_v$ independent uniform on $\{0,v\}$ for $v\in D'$, independent
of $X$. With Shannon entropy in bits,
\[
          H(X+Y_v)-H(X)=1-e_v/N .
\]
Indeed in the overlap of the two translates each point has two
equally likely preimages. The entropy increment from adding an
independent variable cannot increase after further independent noise.
This follows from $H(U+V)-H(U)=I(V;U+V)$ by data processing.
Dissociation now gives
\[
     |D'|\le H\Big(X+\sum_{v\in D'}Y_v\Big)
       \le \log_2 N+|D'|-\frac1N\sum_{v\in D'}e_v .
\]
The first inequality follows by conditioning on $X$. The retained
weight bound proves the theorem. The lower bound was constructed
at the end of Theorem~\ref{thm:edges}.
\end{proof}

When all prescribed lengths are one, the weighted extraction follows
directly by averaging the translates of $D$ in $\mu_m$. For arbitrary
rational distances on different parallel lines, the estimate
\eqref{eq:edges} still has the factor $\log\log(3s)$.

\begin{corollary}\label{cor:fixedorder}
For fixed $a_i\in\C^\times$ the number of solutions of
$\sum_{i=1}^k a_i z_i=0$ in $\mu_m^k$ with $z_k=1$, including
degenerate solutions, is at most
\begin{equation}\label{eq:fixedorder}
                    m^{-1}(C\sqrt{km})^k .
\end{equation}
\end{corollary}
\begin{proof}
Take the character group of the additive group generated by all
$a_i\mu_m$, with normalized Haar measure. For any $i$, the character
sum $\sum_{v\in\mu_m}\chi(a_iv)$ has the same distribution as the
sum on $\mu_m$ itself. Indeed the subgroup is isomorphic to $L_m$
by multiplication by $a_i$, and characters of a subgroup extend to
the ambient group. The estimate for the full group in the proof of
\eqref{eq:subgauss}, also with a common phase multiplying the sum,
bounds its $L^k$ norm by $C\sqrt{km}$. Orthogonality counts all
ordered solutions by the integral of the product of the $k$ sums.
Apply H\"older's inequality and divide by $m$ for common rotation.
\end{proof}

For $m\asymp k\log\log k$ this is at most
$(Ck\sqrt{\log\log k})^k$ even with degenerate solutions.
Variable rational coefficients give \eqref{eq:rational} in such a
group. For nondegenerate solutions with fixed coefficients,
Theorem~\ref{thm:complex} gives $k!C^k$ uniformly in $m$.

\section{Further consequences}\label{sec:applications}

\subsection{Sparse Laurent equations}
Let $m_1,\ldots,m_k\in\Z^a$ have a convex hull $P$ of dimension
$a\ge1$, and use ordinary Euclidean volume in the standard lattice.
Under the assumptions of Theorem~\ref{thm:general}, consider $x\in
\Gamma_{\calP}^a$ admitting $b_i\in K^\times$ for which
$\sum_i a_i b_i x^{m_i}=0$ is nondegenerate. The number of such $x$
is bounded by
\begin{equation}\label{eq:laurent}
            a!\vol(P)\big(Cck\rho\,(k/a)^2\big)^a .
\end{equation}
Here $\rho=\rho(k,c,\calP)$ as before.

To see this, let $\Lambda$ be the lattice generated by the $m_i-m_k$
and write $\delta=[\Z^a:\Lambda]$. The monomial map
$x\mapsto[x^{m_1}:\cdots:x^{m_k}]$ on the complex torus has exactly
$\delta$ points in each nonempty fibre by Smith normal form.
Its projective closure is irreducible of dimension $a$. If its degree
is $\Delta$, then $\delta\Delta\le a!\vol(P)$. Indeed the degree $j$
Hilbert function counts distinct sums of $j$ elements of the exponent
list, allowing repetitions, since distinct Laurent monomials are
independent. All these sums lie in $jP\cap(jm_k+\Lambda)$, which
contains at most
\[
           j^a\vol(P)/\delta+O_{P,\Lambda}(j^{a-1})
\]
points by placing a fundamental parallelepiped at each lattice point.
Compare leading terms of the Hilbert polynomial. Apply
\eqref{eq:variety} to $z_i=x^{m_i-m_k}$ and then
\eqref{eq:dimension} with $s=a$. This proves \eqref{eq:laurent}.

\subsection{Linear systems and the periodic part of recurrences}
The solutions in $\muu^k$ of a finite system of homogeneous complex
linear equations form a union of at most $k!C^k$ families
described by fixed ratios of coordinates. To prove this, add the
equations with weights $1,T,T^2,\ldots$ for a $T$ transcendental
over the field generated by the finitely many coefficients and all
roots of unity. Such a $T$ exists by countability. Vanishing of a
subsum is then equivalent to simultaneous vanishing of the corresponding
subsums in all the equations.

Omit zero columns, allowing their coordinates to be free. On the
remaining $k'$ positions, decompose any solution into minimal
vanishing blocks. Apply Theorem~\ref{thm:complex} separately to each block,
normalizing one coordinate in it. Ratios within a block are then fixed,
and arbitrary common rotations within blocks preserve the system.
For the sum over set partitions $\pi$ use
\[
             \sum_\pi\prod_{B\in\pi}|B|!\le 2^{k'}k'!.
\]
Indeed, order the blocks by their least indices, order their entries
arbitrarily, and record the resulting permutation with cuts. This
also gives the bound when there are no nonzero columns.

Consider now $\sum_i P_i(n)\lambda_i^n$ with $P_i\in\C[X]$ and
$\lambda_i\ne0$. Group the indices by root of unity ratios of the
$\lambda_i$, and choose a representative $\lambda$ for each group.
For an integer $n$ require
\[
                  \sum_{i\ \mathrm{in\ the\ group}}
                         P_i(X)(\lambda_i/\lambda)^n=0
                         \quad\text{in }\C[X]
\]
in every group. Equating coefficients gives a homogeneous system in
roots of unity. A consistent set of ratio conditions pulls back under
the power map on $\Z$ to a single residue class, since the image is
finite. Thus the integers satisfying these polynomial identities form
a union of at most $k!C^k$ arithmetic progressions in $\Z$.
The assertion concerns these periodic identities only. Isolated zeros
of the recurrence require a separate argument.

The bound on the number of families has an absolute constant even
when the coefficients generate fields of unbounded degree.
For example, one may use $2^{495}$ for $C$, by combining the
partition bound with Theorem~\ref{thm:constants}.

\subsection{Growth rates and the least number of colours}\label{sec:open}

For equal coefficients the normalized count in \eqref{eq:rates}
has a growth constant. For arbitrary fixed coefficients it is
natural to ask whether
\[
                      \lim_{k\to\infty}
                           \left(\frac{M(k)}{k!}\right)^{1/k}
\]
exists. Theorem~\ref{thm:constants} puts every limit point between
$2e^\gamma$ and $2^{494}$. The integer sequence in
Section~\ref{seq:section} works at every sufficiently large length
for any fixed base below $2e^\gamma$. How much larger a base can
one obtain with unrestricted complex coefficients?

The exact value of $\chi_1$ also remains to be determined. The example
$\mu_{210}$ in Section~\ref{sec:quick} gives a lower bound of five.
More generally one can ask for the order of
$\chi_H-2e^\gamma\log(H+1)$. Our upper estimate uses an auxiliary
factor $(\log H)^{50}$ in the threshold for the large primes, which
contributes to the error term after taking the logarithm.

\appendix
\section{A second moment bound for the shifts}\label{sec:variance}
The deterministic choice in Lemma~\ref{lem:shift} suffices for the
counting theorem. One can also control how often a random choice gives
few admissible exponents. For the primes dividing $P$ in its proof,
choose independent uniform forbidden residues $\rho_p\bmod p$ and let
$X_N$ count the integers $1\le t\le N$ avoiding every forbidden residue.
Then
\begin{equation}\label{eq:variance}
               \mathbb E X_N=Nq_T,\qquad
               \operatorname{Var} X_N\le Nq_T .
\end{equation}
The first formula follows directly by independence. For $t\ne u$ the
probability both survive is
\[
          \prod_{p\mid P}\left(1-\frac2p+
                          \frac1p\,\mathbf 1_{p\mid t-u}\right).
\]
All coefficients of the expansion are nonnegative, including at $p=2$.
For a fixed divisor $v$ of $P$ the number of ordered distinct pairs
with $v\mid t-u$ is at most $N^2/v$, since for a fixed $t$ there
are at most $\ceil{N/v}-1$ choices of $u$. Inserting these bounds
term by term gives
\[
  \mathbb E[X_N(X_N-1)]
        \le N^2\prod_{p\mid P}(1-2/p+1/p^2)=N^2q_T^2 ,
\]
which proves \eqref{eq:variance}.

\clearpage
\phantomsection
\section*{Formal verification and acknowledgements}
\label{sec:formal}
\addcontentsline{toc}{section}{Formal verification and acknowledgements}
\newcommand{\proofrev}{d48cfd4afd9566e038235ce1e51df9bfc633bd46}
\newcommand{\prooflink}[2]{%
  \href{https://github.com/mengxing2514/roots-of-unity-lean/blob/\proofrev/#1}{#2}}
\newcommand{\proofentry}[2]{\prooflink{UnityRelations/#1.lean}{\texttt{#2}}}
Lean~4.36.0 proofs of Theorems~\ref{thm:fixed}--\ref{thm:complex}
are available at
\href{https://github.com/mengxing2514/roots-of-unity-lean/tree/\proofrev}%
{\texttt{roots-of-unity-lean} (\texttt{d48cfd4afd95})}.
The entries in the last column link to the corresponding source files.

\begin{center}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lll@{}}
\toprule
Theorem & Statement & Lean declaration\\
\midrule
\ref{thm:fixed} & Prescribed sums and fixed fields
 & \proofentry{FixedTheorem}{Unity.theorem\_1\_1}\\
\ref{thm:growth} & Growth of minimal sums
 & \proofentry{GrowthTheorem}{Unity.theorem\_1\_2}\\
\ref{thm:colour} & Ordinary and fractional colouring
 & \proofentry{ColourTheorem}{Unity.theorem\_1\_3}\\
\ref{thm:height} & Bounded integer coefficients
 & \proofentry{HeightTheorem}{Unity.theorem\_1\_4}\\
\ref{thm:rational} & Rational witnesses
 & \proofentry{RationalTheorem}{Unity.theorem\_1\_5}\\
\ref{thm:complex} & Fixed complex coefficients
 & \prooflink{UniformCount.lean}{\texttt{UniformCount.fixed\_complex\_bound}}\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The two audits
\prooflink{Audit.lean}{\texttt{Audit.lean}} and
\prooflink{AuditUniformCount.lean}{\texttt{AuditUniformCount.lean}}
print the statements and their axiom dependencies. The
\prooflink{Lean-audit.txt}{first report} and the
\prooflink{UniformCount-audit.txt}{report for fixed complex coefficients}
list only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} for these six results.

\paragraph{Counting and colouring.}
For Theorem~\ref{thm:fixed} the formal proof obtains the correlation
estimate by summing discrete multiplicities. It uses the integer
difference set theorem from the PFR project for the dimension bound.
For Theorem~\ref{thm:growth} the construction in
Section~\ref{sec:construction} also gives a direct formal proof of
\eqref{eq:equal} independent of Theorem~\ref{thm:fixed}.
The extension to prime sets satisfying \eqref{g:capacity} is proved
in the text.

For Theorem~\ref{thm:colour} the formal proof passes to all complex
roots by compactness. It obtains the Gaussian bound in
\eqref{h:gaussian} by counting short vectors, using a lattice
library adapted from Anthropic's formal mathematics project.
The proof of Mertens' estimate uses the \textit{PrimeNumberTheoremAnd}
project.

\paragraph{Variable coefficients.}
For Theorems~\ref{thm:height} and~\ref{thm:rational} the formal proof
uses the two powers in Theorem~\ref{thm:space}. In
Section~\ref{h:coarse} Lean uses two independent trials with random
signs. The text combines these into one trial with multipliers in
$\{-1,0,1\}$. In Section~\ref{h:coefficients} the formal proof
controls the possible row sums by estimating a collision probability
and applying an additive dimension bound.

\paragraph{Fixed complex coefficients.}
The proof of Theorem~\ref{thm:complex} in
\prooflink{UniformCount.lean}{\texttt{UniformCount.lean}} gives
$C=2^{1\,000\,000}$. It uses a
\prooflink{UniformCount/DenseBound.lean}{density of $2^{-26}$},
\prooflink{UniformCount/LocalPFRMeasure.lean}{the entropy bound in
the PFR library} and
\prooflink{UniformCount/TrialError.lean}{prediction of one bit at a time}.
The \prooflink{UniformCount/RootTransfer.lean}{passage to arbitrary orders}
includes finiteness of the full solution set.
The \prooflink{verification/UniformCount/replay.txt}{kernel replay}
checks the explicit bound. The stronger constant $2^{494}$ from
the simultaneous encoding of several bits and the lower bounds
$2e^\gamma$ and $3.0836$ in Theorem~\ref{thm:constants} are
proved in the paper and have not been formalized.

\paragraph{Acknowledgements.}
OpenAI Codex assisted in developing the mathematical arguments,
checking estimates, writing the Lean proofs and preparing the text.
The comparison with \cite{thesis} uses the indexed text of
Lemma~3.9 and Chapter~6.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small\raggedright

\endgroup
\end{document}